\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,51,153}
\usepackage[
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  filecolor=linkblue,
  linktoc=all
]{hyperref}
\usepackage{lmodern,microtype}
\usepackage{listings}
\newcommand{\F}{\mathbb F_2}
\newcommand{\V}{\mathbb F_2^{10}}
\newcommand{\sg}[1]{(-1)^{#1}}
\newcommand{\MM}{\mathcal M^{\#}}
\newcommand{\daff}{\dim_{\mathrm{aff}}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Gaussian}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{Non-Weakly Normal Cubic Bent Functions}
\author{Asher Yuchen Yan\thanks{Email: \href{mailto:a.yan@columbia.edu}{\texttt{a.yan@columbia.edu}}.}}
\date{}
\begin{document}
\maketitle
\vspace{-2.5em}
\begin{abstract}
Every quadratic bent function is normal, whereas non-weakly normal
bent functions exist in every degree $d\ge4$. We settle the open
problem of Polujan and Pott for degree three by constructing, for
every even $n=2m\ge22$, explicit non-weakly normal cubic bent
functions on $\F^n$ whose derivative in every nonzero direction is
nonaffine. We also prove that every non-weakly normal bent function
$f$ on $\F^{2m}$ satisfies $\ind(f)\le\daff(f)-2\le m-3$, where
$\daff(f)$ is the maximum dimension of an affine subspace on which $f$
is affine and $\ind(f)$ is the linearity index. Our cubic family
attains both bounds simultaneously.

Beyond this explicit family, the probabilistic method yields cubic
bent functions on $\F^n$ with $m-\daff(f)=\Omega(n)$, and in
infinitely many even dimensions gives exponentially small correlation
with affine functions on every affine subspace of dimension at least
$0.493n$. A generalized Maiorana--McFarland construction further
produces at least $2^{n^3/24-O(n^2)}$ extended-affine equivalence
classes with $\daff(f)=m-1$ and $\ind(f)=m-3$.

Adjoining these functions individually to the first-order
Reed--Muller code yields at least $2^{n^3/24-O(n^2)}$
permutation-inequivalent binary linear codes whose generalized
Hamming weight hierarchy differs from that of codes obtained from
weakly normal bent functions only at the $(m+1)$st entry. Finally, we
construct explicit cubic vectorial bent functions $\F^n\to\F^2$ whose
three component functions are all non-weakly normal in all
sufficiently large even dimensions.
\end{abstract}

\medskip
\setcounter{tocdepth}{2}
{\small
\renewcommand{\addvspace}[1]{\vskip 2pt}%
\setlength{\parskip}{0pt}%
\tableofcontents
}
\clearpage

\section{Introduction}

A Boolean function $f:\F^{2m}\to\F$ is \emph{bent} \cite{Rot,Dil} if
every Walsh coefficient has magnitude $2^m$. Equivalently, $f$ attains
the maximum possible Hamming distance $2^{2m-1}-2^{m-1}$ to the space
of affine functions, and every derivative $D_u f(x)=f(x+u)+f(x)$ in a
nonzero direction $u\in\F^{2m}$ is balanced. Maximum nonlinearity and balanced nonzero derivatives make bent functions
important building blocks in the study and design of symmetric
cryptographic functions \cite{CarBook}.

Despite attaining maximum global distance from affine functions, a bent
function can still be affine on a large affine subspace. For instance,
for any $m\ge3$, the cubic function $(x,y)\mapsto x\cdot y+y_1y_2y_3$
on $\F^m\times\F^m$ is bent, yet vanishes identically on the
$m$-dimensional subspace $y=0$. Half the ambient dimension is in fact
the maximum possible: by character orthogonality
(Section~\ref{sec:prelim}), no bent function on $\F^{2m}$ is affine on
an affine subspace of dimension exceeding $m$. Call a nonempty affine
subspace of dimension $k$ a \emph{$k$-flat}. A bent function on
$\F^{2m}$ attaining this bound is \emph{normal} if it is constant on
some $m$-flat \cite{Dob} and \emph{weakly normal} if it is affine on
some $m$-flat \cite{CDDL}.

Dobbertin \cite{Dob} introduced normality because a bent function
constant on an $m$-flat can be modified on that flat to produce a
balanced function of high nonlinearity. Although $m$ is an upper bound on flat dimension, classical bent
constructions routinely attain it \cite{Dob,Ch,CarBook}. For example, the
completed Maiorana--McFarland class $\MM$ consists of all functions
obtained from the Maiorana--McFarland functions
$(x,y)\mapsto x\cdot\pi(y)+\phi(y)$ on $\F^m\times\F^m$ (with $\pi$ a
permutation of $\F^m$ and $\phi:\F^m\to\F$) \cite{McF,Dil} under
extended-affine (EA) equivalence, meaning invertible affine coordinate
changes and addition of affine functions \cite{CarBook}. Every function in $\MM$ is normal, since fixing $y$
yields an affine function of $x$ whose linear part $\pi(y)$ ranges
over all of $\F^m$. Such examples motivated Dobbertin's question of whether every bent
function is normal \cite{Ch}, and the weaker question of whether every
bent function is weakly normal \cite{CDDL}.

This question has been studied both by algebraic degree and by
dimension. In degree two, every quadratic bent function on $\F^{2m}$ is
equivalent under an invertible affine change of coordinates to
$x\cdot y+\ell(x,y)$ with $\ell$ affine \cite[Sec.~5.2]{CarBook}, so
it lies in $\MM$ and is normal. In degrees four and higher, non-weakly
normal bent functions are already known: Canteaut, Daum, Dobbertin, and
Leander \cite[Fact~22]{CDDL} found a non-weakly normal quartic bent
function in $14$ variables. Non-weakly normal bent functions exist in every degree $d\ge4$
\cite{PP} (for instance, in dimension $14+2d$ by adjoining products of
fresh variables, as recalled after Lemma~\ref{lem:extend}). Degree
three sits at the boundary. Although Polujan and Pott \cite{PP} constructed
cubic bent functions outside $\MM$ in every even dimension $n\ge10$, no
non-weakly normal cubic bent function was known.

In terms of dimension, all bent functions in $n\le6$ variables and all
eight-variable cubic bent functions are normal \cite{Ch}. Leander and
McGuire \cite[Facts~13 and~14]{LM} constructed non-weakly normal bent
functions in $12$ and $10$ variables, and Gillot, Langevin, and Polujan
\cite[Theorem~7]{GLP} recently settled the last remaining dimension
by proving that every eight-variable bent function is weakly normal.
Yet both ten-variable cubic bent functions outside $\MM$ examined by
Polujan and Pott \cite{PP} were still normal. Together with the results
by degree above, this left degree three as the only algebraic degree
for which the existence of a non-weakly normal bent function remained
open (see \cite[Open Problem~5.2]{PP} and \cite[Sec.~VI]{GLP}):
\begin{quote}
\centering
\emph{Does there exist a non-weakly normal cubic bent function?}
\end{quote}
\noindent We answer this question in the affirmative.

\begin{theorem}\label{th:existence}
For every even integer $n\ge22$, there exists an explicit cubic bent
function $f:\F^n\to\F$ that is not weakly normal and whose derivative
$D_u f$ is nonaffine in every nonzero direction $u\in\F^n$.
\end{theorem}

The derivative condition in Theorem~\ref{th:existence} rules out
obtaining higher-dimensional examples trivially as direct sums with
quadratic bent functions. Adding a product $x_1x_2$ of two fresh variables preserves
non-weak normality \cite[Lemma~25]{CDDL}, but introduces directions in
which $D_u f$ is affine. Requiring $D_u f$ to be nonaffine in every
nonzero direction (a standard nondegeneracy condition for cubic bent
functions \cite{Hou,CC,MGS}) ensures that no invertible linear change
of variables can eliminate any coordinate from the cubic part of $f$.
By Theorem~\ref{th:existence} and \cite{GLP}, the smallest even
dimension $n_{\min}$ admitting a non-weakly normal cubic bent function
satisfies $10\le n_{\min}\le22$, with the even dimensions
$10\le n\le20$ remaining open.

To quantify how far a bent function lies from weak normality and from
$\MM$, we track two affine-invariant dimensions. First, write $\daff(f)$ for the largest dimension $k$ such that $f$ is
affine on some $k$-flat. Second, a linear subspace $U\le\F^n$ is an
\emph{$\mathcal M$-subspace} of $f$ if $f$ is affine on every coset of
$U$, and the \emph{linearity index} $\ind(f)$ is the largest dimension
of an $\mathcal M$-subspace \cite{PP,Survey}. Every bent function on
$\F^{2m}$ satisfies $\ind(f)\le\daff(f)\le m$. Weak normality is the
boundary case $\daff(f)=m$, whereas membership in $\MM$ is characterized
by $\ind(f)=m$ \cite{Dil,PP}. Our second main theorem explains why leaving $\daff(f)=m$ is harder
than leaving $\MM$: every non-weakly normal bent function satisfies
$\ind(f)\le m-3$, and this bound is tight.

\begin{theorem}\label{th:extremal}
Every non-weakly normal bent function $f:\F^{2m}\to\F$ satisfies
\begin{equation}\label{eq:extremal-bound}
 \ind(f)\le\daff(f)-2\le m-3.
\end{equation}
In particular, every bent function on $\F^{2m}$ with $\ind(f)\ge m-2$
is weakly normal. Moreover, for every $m\ge11$, the explicit cubic bent function $f$ in
Theorem~\ref{th:existence} (with $n=2m$) can be chosen to attain
equality in \eqref{eq:extremal-bound}, with $\daff(f)=m-1$ and
$\ind(f)=m-3$.
\end{theorem}

In fact, Theorem~\ref{th:threshold} proves a stronger statement: every
coset of an $r$-dimensional $\mathcal M$-subspace can be enlarged to a
flat on which $f$ is affine, gaining two dimensions when $r\le m-2$ and
reaching dimension $m$ when $r\ge m-1$.

\paragraph{Overview of our constructions.}
Our construction grew out of a failed attempt to prove that every cubic
bent function is weakly normal. Restricting a $2m$-variable bent
function to a hyperplane yields a $(2m-1)$-variable function whose
Walsh coefficients lie in $\{0,\pm2^m\}$, so showing that every such
cubic function is affine on some $m$-flat would immediately imply weak
normality for all cubic bent functions. Instead, an eleven-variable
counterexample to that stronger odd-dimensional statement becomes our
core building block: a cubic function $g:\F^{10}\times\F\to\F$ with
$\daff(g)=5$ whose two ten-variable slices $g_0,g_1:\F^{10}\to\F$ (at
$t=0$ and $t=1$, where $t\in\F$ is the eleventh coordinate) are both
bent and share the same cubic part. Because neither ten-variable bent
slice is affine on any $6$-flat, a $6$-flat on which $g$ is affine must
meet the slices $t=0$ and $t=1$ in parallel $5$-flats on which $g_0$
and $g_1$ have the same linear part (otherwise the $t$-dependence
introduces a quadratic cross term). Finding $g$ therefore reduces to
finding two ten-variable cubic bent functions with the same cubic part
whose $5$-dimensional affine restrictions never match in both direction
and linear part (Section~\ref{sec:seedproof}). Because $g$ has an odd number of variables, it is not itself bent. To
obtain a $22$-variable cubic bent function, we pair $g$ with a second
eleven-variable block $h:\F^{11}\to\F$ of the same type via Carlet's
indirect sum \cite{Car,HPW}, defining
$N_{22}:\F^{11}\times\F^{11}\to\F$ by
\[
 N_{22}(z,w)=g(z)+h(w)+t(z)t(w),
\]
where $t(z),t(w)\in\F$ denote the eleventh coordinates of
$z,w\in\F^{11}$.

How must we choose $h$ so that $N_{22}$ is not weakly normal, that is,
not affine on any $11$-flat in $\F^{11}\times\F^{11}$? Simply reusing
$g$ by taking $h=g$ fails: on the $11$-dimensional diagonal
$\{(z,z):z\in\F^{11}\}$, the two copies cancel and leave
$g(z)+g(z)+t(z)^2=t(z)$, which is linear. More generally, suppose
$N_{22}$ is affine on an $11$-flat $L\subseteq\F^{11}\times\F^{11}$. If the
projection of $L$ onto either $\F^{11}$ coordinate is strictly smaller
than $\F^{11}$ (a flat of dimension at most $10$),
Lemma~\ref{lem:exclusion-remove} uses $\daff=5$ to eliminate that block
while losing five dimensions, leaving an impossible $6$-flat on the
remaining block. Otherwise both projections cover all of $\F^{11}$, so
$L$ is the graph $\{(z,\psi(z)):z\in\F^{11}\}$ of an
invertible affine bijection $\psi:\F^{11}\to\F^{11}$, generalizing the
diagonal $w=z$. On this graph,
$N_{22}(z,\psi(z))=g(z)+h(\psi(z))+t(z)t(\psi(z))$ can be affine only if
the cubic parts of $g$ and $h\circ\psi$ cancel. We therefore choose $h$ (whose two ten-variable slices $t=0$ and $t=1$
each concatenate four cubic eight-variable Maiorana--McFarland bent
functions) so that its third-difference form $T_h$ is not linearly
equivalent to $T_g$ under any invertible linear map preserving the
hyperplane $\ker t$. Because the restrictions of $g$ and $h$ to $\ker t$
(and to its parallel translate $t=1$) are bent, any $11$-flat arising
as the graph of an affine map on which $N_{22}$ is affine must preserve
$\ker t$.
Extending $N_{22}$ by coupling additional pairs of variables with
quadratic terms produces explicit cubic bent functions $N_{24}$ on
$\F^{24}$ and $N_{22+2p}$ on $\F^{22+2p}$ ($p\ge2$) attaining
Theorem~\ref{th:extremal}. Coupling three or five copies of $g$ alone
without pairwise cancellation yields a $32$-variable function
$N_{32,g}:\F^{32}\to\F$ with $\ind(N_{32,g})=12$ (inequivalent to
$N_{32}$, which has $\ind(N_{32})=13$) and a family built from five
copies of $g$ on $\F^{60+4r}$ ($r\ge0$) with $\ind=m-8$.

\paragraph{Asymptotic properties.}
Once non-weakly normal cubic bent functions are known to exist, two
questions follow: how strongly can a cubic bent function fail weak
normality, and are such functions rare exceptions or abundant?

Our explicit functions $N_{22+2p}$ only lower $\daff(f)$ to $m-1$. To
push further past dimension $m$, we use the probabilistic method:
combining $k$ copies of $g$ with a homogeneous cubic polynomial
$H:\F^k\to\F$ via an indirect sum yields a cubic bent function
$F_H:\F^{12k}\to\F$, and choosing $H$ uniformly at random gives
existence results in two steps. First,
$\daff(F_H)=\frac{11}{24}n+\Theta(\sqrt n)$ with probability tending to
one as $k\to\infty$ (Corollary~\ref{cor:typical}), so $m-\daff(F_H)$
grows linearly with $n$. Second, on every flat of dimension down to about $0.493n$ (below $m$),
$F_H$ not only avoids being affine, but its maximum correlation with
every affine function decays exponentially (Theorem~\ref{th:bias}),
whereas for general bent functions small correlation is only guaranteed
on flats of dimension strictly larger than $m$.

To show that non-weakly normal cubic bent functions are abundant, we
bound the number of EA-equivalence classes. Varying the extensions of
$N_{22}$ already yields at least $2^{p-3}$ classes in each even
dimension $n=22+2p$ ($p\ge2$, Theorem~\ref{th:many}). Asymptotically, for large
even $n=2m$, Theorem~\ref{th:large-count} produces at least
$2^{n^3/24-O(n^2)}$ EA-equivalence classes attaining $\daff(f)=m-1$
and $\ind(f)=m-3$, as well as $2^{n^3/24-O(n^2)}$ classes with
$\daff(f)\le n/2-c\sqrt n$ for any fixed $c>0$ (with the implied
constant depending on $c$). For comparison, there are
$2^{n^3/6+O(n^2)}$ cubic Boolean functions on $\F^n$ in total, so the
exponent matches the maximum possible order $\Theta(n^3)$.

\paragraph{Overview of our applications.}
We record two applications. First, setting $n=2m$ ($m\ge2$), adjoining the truth
table of an $n$-variable bent function $f$ to the first-order
Reed--Muller code produces a $[2^n,n+2,2^{n-1}-2^{m-1}]$ binary linear
code $\mathcal C_f=\operatorname{RM}(1,n)+\langle f\rangle$ whose
Hamming weight enumerator depends only on $n$ \cite{DMT}. Its
$(m+1)$st generalized Hamming weight $d_{m+1}(\mathcal C_f)$ equals
$2^n-2^m$ if and only if $f$ is weakly normal. For the bent functions
$f$ in the explicit families of Theorem~\ref{th:weights} ($m\ge11$),
each satisfying $\daff(f)=m-1$, the weight $d_{m+1}(\mathcal C_f)$
equals $2^n-7\cdot2^{m-3}$ while every other generalized Hamming weight
$d_j(\mathcal C_f)$ ($1\le j\le n+2$, $j\ne m+1$) equals
$d_j(\mathcal C_{f'})$ for every weakly normal bent function
$f':\F^n\to\F$. For all sufficiently large even $n$, this weight
hierarchy is shared by at least $2^{n^3/24-O(n^2)}$
permutation-inequivalent codes (Corollary~\ref{cor:code-many}).
Moreover, there is an absolute constant $c>0$ such that for
$n=2m=12k$ and a uniformly random homogeneous cubic Boolean function
$H:\F^k\to\F$, Theorem~\ref{th:bias} and Corollary~\ref{cor:code-random}
imply that with probability tending to one as $k\to\infty$, the cubic
bent function $F_H:\F^n\to\F$ of \eqref{eq:block} satisfies
$2^n-d_j(\mathcal C_{F_H})\le2^{n-j}(1+2^{-cn})$ for every index
$m+1\le j\le m+1+\lfloor0.007n\rfloor$. Throughout this range,
Corollary~\ref{cor:code-random} also notes that
$2^n-d_j(\mathcal C_{f'})$ equals $2^{n-j+1}$ for every weakly normal bent
function $f':\F^n\to\F$, whereas $2^n-d_j(\mathcal C)\ge2^{n-j}$ for
every binary linear $[2^n,n+2]$ code $\mathcal C$.

Second, we extend the scalar existence result to vectorial bent
functions $\F^n\to\F^2$: for $n=52$ and every even $n\ge56$, we
construct explicit cubic vectorial bent functions whose three nonzero
component functions all simultaneously satisfy $\daff=n/2-1$
(Theorem~\ref{th:box-all}).

\paragraph{Organization.}
The remainder of the paper is organized as follows.
Section~\ref{sec:prelim} establishes preliminaries, and
Section~\ref{sec:threshold} proves the degree-independent upper bound
on the linearity index in \eqref{eq:extremal-bound}, whose sharpness for
every $m\ge11$ is established in Section~\ref{sec:twoblock}.
Section~\ref{sec:constructions} develops the explicit constructions:
Section~\ref{sec:seedproof} defines the building block $g$,
Section~\ref{sec:tools} proves the reduction lemmas for indirect sums,
Section~\ref{sec:twoblock} introduces $h$ to prove
Theorems~\ref{th:existence} and~\ref{th:extremal} and count
EA-equivalence classes in fixed dimension, and Section~\ref{sec:single}
builds families from copies of $g$ alone. Section~\ref{sec:random} studies asymptotic properties:
Section~\ref{sec:random-gap} bounds $\daff(F_H)$ linearly below $n/2$
by the probabilistic method, Section~\ref{sec:bias} proves exponential
decay of correlation with affine functions below dimension $n/2$, and
Section~\ref{sec:lifting} establishes the $2^{n^3/24-O(n^2)}$ lower
bounds on the number of EA-equivalence classes.
Section~\ref{sec:applications} presents the applications to binary
linear codes (Section~\ref{sec:code}) and vectorial bent functions
(Section~\ref{sec:vector}). Section~\ref{sec:end} lists open problems.
Appendix~\ref{app:sage} provides two short SageMath scripts. The first
constructs the $11$-variable functions $g$ and $h$ and the
$22$-variable function $N_{22}$ and verifies that all three functions
have algebraic degree $3$, that the $10$-variable restrictions
$g_0,g_1,h_0,h_1$ are bent, and that $\daff(g)=\daff(h)=5$. The second
verifies the properties of the bent duals in Lemma~\ref{lem:second}(2)
and recomputes the histogram in Table~\ref{tab:seed-hist} of
Lemma~\ref{lem:seed}.

\section{Preliminaries}
\label{sec:prelim}

Every Boolean function $f:\F^n\to\F$ has a unique multilinear
polynomial representative (its algebraic normal form, ANF) in
$\F[x_1,\dots,x_n]/(x_1^2+x_1,\dots,x_n^2+x_n)$. Its \emph{algebraic
degree} $\deg(f)$ is the maximum degree of a monomial in this
representative, with the convention $\deg(0)=-\infty$. Coordinates are
indexed from $1$ unless otherwise stated. All vector spaces are finite
dimensional over $\F$, and a \emph{$k$-flat} $L$ is a nonempty affine
subspace of dimension $k$ with direction subspace
$\operatorname{dir}L\le V$ (so $L=y+\operatorname{dir}L$ for any
$y\in L$). On any finite-dimensional $\F$-vector space
$V$, the algebraic degree of $f:V\to\F$ is computed in any linear
coordinates and is invariant under invertible affine transformations. We
write $x\cdot y=\sum_{i=1}^k x_iy_i$ for the standard dot product on
$\F^k$ (viewing elements of $\F^k$ as column vectors when multiplied by
matrices), and $\lambda(x)$ for the evaluation of $\lambda\in V^*$ on
$x\in V$. Direct sums of subspaces are written with $\oplus$.
Subscripts on asymptotic notation (such as $O_c(\cdot)$ or
$\Omega_\gamma(\cdot)$) indicate that the implied constant may depend
on the subscripted parameter. For integers $0\le r\le u$,
$\Gaussian{u}{r}$ denotes the number of $r$-dimensional linear
subspaces of $\F^u$.

The \emph{Walsh transform} of $f:V\to\F$ is
\[
 W_f(\lambda)=\sum_{x\in V}\sg{f(x)+\lambda(x)},\qquad \lambda\in V^*.
\]
When $\dim V=2m$, the function $f$ is \emph{bent} \cite{Rot,Dil} if
$|W_f(\lambda)|=2^m$ for every $\lambda\in V^*$. In this case its
\emph{bent dual} $f^*:V^*\to\F$ is defined by
$W_f(\lambda)=2^m\sg{f^*(\lambda)}$; it is again bent and satisfies
$f^{**}=f$ under the canonical identification $V^{**}\cong V$
\cite{CarBook}. For any $y\in V$, any subspace $U\le V$, and any
$\lambda\in V^*$, let $U^\perp=\{\beta\in V^*:\beta|_U=0\}$ be the
annihilator of $U$ in $V^*$, and write $f_y(u)=f(y+u)$ for $u\in U$.
Character orthogonality gives
\begin{equation}\label{eq:poisson}
 \sg{\lambda(y)}W_{f_y}(\lambda|_U)
 =\sum_{x\in y+U}\sg{f(x)+\lambda(x)}
 =\frac{1}{|U^\perp|}\sum_{\beta\in U^\perp}\sg{\beta(y)}W_f(\lambda+\beta).
\end{equation}
Thus every restricted Walsh coefficient on a $d$-flat $L=y+U$ has
magnitude equal to that of a signed average of ambient Walsh
coefficients over a coset of $U^\perp$.

Write
\[
 \daff(f)=\max\{\dim L:L\subseteq V\text{ is a flat and }f|_L\text{ is affine}\}.
\]
A bent function
$f:\F^{2m}\to\F$ is \emph{normal} if it is constant on some $m$-flat
\cite{Dob} and \emph{weakly normal} if $\daff(f)=m$ \cite{CDDL}. If $f$
is affine on a $d$-flat $L=y+U$, then choosing $\lambda\in V^*$ to
match its linear part on $U$ gives $|W_{f_y}(\lambda|_U)|=2^d$; when
$f$ is bent on $\F^{2m}$, \eqref{eq:poisson} bounds this magnitude by
$2^m$, forcing $\daff(f)\le m$. For a general Boolean function $f:V\to\F$
and any $d$-flat $L=y+U$, the maximum fraction of points of $L$ on
which $f$ agrees with an affine function equals
$\frac12+2^{-d-1}\max_{\alpha\in U^*}|W_{f_y}(\alpha)|$.

The first-order derivative of $f:V\to\F$ in direction $u\in V$ is
$D_uf(x)=f(x+u)+f(x)$. For a function $q$ with $\deg q\le2$, the
second-order difference $B_q(u,v)=D_uD_vq(x)$ is independent of $x$
and defines the associated alternating bilinear form on $V$, the \emph{polar} of
$q$, with radical $\rad(B_q)=\{u\in V:B_q(u,\cdot)=0\}$; note that
$\deg q\le1$ if and only if $B_q=0$. Similarly, for
a function $f$ with $\deg f\le3$, the third-order difference
$T_f(u,v,w)=D_uD_vD_wf(x)$ is independent of $x$ and defines an
alternating trilinear form on $V$. We write $T_{f,u}=T_f(u,\cdot,\cdot)$
(or simply $T_u$ when $f$ is understood) for the contraction along $u$,
which equals $B_{D_uf}$. Its radical is
\[
 \rad(T_f)=\{u\in V:T_{f,u}=0\}=\{u\in V:\deg D_uf\le1\}.
\]
A derivative $D_u f$ is called an \emph{affine derivative} if it is an
affine function ($\deg D_u f\le1$). For a cubic function ($\deg f=3$),
the nonzero vectors in $\rad(T_f)$ are the directions of affine
derivatives (also called \emph{fast points} \cite{PP}), so $f$ has no
affine derivative in any nonzero direction precisely when
$\rad(T_f)=\{0\}$, equivalently $\deg D_u f=2$ for all $u\ne0$.

A linear subspace $U\le V$ is an \emph{$\mathcal M$-subspace} of $f$ if
$D_uD_vf\equiv0$ on $V$ for all $u,v\in U$, equivalently if $f$ is
affine on every coset of $U$ (with the affine rule allowed to vary with
the coset). The \emph{linearity index} $\ind(f)$ is the maximum
dimension of an $\mathcal M$-subspace of $f$. For a subspace $D\le V$,
we write $\ind_D(f)$ for the maximum dimension of an
$\mathcal M$-subspace of $f$ contained in $D$; note that the condition
$D_uD_vf\equiv0$ is imposed on the entire ambient space $V$, not only
on $D$. Directly from the definition, $\ind(f)\le\daff(f)$ for every
Boolean function $f$.

Two Boolean functions $f,f':\F^n\to\F$ are \emph{extended-affine (EA)
equivalent} if $f'(x)=f(\psi(x))+\alpha(x)$ for some invertible affine
map $\psi(x)=Ax+b$ ($A\in\mathrm{GL}(n,2)$, $b\in\F^n$) and some affine
function $\alpha:\F^n\to\F$. EA-equivalence preserves $\deg(f)$ (when
$\deg f\ge2$), $\daff(f)$, and $\ind(f)$. When $\deg f\le3$, it also
satisfies $T_{f'}(u,v,w)=T_f(Au,Av,Aw)$ and therefore preserves
$\dim\rad(T_f)$. The \emph{completed Maiorana--McFarland class} $\MM$
consists of all Boolean functions EA-equivalent to a
Maiorana--McFarland function $(x,y)\mapsto x\cdot\pi(y)+\phi(y)$ on
$\F^m\times\F^m$ \cite{McF,Dil}, where $\pi$ is a permutation of $\F^m$
and $\phi:\F^m\to\F$ (see \cite{CarBook}). A bent function $f:\F^{2m}\to\F$ lies in $\MM$ if and
only if $\ind(f)=m$ \cite{Dil,PP}. Every bent function in $\MM$ is
normal and satisfies $\ind(f)=\daff(f)=m$.

Two basic closure properties of weak normality are used later. First, if
$f_1,f_2:\F^{2m}\to\F$ are EA-equivalent bent functions, say
$f_2(y)=f_1(\psi(y))+\alpha(y)$, then the injective affine map
$y\mapsto(\psi(y),y)$ identifies $\F^{2m}$ with a $2m$-flat in
$\F^{4m}$ on which $f_1(x)+f_2(y)$ equals $\alpha(y)$ and is therefore
affine; hence $f_1(x)+f_2(y)$ is weakly normal (and normal on the
diagonal when $f_1=f_2$). Second, for any bent function $f:V\to\F$
($\dim V=2m$), we have $\daff(f)=m$ if and only if $\daff(f^*)=m$
(compare \cite[Proposition~6]{Ch}). Indeed, suppose $f(y+u)=e+\lambda(u)$ for all $u\in U$,
where $U\le V$ has dimension $m$, $y\in V$, $e\in\F$, and
$\lambda\in V^*$ extends the linear part on $U$. Substituting
$W_f(\lambda+\beta)=2^m\sg{f^*(\lambda+\beta)}$ into \eqref{eq:poisson}
gives
\[
 \sum_{\beta\in U^\perp}\sg{f^*(\lambda+\beta)+\beta(y)}
 =\sg{e+\lambda(y)}2^m.
\]
Since $|U^\perp|=2^m$, equality forces every summand on the left to
equal $\sg{e+\lambda(y)}$, so $f^*(\lambda+\beta)=e+\lambda(y)+\beta(y)$
for all $\beta\in U^\perp$, making $f^*$ affine on the $m$-flat
$\lambda+U^\perp$. Applying the same implication to $f^*$ and using
$f^{**}=f$ gives the converse.

\section{Bounding the Linearity Index via \texorpdfstring{$\daff(f)$}{dim\_aff(f)}}
\label{sec:threshold}

Every coset of an $\mathcal M$-subspace carries an affine restriction
of a Boolean function, whereas weak normality asks for a single
$m$-flat of affine restriction. For bent functions, the two notions are
linked by a degree-independent bound.

We use the unnormalized real-valued Fourier transform
$\widehat w(\beta)=\sum_{y\in Y}w(y)\sg{\beta(y)}$ for a
function $w:Y\to\mathbb R$ on a finite-dimensional binary vector
space $Y$ and $\beta\in Y^*$.

\begin{lemma}\label{lem:signed-plane}
Let $Y$ be a finite-dimensional binary vector space and let
$w:Y\to\{0,1,-1\}$. Suppose $|\widehat w(\beta)|=2^k$ for every
$\beta\in Y^*$, where $k\ge2$ is an integer. Then every point of
$\operatorname{supp}(w)$ lies on a $2$-flat contained in
$\operatorname{supp}(w)$ on which the product of the four values
of $w$ is $+1$.
\end{lemma}
\begin{proof}
Write $S=\operatorname{supp}(w)$. Parseval's identity gives
$|S|=4^k$. Since $\widehat w(0)=\pm2^k$, the number of points
$y\in S$ with $w(y)=-1$ is $(4^k\mp2^k)/2=2^{k-1}(2^k\mp1)$, which
is even because $k\ge2$. Hence $\prod_{y\in S}w(y)=+1$. Fourier
inversion of $|\widehat w(\beta)|^2=4^k$ yields
\[
 \sum_{y\in Y}w(y)w(y+v)=0\qquad(0\ne v\in Y).
\]
For each nonzero $v\in Y$, each unordered pair $\{y,y+v\}\subseteq S$
contributes twice to this sum, so the number of unordered pairs
$\{y,y+v\}\subseteq S$ with sign product $+1$ equals the number with
sign product $-1$.

Fix $y_0\in S$ and suppose for contradiction that no $2$-flat in $S$
through $y_0$ has sign product $+1$. For each
$z\in S\setminus\{y_0\}$, set $v=y_0+z$. Any other pair
$\{z_1,z_2\}\subseteq S$ with $z_1+z_2=v$ is disjoint from $\{y_0,z\}$
and forms with it a $2$-flat in $S$ through $y_0$; hence its sign
product must be opposite to $w(y_0)w(z)$. Since the two
sign-product counts are equal, there is a unique such pair
$\{z_1,z_2\}\subseteq S$, and thus a unique $2$-flat
$\{y_0,z,z_1,z_2\}\subseteq S$ containing $\{y_0,z\}$, with sign
product $-1$. Deleting $y_0$ from the distinct $2$-flats in $S$
through $y_0$ partitions $S\setminus\{y_0\}$ into triples, because any
such $2$-flat containing $z'\in S\setminus\{y_0\}$ consists of
$\{y_0,z'\}$ and the unique opposite-sign pair of difference $y_0+z'$.
There are therefore $(4^k-1)/3$ distinct $2$-flats in $S$ through
$y_0$. Since $4^k\equiv4\pmod6$ for every $k\ge1$, this count is odd.
Multiplying their sign products gives
\[
 w(y_0)^{(4^k-1)/3}\prod_{y\in S\setminus\{y_0\}}w(y)
 =(-1)^{(4^k-1)/3}=-1,
\]
whereas the left-hand side equals $\prod_{y\in S}w(y)=+1$, a
contradiction.
\end{proof}

\begin{theorem}\label{th:threshold}
Let $m\ge1$ be an integer, let $f:\F^{2m}\to\F$ be bent, and let
$U\le\F^{2m}$ be an $\mathcal M$-subspace of $f$ of dimension $r$.
Every coset of $U$ is contained in an $(r+2)$-flat on which $f$ is
affine when $r\le m-2$, and in an $m$-flat on which $f$ is affine when
$r\ge m-1$. In particular, every bent function $f:\F^{2m}\to\F$ with
$\ind(f)\ge m-2$ is weakly normal, and every non-weakly normal bent
function satisfies
\begin{equation}\label{eq:threshold-ineq}
 \ind(f)\le\daff(f)-2\le m-3.
\end{equation}
\end{theorem}
\begin{proof}
Identify $\F^{2m}$ with $U\oplus Y$ for a complementary subspace $Y$,
so $r\le\ind(f)\le\daff(f)\le m$ and $k=m-r\ge0$. Since $f$ is affine
on every coset of $U$, setting $\psi(y)=f(0,y)$ and defining
$\phi(y)\in U^*$ by $\phi(y)(x)=f(x,y)+f(0,y)$ expresses
$f(x,y)=\phi(y)(x)+\psi(y)$. For each $\alpha\in U^*$, put
$w_\alpha(y)=\sg{\psi(y)}\mathbf1_{\{\phi(y)=\alpha\}}$.
Summing over $x\in U$ in the Walsh transform yields
$W_f(\alpha,\beta)=2^r\widehat w_\alpha(\beta)$ for every
$\beta\in Y^*$. Because $f$ is bent, $|W_f(\alpha,\beta)|=2^m$, and
hence $|\widehat w_\alpha(\beta)|=2^k$ for all $\beta\in Y^*$. By
Parseval's identity, $|\phi^{-1}(\alpha)|=4^k$ for every
$\alpha\in U^*$.

Now fix a coset $U\times\{y_0\}$ and set $\alpha=\phi(y_0)$. Define
a flat $L\subseteq\phi^{-1}(\alpha)$ containing $y_0$ as follows:
take $L=\{y_0\}$ if $k=0$; take a $1$-flat joining $y_0$ to any other
point of $\phi^{-1}(\alpha)$ if $k=1$ (possible since
$|\phi^{-1}(\alpha)|=4$); and take a $2$-flat in
$\phi^{-1}(\alpha)$ through $y_0$ with product of $w_\alpha$
values equal to $+1$ if $k\ge2$, using Lemma~\ref{lem:signed-plane}.
When $k\in\{0,1\}$, every Boolean function on $L$ is affine. When
$k\ge2$, the condition $L\subseteq\phi^{-1}(\alpha)$ gives
$\prod_{y\in L}w_\alpha(y)=\sg{\sum_{y\in L}\psi(y)}=+1$, so
$\sum_{y\in L}\psi(y)=0$ in $\F$ and therefore $\psi|_L$ is affine. On
$U\times L$ the term $\phi(y)(x)$ reduces to the linear functional
$\alpha(x)$, so $f$ is affine on the flat $U\times L$, which has
dimension $r+2$ when $r\le m-2$ (i.e., $k\ge2$) and dimension $m$ when
$r\ge m-1$ (i.e., $k\in\{0,1\}$).

Applying this to an $\mathcal M$-subspace of dimension $r=\ind(f)$
gives $\daff(f)=m$ whenever $\ind(f)\ge m-2$, and
$\daff(f)\ge\ind(f)+2$ whenever $\ind(f)\le m-2$. Hence every
non-weakly normal bent function satisfies $\ind(f)\le\daff(f)-2$, and
combining this with $\daff(f)\le m-1$ yields \eqref{eq:threshold-ineq}.
\end{proof}

As an immediate consequence, if a bent function $f:\F^{2m}\to\F$
satisfies $\daff(f)<m$ and $\ind(f)=m-3$, then every coset of a
maximum $\mathcal M$-subspace (and hence every point of $\F^{2m}$) lies
in an $(m-1)$-flat on which $f$ is affine; in particular $\daff(f)=m-1$.
Section~\ref{sec:twoblock} constructs explicit cubic bent functions
attaining $\ind(f)=m-3$ and $\daff(f)=m-1$ (with no affine derivative
in any nonzero direction) for every $m\ge11$, proving that $m-3$ is the
maximum possible linearity index among all non-weakly normal bent
functions on $\F^{2m}$ for $m\ge11$.

Theorem~\ref{th:threshold} also shows that a bent function on $\F^{2m}$
can lie outside $\MM$ with no nonzero affine derivative and still be
weakly normal: whenever $\ind(f)=m-2$, we automatically have
$\daff(f)=m$. For an explicit cubic example in
dimension $16$, take $k=1$ in \eqref{eq:block} with
$R(s,u,v)=u\cdot((I_2+s\Gamma_2)v)$ for $u,v\in\F^2$ (where
$\Gamma_2\in\F^{2\times2}$ is defined in Section~\ref{sec:ext26}). By
Theorem~\ref{th:index} (and
Lemma~\ref{lem:seed-expansion}) this function has $\ind=6=m-2$ and
trivial radical, yet $\daff=8$ by Theorem~\ref{th:threshold}.

\section{Constructions}
\label{sec:constructions}

This section constructs explicit non-weakly normal cubic bent functions
and proves Theorems~\ref{th:existence} and~\ref{th:extremal}.
Section~\ref{sec:seedproof} defines our eleven-variable function
$g:\F^{11}\to\F$ and establishes the bentness of its restrictions to
the hyperplanes $t=0$ and $t=1$ (where $t:\F^{11}\to\F$ is the
eleventh coordinate functional), the exact value $\daff(g)=5$, and the
ranks of the alternating bilinear forms $T_g(u,\cdot,\cdot)$ obtained
by contracting its third-difference form $T_g$.
Section~\ref{sec:tools} proves three general tools for indirect sums:
ruling out a $d$-flat on which an indirect sum with a bounded-Walsh
companion function is affine when its projection onto an $11$-dimensional
direct summand $\F^{11}$ is not surjective, extending a $2m$-variable
function $f:\F^{2m}\to\F$ to a $2(m+p)$-variable function
$F:\F^{2(m+p)}\to\F$ with $(m+p)-\daff(F)=m-\daff(f)$, and computing
the linearity index of an iterated indirect sum.
Section~\ref{sec:twoblock} pairs $g$ with a second eleven-variable
function $h:\F^{11}\to\F$ to construct non-weakly normal cubic bent
functions in every even dimension $n\ge22$ and obtain a lower bound on
the number of their EA-equivalence classes in each fixed dimension.
Finally, Section~\ref{sec:single} constructs additional families using
copies of $g$ alone.

\subsection{The building block \texorpdfstring{$g$}{g}}
\label{sec:seedproof}

All of our constructions of non-weakly normal cubic bent functions
rely on an eleven-variable cubic Boolean function $g:\F^{11}\to\F$
(used either alone, or paired with a second eleven-variable function
$h:\F^{11}\to\F$ in Section~\ref{sec:twoblock}). Here we define $g$
explicitly with respect to the decomposition
$\F^{11}=\F^4\oplus\F^4\oplus\F^2\oplus\F$, prove that the two
ten-variable restrictions $g_0,g_1$ obtained by fixing the last
coordinate to $0$ and $1$, respectively, are bent, show that
$\daff(g)=5$, and prove that $\rk(T_g(u,\cdot,\cdot))\ge4$ for every
nonzero $u\in\F^{11}$.

\subsubsection{Definition of \texorpdfstring{$g$}{g}}
\label{sec:walsh}

Concatenating two ten-variable cubic bent functions $g_0,g_1:\V\to\F$
with the same cubic part yields an eleven-variable cubic function
$g:\V\times\F\to\F$ given by $g(x,t)=g_0(x)+t(g_0(x)+g_1(x))$. Since
$\daff(g_0),\daff(g_1)\le5$, any $6$-flat on which $g$ is affine must
intersect the two hyperplanes $t=0$ and $t=1$ in parallel $5$-flats
$x_0+U$ and $x_1+U$ (with $x_0,x_1\in\V$ and a $5$-dimensional subspace
$U\le\V$) on which $g_0$ and $g_1$ share the same linear part
$\lambda\in U^*$. Thus $\daff(g)\le5$ holds precisely when no pair
$(U,\lambda)$ is realized simultaneously as the linear part of $g_0$ on
some coset $x_0+U$ and of $g_1$ on some coset $x_1+U$ (and equality
$\daff(g)=5$ holds once either hyperplane $t=0$ or $t=1$ contains a
$5$-flat on which $g$ is affine, as shown in
Lemma~\ref{lem:seed-hyperplane}).

For the explicit function $g:\F^{11}\to\F$ defined below (identifying
$\V\times\F$ with $\F^{11}$ and writing $t:\F^{11}\to\F$ for the last
coordinate functional), the decomposition
$\F^{11}=\F^4\oplus\F^4\oplus\F^2\oplus\F$ arises from the ranks of the
alternating bilinear forms $T_{g,u}=T_g(u,\cdot,\cdot)$, where
$T_g:(\F^{11})^3\to\F$ is the third-difference form of $g$. The rank
$\rk(T_{g,u})$ takes values $0,4,6,8$ on $1,31,240,$ and $1776$
vectors $u\in\F^{11}$, respectively. The $31$ directions of rank $4$
together with $0$ form a $5$-dimensional subspace $A\le\F^{11}$ meeting
$\ker t$ in a $4$-dimensional subspace $A_0$, and the $240$ directions
of rank $6$ together with $A_0$ form an $8$-dimensional subspace
$W\le\ker t$. Choosing complements along the flag
$A_0\subset W\subset\ker t\subset\F^{11}$ (of dimensions
$4,8,10,11$, respectively) produces the coordinates below, in which
all properties of $g$ can be verified directly.

Identify $\F^{11}$ with $\F^4\oplus\F^4\oplus\F^2\oplus\F$ and write
its elements as $z=(a,b,c,t)$ with column vectors
$a=(a_1,\dots,a_4)^\top\in\F^4$, $b=(b_1,\dots,b_4)^\top\in\F^4$,
$c=(c_1,c_2)^\top\in\F^2$, and scalar $t\in\F$. Let
$A_0,B,C\le\F^{11}$ denote the coordinate subspaces of $a,b,c$,
respectively, write $t:\F^{11}\to\F$ also for the last coordinate
functional, and put $A=A_0\oplus\langle e_t\rangle\le\F^{11}$, where
$e_t\in\F^{11}$ is the $t$-coordinate unit vector (so
$A_0=A\cap\ker t$ and $t(A)=\F$). Write
$e_{a_i},e_{b_i},e_{c_i}\in\F^{11}$ for the remaining standard unit
vectors, and identify $\V$ with the coordinate space of $(a,b,c)$ and
with its dual $(\V)^*$ under the standard dot product.

Fix the vector $\ell=(1,0,1,1)^\top\in\F^4$, define the linear map
$L:\F^2\to\F^4$ by $Lc=(c_1,c_1+c_2,c_1,c_2)^\top$ for
$c=(c_1,c_2)^\top\in\F^2$, and define the matrix-valued map
$M:\F^2\to\F^{4\times4}$ by
\[
 M(c)=M_0+c_1M_1+c_2M_2,
\]
where $M_0,M_1,M_2\in\F^{4\times4}$ are the binary matrices listed
below. As verified directly, each $M(c)$ is invertible, and the
inverse map $c\mapsto M(c)^{-1}$ from $\F^2$ to $\F^{4\times4}$ is
affine in $c$:
\[
 M(c)^{-1}=M(00)^{-1}+c_1D_1M^{-1}+c_2D_2M^{-1},
\]
where $D_1M^{-1}=M(00)^{-1}+M(10)^{-1}\in\F^{4\times4}$ and
$D_2M^{-1}=M(00)^{-1}+M(01)^{-1}\in\F^{4\times4}$. With rows listed
left to right, these matrices are
\[
\begin{array}{c|cccc@{\qquad}c|cccc}
 M_0&1111&1001&0101&0100&M(00)^{-1}&0111&0001&1101&0011\\
 M_1&0101&0001&0010&1000&D_1M^{-1}&0011&0100&0001&1000\\
 M_2&1000&0010&0100&0001&D_2M^{-1}&1000&0010&0100&0001
\end{array}
\]
Define $g:\F^{11}\to\F$ by
\begin{align}
 g(a,b,c,t)
 &=a\cdot\bigl(M(c)b+Lc+t\ell\bigr)+Q(b)+c_1b_1b_4+tJ(b)\notag\\
 &\quad+(c_1+c_2+tc_2)(b_1+b_2)+t(b_1+b_4)+c_1c_2+tc_1,
 \label{eq:seed-coordinates}
\end{align}
where $Q,J:\F^4\to\F$ are the quadratic functions
\[
 Q(b)=b_1b_4+b_2b_3+b_2b_4,\qquad J(b)=b_1b_2+b_2b_3+b_3b_4.
\]
The polar $B_J:\F^4\times\F^4\to\F$ has matrix
$\bigl(\begin{smallmatrix}0&1&0&0\\1&0&1&0\\0&1&0&1\\0&0&1&0\end{smallmatrix}\bigr)\in\F^{4\times4}$,
which is nonsingular (determinant $1$). Write $g_0,g_1:\V\to\F$ for the
two ten-variable slices obtained by fixing $t=0,1$, so that
$g=(g_0\parallel g_1)$ is their concatenation, and write $T=T_g$ for
the alternating trilinear third-difference form of $g$.

Direct multiplication verifies that $M(c)M(c)^{-1}=I_4$ for all four
values of $c\in\F^2$, and row reduction verifies that the three
direction matrices $M_1,M_2,M_1+M_2\in\F^{4\times4}$ are invertible.
Thus each slice $g_t$ is a concatenation of four eight-variable
quadratic Maiorana--McFarland bent functions indexed by $c\in\F^2$
sharing the $4$-dimensional $\mathcal M$-subspace $A_0$. Moreover, for
every nonzero $x\in\F^4$, the four vectors $M(c)x\in\F^4$ ($c\in\F^2$)
form an affine $2$-plane avoiding zero, so their linear span has
dimension three. The same holds for the transposes $M(c)^\top x$.
Tabulating $k_c=M(c)^{-1}\ell\in\F^4$ and $M(c)^{-1}Lc\in\F^4$
(coordinates ordered $1$ to $4$) gives
\[
\begin{array}{c|cccc}
 c&00&10&01&11\\ \hline
 k_c=M(c)^{-1}\ell&0100&0111&1001&1010\\
 M(c)^{-1}Lc&0000&1100&0110&1010
\end{array}
\]
In particular $\sum_{c\in\F^2}M(c)^{-1}=0$,
$\sum_{c\in\F^2}M(c)^{-1}Lc=0$, and the only nonempty subset of
$\{k_c:c\in\F^2\}$ with sum zero is the full set. Consequently, for
any affine map $b:\F^2\to\F^4$, any constant vector $\lambda\in\F^4$,
and any function $p:\F^2\to\F$,
\begin{equation}\label{eq:seed-slope}
 M(c)b(c)+Lc=\lambda+\ell p(c)\ \text{for all }c\in\F^2
 \quad\Longrightarrow\quad p\text{ is constant},
\end{equation}
as follows by multiplying by $M(c)^{-1}$ and summing over $c\in\F^2$
(since $\sum_{c\in\F^2} b(c)=0$ for affine $b$, leaving
$\sum_{c\in\F^2} p(c)k_c=0$).

We first verify that the two ten-variable slices of $g$ are bent.

\begin{lemma}\label{lem:seed-bent}
Both ten-variable slices $g_0$ and $g_1$ of $g$ are bent.
\end{lemma}
\begin{proof}
Fix $t\in\F$ and consider a Walsh frequency $(\lambda,\mu,w)$ on
$(a,b,c)$. Summing over $a\in\F^4$ in \eqref{eq:seed-coordinates}
produces a factor $16$ and forces $b(c)=M(c)^{-1}(\lambda+Lc+t\ell)$.
Because $\sum_c M(c)^{-1}=0$ and $\sum_c M(c)^{-1}Lc=0$, the map $b(c)$ is affine
in $c$. Set $\gamma=\lambda+t\ell=(p,q,r,s)^\top$ and write
$b(c)=u+c_1v+c_2v'$. From the matrix array for $M(00)^{-1},D_1M^{-1},D_2M^{-1}$ and the
lookup table for $M(c)^{-1}Lc$,
\begin{align*}
 u&=(q+r+s,\,s,\,p+q+s,\,r+s)^\top,\\
 v&=(r+s+1,\,q+1,\,s,\,p)^\top,\\
 v'&=(p,\,r+1,\,q+1,\,s)^\top.
\end{align*}
The frequency terms $\mu\cdot b(c)+w\cdot c$ are affine in $c$. In
the remaining terms of \eqref{eq:seed-coordinates}, holding $\gamma$
fixed (and using $x^2=x$ in $\F$), the $c_1c_2$-coefficient of the
$t$-multiple is
\[
 B_J(v,v')+v_1+v_2=(q+r+s)+(q+r+s)=0.
\]
For the $t$-independent terms, direct substitution gives
\begin{align*}
 B_Q(v,v')&=1+q+pr+qs,\\
 u_1v'_4+v'_1u_4+v'_1v'_4+v_1v'_4+v'_1v_4&=p+pr+s+qs,\\
 v_1+v_2+v'_1+v'_2&=1+p+q+s,
\end{align*}
representing the $c_1c_2$-coefficients of $Q(b(c))$, $c_1b_1(c)b_4(c)$,
and $(c_1+c_2)(b_1(c)+b_2(c))$, respectively. Adding $1$ from $c_1c_2$
yields total $c_1c_2$-coefficient
\[
 (1+q+pr+qs)+(p+pr+s+qs)+(1+p+q+s)+1=1.
\]
Thus the remaining two-variable sum over $c\in\F^2$ has magnitude two,
giving $|W_{g_t}(\lambda,\mu,w)|=32$.
\end{proof}

Writing $W_{g_t}(u)=32\sg{g_t^*(u)}$ and summing over $t\in\F$ yields
\begin{equation}\label{eq:seed-walsh}
 W_g(u,\beta)=64\sg{g_0^*(u)}\mathbf1_{\{\beta=g_0^*(u)+g_1^*(u)\}},
 \qquad (u,\beta)\in\V\times\F.
\end{equation}
For $k\ge1$ and any Boolean function $H:\F^k\to\F$, define the
iterated indirect-sum functions
$G_k:(\V)^k\times\F^k\to\F$ and $F_H:(\V)^k\times\F^k\times\F^k\to\F$ by
\begin{equation}\label{eq:block}
 F_H(x,t,s)=G_k(x,t)+\sum_{i=1}^k s_it_i+H(s),
 \qquad G_k(x,t)=\sum_{i=1}^k g(x_i,t_i),
\end{equation}
where $x=(x_1,\dots,x_k)\in(\V)^k$, $t=(t_1,\dots,t_k)\in\F^k$, and
$s=(s_1,\dots,s_k)\in\F^k$. More generally, replace $H(s)$ by a Boolean
function $R:\F^k\times\F^{2p}\to\F$ ($p\ge0$). For any Walsh frequency
$(u,\beta,\alpha,v)\in(\V)^k\times\F^k\times\F^k\times\F^{2p}$ on
$(x,t,s,y)$, applying \eqref{eq:seed-walsh} to each block $i$ forces
$s_i=\beta_i+g_0^*(u_i)+g_1^*(u_i)$ and yields
\[
 W(u,\beta,\alpha,v)
 =64^k\sg{\sum_{i=1}^k(g_0^*(u_i)+\alpha_i s_i)}\,
 W_{R(s,\cdot)}(v),
\]
where
$s=(\beta_1+g_0^*(u_1)+g_1^*(u_1),\dots,\beta_k+g_0^*(u_k)+g_1^*(u_k))$
ranges over all of $\F^k$ as $\beta$ varies. Consequently,
$G_k(x,t)+\sum_{i=1}^k s_it_i+R(s,y)$ is bent (magnitude $2^{6k+p}$) if
and only if every slice $R(s,\cdot)$ is bent (with the convention that
when $p=0$, every $0$-variable function is bent, since $|W|=1$). In
particular, $F_H$ is bent for every $H:\F^k\to\F$, and has degree three
whenever $\deg H\le3$ since the cubic terms on each $x_i$ survive.
Inductively, appending one block with variable $s_k$ to a function with
slices $f_0,f_1$ and putting $h_0=g(x_k,t_k)+s_kt_k$, $h_1=h_0+s_k$
produces $f_0+h_0+(f_0+f_1)(h_0+h_1)$, an instance of Carlet's indirect
sum \cite{Car}, \cite[Corollary~2]{HPW}.

\subsubsection{Affine restrictions of \texorpdfstring{$g$}{g}}

The next two results show that $\daff(g)=5$ and that every affine
hyperplane of $\F^{11}$ contains a $5$-flat on which $g$ is affine and
$t$ is constant. The latter property is the hyperplane condition
required by Lemma~\ref{lem:exclusion-remove} to rule out flats whose
projection onto the $g$-block is not surjective.

\begin{lemma}\label{lem:seed-hyperplane}
Every affine hyperplane of $\F^{11}$ contains a $5$-flat on which $t$ is
constant and $g$ is affine.
\end{lemma}
\begin{proof}
Fix a value of $t$ occurring in the hyperplane. Its equation in
$y=(a,b)\in A_0\oplus B$ and $c\in\F^2$ takes the form
$\alpha(y)+\gamma(c)=e$ with linear functionals
$\alpha\in(A_0\oplus B)^*$, $\gamma\in(\F^2)^*$, and constant $e\in\F$.
Choose distinct $c,c'\in\F^2$, both satisfying $\gamma(c)=e$ if
$\alpha=0$ (possible because the nonempty affine solution set of
$\gamma(c)=e$ in $\F^2$ has size $2$ or $4$). On the $8$-space
$A_0\oplus B$, the two resulting quadratics in $y$ have nonsingular
polars $B_0,B_1:(A_0\oplus B)^2\to\F$ with nonsingular sum $B_0+B_1$,
since their cross matrices and sum are $M(c)$, $M(c')$, and
$M(c)+M(c')$.

We show that $B_0$ and $B_1$ admit a common Lagrangian (a
$4$-dimensional totally isotropic subspace) $U\subseteq\ker\alpha$.
Viewing $B_0,B_1$ as invertible linear maps
$A_0\oplus B\to(A_0\oplus B)^*$, set $S=B_0^{-1}B_1$. Put
$v=B_0^{-1}\alpha$ if $\alpha\ne0$, and let $v\in A_0\oplus B$ be any
nonzero vector otherwise. The cyclic span $W$ of $v$ under $S$ is
totally isotropic for both forms: since $S$ is self-adjoint for $B_0$,
we have $B_0(S^iv,S^jv)=B_0(v,S^{i+j}v)$, which vanishes by alternation
of $B_0$ when $i+j$ is even and of $B_1$ when $i+j$ is odd. Because $W$
is invariant under $S$ and $S^{-1}$, it shares the same orthogonal
complement $W^\perp$ for both forms, and the induced forms on the
quotient $W^\perp/W$ remain nonsingular. Repeating on $W^\perp/W$ and
lifting back to $A_0\oplus B$ yields a common Lagrangian $U$ containing
$W$. When $\alpha\ne0$, the inclusion $B_0^{-1}\alpha\in W\subseteq U$
implies $U\subseteq W^\perp\subseteq\ker\alpha$.

For each quadratic, the linear part on a coset $y+U$ runs once through
$U^*$ as $y$ varies modulo $U$, because shifting by $y$ changes the
slope by $B_i(y,\cdot)|_U$. If $\alpha\ne0$, both $B_0^{-1}\alpha$ and
$B_1^{-1}\alpha$ lie in $U$ and are linearly independent because
$B_0+B_1$ is nonsingular. Prescribing the values of a common linear
part on these two vectors prescribes $\alpha(y)$ independently on the
two cosets, up to their slopes at zero. Thus we can choose one coset
$y_0+U$ at $c$ and one coset $y_1+U$ at $c'$, both inside the
hyperplane, on which the two quadratics have the same linear part on
$U$. Since any two constants in $\F$ differ by an affine function of
the fifth direction joining the two cosets, their union is the required
$5$-flat.
\end{proof}

\begin{proposition}\label{prop:seed-nu}
$\daff(g)=5$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:seed-hyperplane} gives $\daff(g)\ge5$. To exclude a
$6$-flat $L\subseteq\F^{11}$ on which $g$ is affine, observe that $t$
must vary on $L$ (since the ten-variable restrictions $g_0,g_1$ are
bent). In the coordinates $(a,b,c,t)\in\F^4\oplus\F^4\oplus\F^2\oplus\F$
of \eqref{eq:seed-coordinates}, $g$ restricts to a quadratic function
on each $(c,t)$-coset of the $8$-dimensional space $A_0\oplus B$ with
nonsingular polar form, so the fibers of the projection of $L$ onto
$(c,t)\in\F^2\times\F$ have dimension at most $4$. This leaves only
three possibilities for the image: dimension $3$, dimension $2$ with
two values of $c$, and dimension $2$ with all four values of $c$. We
rule out each case by comparing the linear parts of $g$ in $a$ across
$c$ and $t$.

Suppose for contradiction that $g$ is affine on a $6$-flat
$L\subseteq\F^{11}$. Let $m_0$ be the dimension of the projection of
$L$ onto $(c,t)\in\F^2\times\F$, and let $F\le A_0\oplus B$ be the
direction subspace of the fibers of this projection. Since every slice
polar is nonsingular, $\dim F=6-m_0\le4$, so $m_0\in\{2,3\}$. As noted
above, $t$ varies on $L$. Write $\pi_B:A_0\oplus B\to B$ for the
coordinate projection onto $B$, and put $S=\pi_B F\le\F^4$ and
$R=F\cap A_0\le\F^4$. Isotropy of $F$ gives $M(c)S\subseteq R^\perp$
for every occurring $c\in\F^2$ (taking orthogonal complements in $\F^4$).

\emph{Case 1: $m_0=3$ (all four values of $c$ and both $t$ occur).}
Varying $t$ at fixed $c$ gives $B_J|_{S\times S}=0$, so
$\dim S\le2$. If $\dim S=1$, the four images $M(c)s$ of a generator
$s\in S\setminus\{0\}$ span a $3$-dimensional subspace inside the
$2$-dimensional space $R^\perp$, which is impossible. If $\dim S=2$,
the four images $M(c)^\top r$ of a generator $r\in R\setminus\{0\}$ span
a $3$-dimensional subspace inside the $2$-dimensional space $S^\perp$,
which is also impossible. Thus $S=0$, $\dim R=3$, and on $L$ the
coordinate $b=b(c,t)$ is an affine function $\F^2\times\F\to\F^4$.
Matching slopes on $R$ across $t=0,1$ yields
$M(c)d_b+\ell\in R^\perp$ (a $1$-dimensional subspace), where
$d_b=b(c,0)+b(c,1)\in\F^4$ is constant. Since
$\operatorname{span}\{M(c)d_b:c\in\F^2\}$ has dimension three whenever
$d_b\ne0$, we must have $d_b=0$ and $R^\perp=\langle\ell\rangle$.
Matching slopes on $R$ across $c\in\F^2$ at $t=0$ then yields
\eqref{eq:seed-slope}, so $M(c)b(c)+Lc=\lambda'$ for a constant
$\lambda'\in\F^4$. Setting $\lambda=\lambda'+t\ell$ in the calculation
of Lemma~\ref{lem:seed-bent} shows that on an affine section over
$c\in\F^2$ at fixed $t$, the term $a\cdot(\lambda'+t\ell)$ is affine
while the remaining polynomial in $c$ has $c_1c_2$-coefficient $1$,
contradicting affineness.

\emph{Case 2: $m_0=2$ and only two values $c,c'\in\F^2$ occur.}
Both values of $t$ occur at each of $c,c'$, so again $\dim S\le2$.
Since $\dim R+\dim S=4$, we have $M(c)S=M(c')S=R^\perp$ and
$(M(c)+M(c'))S=R^\perp$. Take an affine section of $L$ over $(c,t)$,
and let $x\in\F^4$ be its constant change in $b$ when $t$ flips.
Matching slopes on $R$ gives $M(c)x+\ell,M(c')x+\ell\in R^\perp$.
Adding these shows $(M(c)+M(c'))x\in R^\perp$, so $x\in S$ and hence
$\ell\in R^\perp$. Thus $S$ contains the distinct nonzero vectors
$k_c,k_{c'}\in\F^4$ and is spanned by them. In the table for $k_c$, only
the pairs $\{00,11\}$ and $\{10,01\}$ are orthogonal for $B_J$. For
these pairs, $(M(c)k_{c'},M(c')k_c)$ equals $(0100,0001)$ and
$(1111,1010)$, respectively. In both cases the two vectors are nonzero
(by invertibility of $M(c)$ and $M(c')$) and differ by
$0101\notin\langle\ell\rangle$, contradicting the fact that both must
represent the unique nonzero element of $R^\perp/\langle\ell\rangle$.

\emph{Case 3: $m_0=2$ and all four values of $c\in\F^2$ occur.}
Then $t=v+uc_1+\mu c_2$ on $L$ for constants $v,u,\mu\in\F$ with
$(u,\mu)\ne(0,0)$. If $S$ and $R$ were both nonzero, the
$3$-dimensional spans of $\{M(c)s:c\in\F^2\}$ and
$\{M(c)^\top r:c\in\F^2\}$ would give $\dim S\ge3$ and $\dim R\ge3$,
contradicting $\dim R+\dim S=4$. If $S=0$, matching slopes on $A_0$
gives \eqref{eq:seed-slope} with $p(c)=t$, impossible since $t$ is
nonconstant. Hence $\dim S=4$, $R=0$, and $L$ is given by $a=Pb+d(c)$
for a matrix $P\in\F^{4\times4}$ and an affine map $d:\F^2\to\F^4$.

Matching the off-diagonal parts of $b^\top P^\top M_ib$ for $i=0,1,2$
to $Q+vJ$, $b_1b_4+uJ$, and $\mu J$ means equating the alternating
matrix $P^\top M_i+M_i^\top P$ to the corresponding polar matrix. Since
$M_2=M_2^\top=M_2^{-1}$, write $U=M_2^\top P\in\F^{4\times4}$ so that
$P=M_2U$. Then $U+U^\top=\mu B_J$ determines all entries below the
diagonal from those above it. Setting $p=U_{11}$, $q=U_{13}$, and
$z=p+v+\mu$, the $M_1$ equations determine $U_{24}=p+u$,
$U_{34}=U_{12}$, $U_{44}=1+p+q$, $U_{22}=q+u$,
$U_{14}=U_{12}+U_{23}+\mu$, and $U_{33}=p+q$, while the $(1,2)$ and
$(1,4)$ entries of the $M_0$ equation force $U_{12}=z$ and
$U_{14}=1+p+\mu+q$. Thus
\[
 U=\begin{pmatrix}
 p&z&q&1+p+\mu+q\\
 p+v&q+u&1+v+\mu+q&p+u\\
 q&1+v+q&p+q&z\\
 1+p+\mu+q&p+u&p+v&1+p+q
 \end{pmatrix},
\]
which satisfies all remaining $M_0$ equations as well.

The linear part in $b$ on $L$ is $M(c)^\top d(c)+\lambda(c)$, where
$\lambda:\F^2\to\F^4$ is defined by
\[
 \lambda(c)=\operatorname{diag}(P^\top M(c))+P^\top(Lc+t\ell)
 +(c_1+c_2+tc_2)(1,1,0,0)^\top+t(1,0,0,1)^\top,
\]
with the diagonal term accounting for $b_i^2=b_i$ in $\F$. Constancy of
this linear part gives $M(c)^\top d(c)+\lambda(c)=\gamma$ for a
constant $\gamma\in\F^4$, so $d(c)=M(c)^{-\top}(\gamma+\lambda(c))$.
Because $d(c)$ is affine and $\sum_{c\in\F^2} M(c)^{-\top}=0$, summing
over $c\in\F^2$ yields $w=\sum_{c\in\F^2}M(c)^{-\top}\lambda(c)=0$.
Writing $Z=P^\top\ell+(1,0,0,1)^\top\in\F^4$ and letting
$\lambda_1,\lambda_2,\lambda_{12}\in\F^4$ be the coefficients of
$c_1,c_2,c_1c_2$ in $\lambda(c)$, substitution yields
\begin{align*}
 Z&=(p+q+\mu+v,\,q+v+\mu,\,1+p+\mu,\,1+p+\mu+u)^\top,\\
 \lambda_1&=(z,\,v+u,\,p,\,p+u)^\top+uZ,\\
 \lambda_2&=(v,\,p+\mu,\,p+v,\,z)^\top+\mu Z,\\
 \lambda_{12}&=u(1,1,0,0)^\top.
\end{align*}
Hence
\[
 w=(D_2M^{-1})^\top\lambda_1+(D_1M^{-1})^\top\lambda_2
 +uM(1,1)^{-\top}(1,1,0,0)^\top.
\]
Direct expansion gives $w_2+w_4=u+\mu$ and $w_1+w_3+w_4=u$
unconditionally, forcing $u=\mu=0$, a contradiction.
\end{proof}

\subsubsection{Contractions of \texorpdfstring{$T_g$}{T\_g}}

We also record bounds on the ranks of the contractions $T_{g,u}$ and
on the dimensions of subspaces on which $T_g$ vanishes identically,
which will be used to verify $\rad(T_f)=\{0\}$ and compute $\ind(f)$
in later constructions $f$.

\begin{lemma}\label{lem:seed-expansion}
The block $g$ satisfies the following properties.
\begin{enumerate}
\item For every nonzero $x\in\F^{11}$, the contraction $T_x=T(x,\cdot,\cdot)$
has rank at least four.
\item If nonzero subspaces $U,V\le\F^{11}$ satisfy $T(U,V,\F^{11})=0$, then
$\dim U+\dim V\le10$, with equality only for $U=V=A$.
\item We have $T(A,A,\F^{11})=0$, $D_{e_{a_1}}D_{e_t}g\equiv1$, and
$D_uD_vg\equiv0$ for all $u,v\in A_0$. In particular, $A_0\le\ker t$ is
a $4$-dimensional $\mathcal M$-subspace of $g$.
\end{enumerate}
\end{lemma}
\begin{proof}
Item~(3) follows directly from \eqref{eq:seed-coordinates} (noting the
term $a_1t$ from $t\ell$). For item~(1), write $x=(a,b,c,t)\ne0$. If
$c\ne0$, the restriction of $T_x$ to $A_0\oplus B$ is an $8\times8$
alternating matrix with zero $A_0\times A_0$ block and invertible cross
block $c_1M_1+c_2M_2$, so it has rank eight. If $c=0$ and $b\ne0$, the
$A_0$--$C$ pairing maps $w\in C$ to $(w_1M_1+w_2M_2)b$ and therefore
has rank two, while $A_0$ is totally isotropic and orthogonal to
$\langle e_t\rangle\oplus B$ under $T_x$. Splitting off two hyperbolic
pairs between $A_0$ and $C$ (orthogonalizing $\langle e_t\rangle\oplus B$
against $C$ by adding vectors of $A_0$, which leaves the form on
$\langle e_t\rangle\oplus B$ unchanged) leaves the pairing between
$e_t$ and $B$, namely $B_J(b,\cdot)\ne0$, of rank two; thus
$\rk(T_x)\ge6$. If $0\ne x\in A_0$, then $A_0$ is totally isotropic
and the $B$--$C$ pairing has rank two, giving rank four. Finally, if
$x\in A\setminus A_0$, the restriction of $T_x$ to $B$ equals
$B_J$, which has rank four.

For item~(2), suppose $U,V\le\F^{11}$ are nonzero and satisfy $T(U,V,\F^{11})=0$.
Since $V\subseteq\ker T_x$ for every $x\in U$, item~(1) bounds each
dimension by seven. If $\dim U\ge6$, then every $y\in V$ satisfies
$\rk(T_y)\le5$, so $V\subseteq A$. If in addition $\dim V\ge3$, pick a
nonzero $y_0\in V\cap A_0$. Then $T(x,y_0,\F^{11})=0$ forces the
$C$-component of every $x\in U$ to vanish. If $t(V)\ne0$, pick
$y_1\in V$ with $t(y_1)=1$; testing $T(x,y_1,B)=0$ gives
$B_J(b(x),\cdot)=0$. Otherwise $V\subseteq A_0$, and for every
$w\in\F^2$ the vector $(w_1M_1+w_2M_2)b(x)$ must lie in the annihilator
of $V$ in $\F^4$, which has dimension at most one; since
$\operatorname{span}\{(w_1M_1+w_2M_2)b(x):w\in\F^2\setminus\{0\}\}$
has dimension two whenever $b(x)\ne0$ (since $M_1,M_2,M_1+M_2$ are
invertible), we again get $b(x)=0$. Thus
$U\subseteq A$, contradicting $\dim U\ge6$. If instead $\dim V\le2$,
then $\dim U+\dim V\le7+2=9$. By symmetry, $\dim U+\dim V\le10$, with
equality only when $\dim U=\dim V=5$.

In the case $\dim U=\dim V=5$, the rank-eight bound forces
$U,V\subseteq A\oplus B$. If $U\not\subseteq A$, then every
$x\in U\setminus A$ has $\rk(T_x)=6$ and hence $V=\ker T_x$ contains
$x$; since $U\setminus A$ spans $U$, this gives $U=V$. By symmetry,
$U=V$ whenever either subspace fails to lie in $A$. A common $5$-space
cannot lie in $A_0\oplus B$, because contraction by any nonzero vector
of $C$ is symplectic on that $8$-space. Thus $t$ varies on $U$. Pairing
a vector $u_0\in U$ with $t(u_0)=1$ against $U\cap\ker t$ and testing
on $B$ forces $U\cap\ker t=A_0$ by nonsingularity of $B_J$. Testing
the pairing of $u_0$ with $A_0$ on $C$ then gives
$M_1b(u_0)=M_2b(u_0)=0$, forcing $b(u_0)=0$ by invertibility of $M_1$
and hence $U=A$.
\end{proof}

\subsection{Reduction lemmas for indirect sums}
\label{sec:tools}

This subsection develops three general tools used throughout the rest
of the paper. First, Lemma~\ref{lem:exclusion-remove} rules out a
$d$-flat on which an indirect sum $b(x,l(v))+\psi(v)$ (with
$|W_\psi(\mu)|\le2^{d-5}$) is affine when its projection onto the
$11$-dimensional direct summand $\F^{11}$ is not surjective (reducing
it to a $(d-5)$-flat on which $\psi$ is affine). For the $22$-variable
indirect sum $N_{22}$ in Section~\ref{sec:twoblock} (at $d=11$), this
forces any $11$-flat on which $N_{22}$ is affine to be the graph of an
affine bijection between the two $\F^{11}$ factors. Second,
Lemma~\ref{lem:extend} extends a $2m$-variable function $f:\F^{2m}\to\F$
to a $2(m+p)$-variable function $F:\F^{2(m+p)}\to\F$ satisfying
$(m+p)-\daff(F)=m-\daff(f)$. Third, Theorem~\ref{th:index} gives an
exact formula for the linearity index of an iterated indirect sum.

\subsubsection{Eliminating a block}

We begin with two elementary restriction bounds needed in the proof of
Lemma~\ref{lem:exclusion-remove}.

\begin{lemma}\label{lem:bal-quad}
Let $q:\F^n\to\F$ be a balanced quadratic Boolean function whose polar
$B_q$ has rank $2r$. Every flat on which $q$ is constant has
dimension at most $n-r-1$.
\end{lemma}
\begin{proof}
The radical $R=\rad(B_q)$ has dimension $n-2r$, so any totally
isotropic subspace $U$ for $B_q$ has dimension at most
$(n-2r)+r=n-r$, with equality only when $R\subseteq U$. The map
$v\mapsto q(v)+q(0)$ is linear on $R$. If it vanished identically on
$R$, then $q$ would descend to a quadratic function with nonsingular
polar on $\F^n/R$, which is bent and hence unbalanced. Thus there
exists $v_0\in R$ with $q(v_0)+q(0)=1$. Any flat $y+U$ on which $q$ is
constant has $U$ totally isotropic for $B_q$, and cannot contain
$v_0$ in $U$ since $q(y+v_0)+q(y)=q(v_0)+q(0)=1$. Hence
$R\not\subseteq U$, so $\dim U\le n-r-1$.
\end{proof}

\begin{lemma}\label{lem:small-affine}
Every Boolean function $f:\F^d\to\F$ with $0\le d\le4$ is affine on a
flat of dimension at least $\lceil d/2\rceil$.
\end{lemma}
\begin{proof}
For $d=0$ a point gives an affine restriction, and for $d\in\{1,2\}$ a
line does. For $d=3$, take two $2$-flats $P_1,P_2\subseteq\F^3$ meeting
in a line, say $P_1=\{\ell_1=0\}$ and $P_2=\{\ell_2=0\}$ for distinct
affine forms $\ell_1,\ell_2:\F^3\to\F$. Then their symmetric difference
$P_1\triangle P_2=\{\ell_1+\ell_2=1\}$ is a third $2$-flat, and the
Hamming weights of the restrictions of $f$ to $P_1$, $P_2$, and
$P_1\triangle P_2$ sum to $2|f^{-1}(1)\cap(P_1\cup P_2)|$ (hence $0$
modulo $2$), so these three Hamming weights cannot all be odd. A
$2$-flat on which $f$ has even Hamming weight yields an affine
restriction of $f$ (a Boolean function on a $2$-flat is affine if and
only if its weight is even). For $d=4$, restrict to a $3$-flat and
apply the case $d=3$.
\end{proof}

We also recall a consequence of Parseval's identity. Suppose
$f:V\to\F$ has $|W_f(\lambda)|\le2^a$ for all $\lambda\in V^*$, and let
$P\subseteq V$ be a $p$-flat. If $D_uf|_P$ is constant for every $u$ in
a $k$-dimensional subspace $K\le\operatorname{dir}P$, then
\begin{equation}\label{eq:exclusion-walsh}
 p+k\le2a.
\end{equation}
Indeed, by \eqref{eq:poisson}, every Walsh coefficient of $f|_P$ (in
affine coordinates on $P$) has magnitude at most $2^a$. The constant
derivatives define a linear functional on $K$; subtracting an affine
extension $\alpha:P\to\F$ makes $f|_P+\alpha$ invariant under $K$, so
it descends to a function $\bar f$ on the $(p-k)$-dimensional affine
quotient $P/K$. For any character $\mu$ of $\operatorname{dir}P/K$,
summing over cosets of $K$ gives $W_{\bar f}(\mu)=2^{-k}W_{f|_P+\alpha}(\mu)$,
which has magnitude at most $2^{a-k}$. By Parseval's identity, the root
mean square of $|W_{\bar f}|$ is $2^{(p-k)/2}$, yielding
\eqref{eq:exclusion-walsh}. Moreover, equality in
\eqref{eq:exclusion-walsh} forces $\bar f$ to be bent on $P/K$.

Combining Lemmas~\ref{lem:bal-quad} and~\ref{lem:small-affine} with
\eqref{eq:exclusion-walsh} yields Lemma~\ref{lem:exclusion-remove}.

\begin{lemma}\label{lem:exclusion-remove}
Let $b:\F^{11}\to\F$ be an eleven-variable Boolean function on
$\F^{11}=\V\times\F$ (with last coordinate $t$) such that:
\begin{enumerate}
\item[(a)] both ten-variable slices $b_0,b_1:\V\to\F$ are bent;
\item[(b)] $\daff(b)=5$ and $\rk(T_{b,u})\ge4$ for every nonzero
$u\in\F^{11}$ (with $\deg b\le3$);
\item[(c)] every affine hyperplane of $\F^{11}$ on which $b$ restricts to a
bent function contains a $5$-flat on which $t$ is constant and $b$ is
affine.
\end{enumerate}
Let $l:Z\to\F$ be a linear functional on a finite-dimensional binary
vector space $Z$ (possibly $l\equiv0$), and let $\psi:Z\to\F$ satisfy
$|W_\psi(\mu)|\le2^{d-5}$ for all $\mu\in Z^*$. If
$b(x,l(v))+\psi(v)$ ($x\in\V$, $v\in Z$) is affine on a $d$-flat
$L\subseteq\V\times Z$ whose projection $P$ onto $(x,l(v))\in\F^{11}$ is a
proper flat of $\F^{11}$, then $\psi$ is affine on a $(d-5)$-flat on which
$l$ is constant.
\end{lemma}
\begin{proof}
Note that $d\ge5$ is implicit from the Walsh bound (since
$|W_\psi(\mu)|\le2^{d-5}$ forces $2^{d-5}\ge2^{\dim Z/2}\ge1$). Write
$t=l(v)$, denote by $\pi_{11}:\V\times Z\to\F^{11}$ and $\pi_Z:\V\times Z\to Z$
the projections $(x,v)\mapsto(x,l(v))$ and $(x,v)\mapsto v$, and put
$K_x=\ker(\pi_Z|_{\operatorname{dir}L})$ and
$K'=\ker(\pi_{11}|_{\operatorname{dir}L})$. Identify $K_x$ with its
image in $\operatorname{dir}P\cap\ker t\le\F^{11}$ and $K'$ with its image
in $\operatorname{dir}P'$, where $P'=\pi_Z(L)$. Set $k_x=\dim K_x$,
$p=\dim P\le10$, and $\epsilon=\dim t(\operatorname{dir}P)\in\{0,1\}$.
Every derivative of $b$ along $K_x$ is constant on $P$. Applying
\eqref{eq:exclusion-walsh} to the ten-variable bent slice $b_t$ on a
nonempty constant-$t$ slice of $P$ (dimension $p-\epsilon$) gives
$p-\epsilon+k_x\le10$.

On the other side, $\dim P'=d-k_x$, $\dim K'=d-p$, and $\psi|_{P'}$
has constant derivatives along $K'$. Applying
\eqref{eq:exclusion-walsh} to $\psi$ on $P'$ gives
$(d-k_x)+(d-p)\le2(d-5)$, so
\begin{equation}\label{eq:exclusion-dims}
 10\le p+k_x\le10+\epsilon.
\end{equation}

We note that if $k_x>0$, then $p\le8$. Indeed, any nonzero $u\in K_x$
satisfies $t(u)=0$, so $D_ub$ is balanced on each $t$-slice (by
bentness of $b_t$) and hence balanced on $\F^{11}$, with polar rank
$2r\ge4$ by assumption~(b). Since $D_ub$ is constant on $P$,
Lemma~\ref{lem:bal-quad} gives $p\le11-r-1\le8$.

Suppose $p+k_x=11$. Then $\epsilon=1$, so $k_x=11-p\ge1$ since
$p\le10$; the preceding bound then forces $p\le8$ and hence $3\le k_x\le5$ (since $p-\epsilon+k_x\le10$ and $p\ge k_x+\epsilon$
give $2k_x\le10$). Equality
holds in \eqref{eq:exclusion-walsh} on both $t$-slices of $P$. Since
the constant-derivative linear functional on $K_x$ is identical across
all of $P$, subtracting a single affine extension on $P$ makes both
slices descend to bent functions on parallel affine spaces of dimension
$2s=10-2k_x\in\{0,2,4\}$. Any bent function on at most four variables
has degree at most two (for $s=2$, every coordinate hyperplane
restriction has Walsh coefficient at $0$ in $\{0,\pm4\}$ and hence even
weight, ruling out cubic terms, while even total weight rules out the
quartic term; for $s\le1$ this is trivial). Their two nonsingular
polars on the common $2s$-dimensional direction space admit a common
totally isotropic $s$-space $U$ (for $s=2$, pick a nonzero vector and
an independent vector orthogonal to it for both forms; for $s\le1$ this
is immediate). By nonsingularity, choosing suitable cosets of $U$ in
the two parallel slices matches their linear parts on $U$. Their union
is an $(s+1)$-flat on which the corrected function is affine; lifting
along $K_x$ yields an affine flat of $b$ of dimension $s+1+k_x=6$,
contradicting $\daff(b)=5$.

Hence $p+k_x=10$ (in particular $p-k_x=2(p-5)\ge0$, so $p\ge5$).
Equality holds in \eqref{eq:exclusion-walsh} on $P'$. Let $\alpha_1$ be
an affine function on $P$ extending the constant-derivative functional
of $b|_P$ on $K_x$, and let $\alpha_2$ be an affine function on $P'$
extending the constant-derivative functional of $\psi|_{P'}$ on $K'$.
Then $b|_P+\alpha_1$ is invariant under $K_x$ and descends to
$\bar b$ on $P/K_x$, while $\psi|_{P'}+\alpha_2$ is invariant under
$K'$ and descends to a bent function $\bar\psi$ on $P'/K'$. The
projections from $L$ to $P/K_x$ and to $P'/K'$ share the exact same
direction kernel $K_x\oplus K'$, so they are affinely isomorphic.
Because $b(x,l(v))+\psi(v)$ is affine on $L$, the functions $\bar b$
and $\bar\psi$ differ by an affine function under this isomorphism. In
particular, $\bar b$ is bent on the $2(p-5)$-dimensional affine space
$P/K_x$.

We claim that $P$ contains a $5$-flat $R$ with $K_x\le\operatorname{dir}R$,
on which $t$ is constant and $b$ is affine. If $p=10$, then $k_x=0$,
so $b|_P$ differs from $\bar b$ by an affine summand and is therefore
bent on the hyperplane $P$, and assumption~(c) gives $R$. The case $p=9$ is impossible because then $k_x=1>0$. For
$5\le p\le8$, set $s=p-5\in\{0,1,2,3\}$. Since $K_x\subseteq\ker t$,
the functional $t$ descends to $P/K_x$, and it suffices to find an
$s$-flat in $P/K_x$ on which $t$ is constant and $\bar b$ is affine.
For $s=0$ take a point. Otherwise restrict $\bar b$ to a hyperplane
$H_0\subseteq P/K_x$ of constant $t$ (arbitrary if $t$ is already
constant on $P/K_x$). In affine coordinates on $H_0$, every Walsh
coefficient of $\bar b|_{H_0}$ lies in $\{0,\pm2^s\}$ by
\eqref{eq:poisson}, with exactly $2^{2s-2}$ nonzero entries by
Parseval's identity. Its support contains an $(s-1)$-flat $\lambda+U$
on which the Walsh signs equal $\sg{a(w)}$ for some affine
$a:\lambda+U\to\F$: take one point for $s=1$, two points for $s=2$,
and for $s=3$ observe that the $\binom{16}{2}=120$ unordered pairs
among the $16$ support points produce at most $31$ nonzero
differences; some difference $v$ occurs in at least four pairs (which
are pairwise disjoint since $x+v=y$ uniquely pairs points), so two of
those pairs share the same sign product and form a $2$-plane whose four
sign bits have even sum. Twisting $\bar b|_{H_0}$ by $\lambda$ and
applying \eqref{eq:poisson} on a coset $y_0+U^\perp$ aligning the signs
with $a(w)$ gives a normalized restricted Walsh coefficient of magnitude
$2^{-(2s-1)}\cdot2^{s-1}\cdot2^s=1$, so $\bar b$ is affine on that
$s$-flat of $H_0$. Lifting by $K_x$ produces $R$.

Finally, the preimage $\pi_{11}^{-1}(R)\cap L$ is a flat of dimension
$d-p+5$. Because $K_x\le\operatorname{dir}R$, projecting this preimage
onto $Z$ loses exactly $k_x$ dimensions. On the projected flat, $l$ is
constant and subtracting $b|_R$ (taking an affine section over the
projected flat) shows that $\psi$ is affine. Its dimension is
$d-p+5-k_x=d-5$.
\end{proof}

By Lemma~\ref{lem:seed-bent}, Proposition~\ref{prop:seed-nu},
Lemma~\ref{lem:seed-expansion}, and Lemma~\ref{lem:seed-hyperplane},
the block $g$ satisfies hypotheses~(a)--(c) of
Lemma~\ref{lem:exclusion-remove}. (We verify the same hypotheses for
the second block $h$ in Lemma~\ref{lem:second}.)

\subsubsection{Extensions preserving \texorpdfstring{$m-\daff(f)$}{m - dim\_aff(f)}}

Canteaut, Daum, Dobbertin, and Leander \cite[Lemma~25]{CDDL} showed
that adding a product of two fresh variables preserves weak normality in
both directions. The next lemma gives the exact behavior of $\daff$
under a more general coupling with an affine selector and an arbitrary
function of one block.

\begin{lemma}\label{lem:extend}
Let $X$ be a finite-dimensional binary vector space, let $f:X\to\F$ be
a Boolean function, let $l:X\to\F$ be affine, and let $p\ge0$ be an
integer. Let $\Gamma_0,\Gamma_1\in\F^{p\times p}$ be invertible binary
matrices. For every Boolean function $q:\F^p\to\F$, the function
$F:X\times\F^p\times\F^p\to\F$ defined by
\[
 F(x,u,v)=f(x)+u\cdot(\Gamma_{l(x)}v)+q(u)
\]
satisfies $\daff(F)=\daff(f)+p$.
\end{lemma}
\begin{proof}
Setting $u=0$ yields $\daff(F)\ge\daff(f)+p$. Conversely, let $L$ be a
$d$-flat on which $F$ is affine. Let $P$ be its projection onto $X$, let
$K$ be the direction of the fibers in $\F^p\times\F^p$, let $U$ be the
projection of $K$ onto the $u$-coordinates, and let
$V_0=\{v\in\F^p:(0,v)\in K\}$. Then $\dim P=d-\dim U-\dim V_0$. Choose
an affine section $(x,u(x),v(x))$ of $L$ over $P$. Differentiating
along $(0,0,v_0)$ for $v_0\in V_0$ shows that the dot-product
functional $v_0\mapsto(\Gamma_{l(x)}^\top u(x))\cdot v_0$ is
independent of $x\in P$. Fix $x_0\in P$, put
$\lambda=\Gamma_{l(x_0)}^\top u(x_0)$, and set
$u'_i=\Gamma_i^{-\top}\lambda$ for $i\in\F$. Because $l(x)\in\F$, the
map $x\mapsto u'_{l(x)}=u'_0+l(x)(u'_0+u'_1)$ is affine, so
\[
 \phi(x)=u(x)-u'_{l(x)}\pmod U
\]
is affine on $P$ and vanishes at $x_0$.

For any $(u_0,v_1)\in K$ and any $v_0\in V_0$, the mixed second
difference of $F$ along $(0,u_0,v_1)$ and $(0,0,v_0)$ equals
$u_0\cdot(\Gamma_{l(x)}v_0)$, which must vanish for every occurring
value $i=l(x)$. Hence $U\subseteq(\Gamma_iV_0)^\perp$ for each
occurring $i$. On each nonempty slice $l(x)=i$, the image $\phi(P^{(i)})$
lies in $(\Gamma_iV_0)^\perp/U$, which has dimension
$p-\dim V_0-\dim U$. Let $D\le(\Gamma_{l(x_0)}V_0)^\perp/U$ be the
direction space of $\phi(P^{(l(x_0))})$ (which equals $\phi(P^{(l(x_0))})$
since $x_0\in P^{(l(x_0))}$). If both values of $l$ occur on $P$, the
other slice image is a translate $b_0+D\subseteq(\Gamma_{1-l(x_0)}V_0)^\perp/U$,
so the whole image $\phi(P)=D\cup(b_0+D)$ is contained in the affine
span $D+\langle b_0\rangle\subseteq(\Gamma_{1-l(x_0)}V_0)^\perp/U$. In
all cases, $\dim\phi(P)\le p-\dim V_0-\dim U$.

Hence the nonempty fiber $P_*=\phi^{-1}(0)$ has dimension at least
$\dim P-(p-\dim V_0-\dim U)=d-p$. Using a linear right inverse of the
projection $K\to U$ to lift the affine residual $u'_{l(x)}-u(x)\in U$
into $K$, we obtain an affine section $(x,u'_{l(x)},\tilde v(x))$ of
$L$ over $P_*$. On that section,
\[
 u'_{l(x)}\cdot\bigl(\Gamma_{l(x)}\tilde v(x)\bigr)+q(u'_{l(x)})
 =\lambda\cdot\tilde v(x)+q(u'_{l(x)}),
\]
which is affine because $l(x)$ takes values in $\F$. Thus $f$ is affine
on $P_*$, giving $\daff(f)\ge d-p$.
\end{proof}

As an immediate application, non-weakly normal bent functions exist in
every algebraic degree $d\ge4$ \cite{PP}: starting from the
$14$-variable quartic bent function $f$ of \cite[Fact~22]{CDDL}, apply
Lemma~\ref{lem:extend} with $p=d$, $\Gamma_0=\Gamma_1=I_d$, and
$q(u)=u_1\cdots u_d$. The resulting function on $\F^{14+2d}$ has degree
$d$ (the variables $u$ are disjoint from $x$), is bent (summing over
$v$ in the Walsh transform fixes $u$), and satisfies
$m-\daff(F)=7-\daff(f)>0$ (where $m=7+d$).

\subsubsection{Linearity index of iterated indirect sums}

Determining the linearity index of secondary constructions from their
constituents is raised in \cite[Open Problem~17]{Survey}. The next
theorem gives an exact formula for the disjoint-variable coupling in
\eqref{eq:block}, with no restriction on algebraic degree.

\begin{theorem}\label{th:index}
Let $k\ge1$, let $X_1,\dots,X_k,Y$ be finite-dimensional binary vector
spaces, let $f_i:X_i\to\F$ be Boolean functions with linear functionals
$t_i\in X_i^*$, and let $R:\F^k\times Y\to\F$ be a Boolean function.
For $J\subseteq\{1,\dots,k\}$, put $D_J=\{(s,y)\in\F^k\times Y:s_i=0
\text{ for all }i\in J\}$. Then
\begin{align}
 &\ind\left(\sum_{i=1}^k\bigl(f_i(x_i)+s_it_i(x_i)\bigr)+R(s,y)\right)\notag\\
 &=\max_{J\subseteq\{1,\dots,k\}}\left(
 \sum_{i\in J}\ind(f_i)+\sum_{i\notin J}\ind_{\ker t_i}(f_i)
 +\ind_{D_J}(R)\right).
 \label{eq:index-formula}
\end{align}
\end{theorem}
\begin{proof}
For the lower bound, fix $J\subseteq\{1,\dots,k\}$, choose maximum-dimensional
$\mathcal M$-subspaces $W_i\le X_i$ (inside $\ker t_i$ for $i\notin J$)
and $W_R\le D_J$, and form $(\bigoplus_i W_i)\oplus W_R$. For each $i$,
the coupling polar of $s_it_i(x_i)$ vanishes on $W_i\times W_R$ because
either $s_i=0$ on $W_R$ (for $i\in J$) or $t_i=0$ on $W_i$ (for
$i\notin J$). Hence the direct sum is an $\mathcal M$-subspace of the
total function.

Conversely, let $W$ be an $\mathcal M$-subspace of the sum, with
projections $P_i\le X_i$ and $U\le\F^k\times Y$. Fix a pair of vectors
in $P_i$ and lift them to $W$. Evaluating the second difference of the
total function along those lifts at arbitrary ambient inputs shows that
$D_uD_vf_i$ is constant on $X_i$. These constants define an alternating
bilinear form $B_i:P_i\times P_i\to\F$ (by the identity
$D_{u+v}f=D_uf+D_vf(\cdot+u)$). Similarly, $R$ induces an alternating
bilinear form $B_U:U\times U\to\F$. Writing
$C:((\bigoplus_{i=1}^k P_i)\oplus U)^2\to\F$ for the sum of the
coupling polars
$(x,s,y),(x',s',y')\mapsto\sum_i(s_it_i(x'_i)+s'_it_i(x_i))$,
the subspace $W$ is totally isotropic for the alternating form
$\mathcal B=(\bigoplus_i B_i)\oplus B_U+C$ on
$(\bigoplus_i P_i)\oplus U$.

Decompose each $P_i=K_i\oplus S_i$, where $K_i=\rad(B_i)$ and $B_i|_{S_i}$
is nonsingular. Represent $t_i|_{S_i}$ by $B_i(v_i,\cdot)$ for a unique
$v_i\in S_i$. Applying the invertible linear transformation that adds
$s_iv_i$ to the $S_i$-component cancels the coupling between $s_i$ and
$S_i$ (since $B_i(v_i,w)=t_i(w)$ and $B_i(v_i,v_i)=0$) and leaves $B_U$
unchanged by alternation of $B_i$. Set $J=\{i:t_i(K_i)\ne0\}$ and
$U_0=U\cap D_J$. The remaining coupling between $\bigoplus_i K_i$ and
$U$ has right kernel $U_0$ and rank $r=\dim U-\dim U_0$. Choosing a
complement $U_1$ of $U_0$ in $U$ and $r$ vectors in $\bigoplus_i K_i$
paired nonsingularly with $U_1$ yields a nonsingular $2r$-dimensional
subspace $H_r$. For each $u\in U_0$, adding the unique vector
$k(u)\in\bigoplus_{i=1}^k K_i$ (in the chosen $r$-dimensional subspace
paired with $U_1$) whose $\mathcal B$-pairing with $U_1$ matches that
of $u$ makes $u+k(u)$ orthogonal to $H_r$ with respect to $\mathcal B$.
Because $U_0$ is $\mathcal B$-orthogonal to $\bigoplus_{i=1}^k K_i$ and
$\bigoplus_{i=1}^k K_i$ is totally isotropic for $\mathcal B$, this
leaves $B_U|_{U_0}$ unchanged. Consequently,
\[
 \rk(\mathcal B)=\sum_{i=1}^k\rk(B_i)+2r+\rk(B_U|_{U_0}).
\]
Since $\dim W\le\sum_i\dim P_i+\dim U-\frac12\rk(\mathcal B)$ and
$\dim U-r=\dim U_0$, we obtain
\[
 \dim W\le\sum_{i=1}^k\Bigl(\dim P_i-\tfrac12\rk B_i\Bigr)
 +\dim U_0-\tfrac12\rk(B_U|_{U_0}).
\]
Each term $\dim P_i-\frac12\rk B_i$ equals the dimension of a maximal
totally isotropic subspace of $(P_i,B_i)$, which is an
$\mathcal M$-subspace of $f_i$. For $i\notin J$, we have $t_i(K_i)=0$,
so extending the isotropic span $\langle v_i\rangle\le S_i$ to a
Lagrangian of $(S_i,B_i|_{S_i})$ and adjoining $K_i$ yields an
$\mathcal M$-subspace of $f_i$ inside $\ker t_i$ of the same dimension.
Similarly, a maximal totally isotropic subspace of $(U_0,B_U|_{U_0})$
is an $\mathcal M$-subspace of $R$ inside $D_J$, giving
$\dim U_0-\frac12\rk(B_U|_{U_0})\le\ind_{D_J}(R)$.
\end{proof}

For the building block $g$, Lemma~\ref{lem:seed-expansion}(3) gives
$\ind_{\ker t}(g)\ge4$ (witnessed by $A_0$). Conversely, if $D\le\F^{11}$ is
a $5$-dimensional $\mathcal M$-subspace of $g$, then $D_uD_vg\equiv0$
implies $T_g(D,D,\F^{11})=0$, so Lemma~\ref{lem:seed-expansion}(2) forces
$D=A$, contradicting $D_{e_{a_1}}D_{e_t}g\equiv1$. Hence
$\ind_{\ker t}(g)=\ind(g)=4$. In Theorem~\ref{th:index}, the maximum
for $G_k(x,t)+\sum_{i=1}^k s_it_i+R(s,y)$ is therefore achieved at
$J=\varnothing$, giving linearity index $4k+\ind(R)$. If every slice
$R(s,\cdot)$ on $\F^{2p}$ ($p\ge0$) is bent, then intersecting any
$\mathcal M$-subspace $W$ of $R$ with $\{s=0\}$ has dimension at least
$\dim W-k$ and yields an $\mathcal M$-subspace of the bent function
$R(0,\cdot)$, which has dimension at most $p$. Thus $\ind(R)\le k+p$, so
the total function has linearity index at most $5k+p<6k+p$ and lies
outside $\MM$ whenever $k\ge1$.

\subsection{Explicit functions for every even \texorpdfstring{$n\ge22$}{n >= 22}}
\label{sec:twoblock}

This subsection constructs our explicit non-weakly normal cubic bent
functions for every even dimension $n\ge22$, proving
Theorems~\ref{th:existence} and~\ref{th:extremal}. For each fixed even
dimension $n\ge22$, we also obtain a lower bound on the number of
EA-equivalence classes by varying the coupling matrices of
Section~\ref{sec:abundance}.

\subsubsection{Dimension 22}

To turn the eleven-variable function $g:\F^{11}\to\F$ into a
non-weakly normal $22$-variable bent function, we pair it with a second
eleven-variable function $h:\F^{11}\to\F$ via the special case of
Carlet's indirect sum \cite{Car,HPW} formed from $(g,g+t)$ and
$(h,h+t)$ (where $t:\F^{11}\to\F$ is the eleventh coordinate
functional):
\[
 N_{22}(z,w)=g(z)+h(w)+t(z)t(w),\qquad z,w\in\F^{11}.
\]
Setting $h=g$ yields a weakly normal bent function, because on the
$11$-dimensional diagonal $w=z$ the two copies cancel and leave
$g(z)+g(z)+t(z)^2=t(z)$, which is linear. More generally, by
Lemma~\ref{lem:exclusion-remove}, any $11$-flat on which $N_{22}$ is
affine must project surjectively onto both $\F^{11}$ factors and must
therefore be the graph $\{(z,\psi(z)):z\in\F^{11}\}$ of an affine
bijection $\psi:\F^{11}\to\F^{11}$. Because $t=0$ and $t=1$ are the only hyperplanes on which $g$ and $h$
are bent (Lemma~\ref{lem:second}(2)), $\psi$ must preserve the
partition $\{\ker t,t^{-1}(1)\}$. Then $t(z)t(\psi(z))$ is affine, so
the linear part of $\psi$ preserves $\ker t$ and pulls $T_h$ back to
$T_g$. To prevent this, we construct $h$ below so that its restrictions
to $t=0$ and $t=1$ are bent and $\daff(h)=5$, while its cubic part
includes $K(b)=(b_1+b_3)b_2b_4$ (in the coordinates
$z=(a,b,c,t)\in\F^4\oplus\F^4\oplus\F^2\oplus\F$ of
Section~\ref{sec:walsh}), which together with the remaining cubic terms
prevents $T_h$ from vanishing on any $8$-dimensional subspace of
$\ker t$ (whereas $T_g$ vanishes on $A_0\oplus B\le\ker t$).

In the coordinates $(a,b,c,t)\in\F^4\oplus\F^4\oplus\F^2\oplus\F$ of
Section~\ref{sec:walsh}, fix $\ell_h=(1,1,0,1)^\top\in\F^4$ and define
the matrix-valued map $M_h:\F^2\to\F^{4\times4}$ by
\[
 M_h(c)=M_{h,0}+c_1M_{h,1}+c_2M_{h,2},
\]
where $M_{h,0},M_{h,1},M_{h,2}\in\F^{4\times4}$ are listed below. Each
$M_h(c)$ is invertible, and the inverse map
$c\mapsto M_h(c)^{-1}$ from $\F^2$ to $\F^{4\times4}$ is affine in $c$:
\[
 M_h(c)^{-1}=M_h(00)^{-1}+c_1D_1M_h^{-1}+c_2D_2M_h^{-1},
\]
where $D_1M_h^{-1}=M_h(00)^{-1}+M_h(10)^{-1}\in\F^{4\times4}$ and
$D_2M_h^{-1}=M_h(00)^{-1}+M_h(01)^{-1}\in\F^{4\times4}$. With rows
listed left to right, these matrices are
\[
\begin{array}{c|cccc@{\qquad}c|cccc}
 M_{h,0}&1100&0111&1010&0100&M_h(00)^{-1}&1001&0001&1011&1110\\
 M_{h,1}&1000&0010&0001&1100&D_1M_h^{-1}&1000&1001&0100&0010\\
 M_{h,2}&0010&0100&1000&0001&D_2M_h^{-1}&0100&0110&1001&1000
\end{array}
\]
Define $h:\F^{11}\to\F$ by
\begin{align}
 h(a,b,c,t)
 &=a\cdot\bigl(M_h(c)b+t\ell_h\bigr)+K(b)+tJ_h(b)\notag\\
 &\quad+c_1\bigl(b_2+t(b_1+b_2)\bigr)+c_2(b_1+tb_2)+c_1c_2,
 \label{eq:h-coordinates}
\end{align}
where $K,J_h:\F^4\to\F$ are defined by
$K(b)=(b_1+b_3)b_2b_4$ and $J_h(b)=b_1b_3+b_2b_3+b_2b_4$. The polar
$B_{J_h}:\F^4\times\F^4\to\F$ is nonsingular (determinant $1$). Write
$h_0,h_1:\V\to\F$ for the two ten-variable slices obtained by fixing
$t=0,1$, so $h=(h_0\parallel h_1)$. Each slice $h_t$ concatenates four
cubic eight-variable Maiorana--McFarland bent functions sharing the
$4$-dimensional $\mathcal M$-subspace $A_0$.

Direct multiplication gives $M_h(c)M_h(c)^{-1}=I_4$ for all $c\in\F^2$,
and row reduction shows that $M_{h,1},M_{h,2},M_{h,1}+M_{h,2}\in\F^{4\times4}$
are invertible. From
$M_h(c)^{-1}+M_h(c')^{-1}=M_h(c)^{-1}(M_h(c)+M_h(c'))M_h(c')^{-1}$, the
three matrices
$D_1M_h^{-1},D_2M_h^{-1},D_1M_h^{-1}+D_2M_h^{-1}\in\F^{4\times4}$ are
also invertible. Thus for any nonzero $x\in\F^4$, the four vectors
$M_h(c)x\in\F^4$ (and similarly $M_h(c)^\top x\in\F^4$) form an affine
$2$-plane avoiding zero and span a $3$-dimensional subspace. Moreover
$\sum_{c\in\F^2}M_h(c)^{-1}=0$, and the vectors
$k_c^h=M_h(c)^{-1}\ell_h\in\F^4$ are
\[
 k_{00}^h=0100,\qquad k_{10}^h=1110,\qquad
 k_{01}^h=1001,\qquad k_{11}^h=0011,
\]
which are linearly independent in any triple and sum to zero (so
$\sum_{c\in\F^2} p(c)k_c^h=0$ for $p:\F^2\to\F$ holds if and only if
$p$ is constant).

The next lemma records all properties of $h$ (and the classification
of hyperplanes on which $g$ restricts to a bent function) needed to
prove Theorem~\ref{th:22} and to handle dimension $24$ below.

\begin{lemma}\label{lem:second}
The block $h$ satisfies the following properties.
\begin{enumerate}
\item Both slices $h_0,h_1$ are bent,
$\daff(h+t(\mu_1c_1+\mu_2c_2))=5$ for all $\mu_1,\mu_2\in\F$ (in
particular $\daff(h)=5$), and $\rk(T_{h,u})\ge4$ for every nonzero
$u\in \F^{11}$.
\item The only affine hyperplanes of $\F^{11}$ on which $g$ (respectively,
$h$) restricts to a bent function are the two slices of constant $t$,
and each slice contains a $5$-flat on which $g$ (respectively, $h$) is
affine.
\item The form $T_g$ vanishes on the $8$-dimensional subspace
$A_0\oplus B\le\ker t$, whereas $T_h$ vanishes on no $8$-dimensional
subspace of $\ker t$.
\item The subspace $A_0\le\ker t$ attains $\ind_{\ker t}(h)=\ind(h)=4$,
and $D_{e_{a_1}}D_{e_t}h\equiv1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part (1): Slice bentness, contraction ranks, and $\daff(\widetilde h)=5$.}
Fix $t\in\F$ and consider a Walsh frequency
$(\lambda,\mu,y)\in\F^4\times\F^4\times\F^2$ on $(a,b,c)$. Summing over
$a\in\F^4$ in \eqref{eq:h-coordinates} yields a factor $16$ and forces
$b(c)=M_h(c)^{-1}(\lambda+t\ell_h)=u+c_1v+c_2v'$, where for
$\gamma=\lambda+t\ell_h=(p,q,r,s)^\top\in\F^4$ the matrix array gives
\begin{align*}
 u&=(p+s,\,s,\,p+r+s,\,p+q+r)^\top,\\
 v&=(p,\,p+s,\,q,\,r)^\top,\\
 v'&=(q,\,q+r,\,p+s,\,p)^\top.
\end{align*}
The frequency terms $\mu\cdot b(c)+y\cdot c$ are affine in $c$. Holding
$\gamma$ fixed, the $c_1c_2$-coefficient of the $t$-multiple is
$B_{J_h}(v,v')+v'_1+v'_2+v_2=0$. The four values of $K(b(c))$ for
$c=00,10,01,11$ are
\begin{align*}
 K(b(00))&=rs(p+q+1), & K(b(10))&=p(1+q)(1+r),\\
 K(b(01))&=(q+r)(1+s)(1+p), & K(b(11))&=q(r+s)(p+q+r),
\end{align*}
whose sum in $\F$ is $p+q+r=v'_2+v_1$. Adding the $c_1c_2$-coefficient
$v'_2+v_1+1$ from $c_1b_2(c)+c_2b_1(c)+c_1c_2$ leaves total
$c_1c_2$-coefficient $1$, so the two-variable sum over $c\in\F^2$ has
magnitude $2$ and $h_t$ is bent.

For $u=(a,b,c,t)\in\F^{11}\setminus\{0\}$, if $c\ne0$ then the
restriction of $T_{h,u}$ to $A_0\oplus B$ is an $8\times8$ alternating
matrix with zero $A_0\times A_0$ block, invertible cross block
$c_1M_{h,1}+c_2M_{h,2}$, and $B\times B$ block
$T_K(b,\cdot,\cdot)+tB_{J_h}$. Invertibility of the cross block forces
this restriction to be nonsingular, giving rank eight. If $c=0$ and
$b\ne0$, the $A_0\times A_0$ block vanishes and the pairing between
$A_0$ and $C$ via $(M_{h,1}b,M_{h,2}b)$ has rank two, so
$\rk(T_{h,u})\ge4$. If $u\in A\setminus\{0\}$, then $T_{h,u}$ has rank
four on $B$ when $t=1$ (via $B_{J_h}$), and when $t=0$ ($a\ne0$) the
$C\times C$ block vanishes while the pairing between $B$ and $C$ via
$(M_{h,1}^\top a,M_{h,2}^\top a)$ has rank two, giving rank at least
four. Thus $\rk(T_{h,u})\ge4$ for all $u\ne0$.

Next fix $\mu_1,\mu_2\in\F$ and define $\widetilde h:\F^{11}\to\F$ by
$\widetilde h(a,b,c,t)=h(a,b,c,t)+t(\mu_1c_1+\mu_2c_2)$. Both $t$-slices
of $\widetilde h$ remain bent, and $\widetilde h$ vanishes on the
$5$-space $\{b=0,c_2=0,t=0\}$. To show $\daff(\widetilde h)=5$, we
analyze a hypothetical $6$-flat $L\subseteq\F^{11}$ using the same
three projection cases onto $(c,t)\in\F^2\times\F$ as in
Proposition~\ref{prop:seed-nu}, with the cubic term $K(b)$ now ruling
out $\dim S=4$. Because the ten-variable slices are bent, $t$ varies on
$L$. Let $m_0$ be the dimension of the projection of $L$ onto
$(c,t)\in\F^2\times\F$, and let $F\le A_0\oplus B$ be the fiber
direction ($\dim F=6-m_0$). Write $\pi_B:A_0\oplus B\to B$ for the
projection onto $B$, and set $S=\pi_B F\le\F^4$ and
$R=F\cap A_0\le\F^4$. For any $r\in R$, vertical lift $f\in F$, and
occurring $c\in\F^2$, the second difference of $\widetilde h$ along $r$
and $f$ equals $r\cdot(M_h(c)\pi_Bf)$ (since $K$ and $J_h$ do not
depend on $a$), giving $M_h(c)S\subseteq R^\perp$. Invertibility of
$M_h(c)$ gives $\dim F\le4$, so $m_0\in\{2,3\}$.

If $m_0=3$, all four values of $c$ occur at both $t=0,1$, and
$\dim R+\dim S=3$. The $3$-dimensional span of $\{M_h(c)s:c\in\F^2\}$
($s\ne0$) and of $\{M_h(c)^\top r:c\in\F^2\}$ ($r\ne0$) rules out
$\dim S\in\{1,2\}$. If $\dim S=3$ and $R=0$, write $S=y^\perp$ for a
nonzero $y\in\F^4$. Since all seven nonzero linear combinations of
$(M_h(00)^{-1})^\top$, $(D_1M_h^{-1})^\top$, and $(D_2M_h^{-1})^\top$
are invertible, the three vectors $(M_h(00)^{-1})^\top y$,
$(D_1M_h^{-1})^\top y$, and $(D_2M_h^{-1})^\top y$ are linearly
independent, so $\lambda\mapsto(y\cdot M_h(c)^{-1}\lambda)_{c\in\F^2}$
maps $\F^4$ onto $\{(w_c)\in\F^4:\sum_{c\in\F^2} w_c=0\}$. Any affine
section $z_c\in L$ at $t=0$ over $c\in\F^2$ satisfies
$\sum_{c\in\F^2} y\cdot b(z_c)=0$. Choose $\lambda\in\F^4$ with
$y\cdot M_h(c)^{-1}\lambda=y\cdot b(z_c)$ for all $c$, and shift each
$z_c$ along $F$ (where $\pi_B F=y^\perp$) to obtain points $w_c\in L$
at $t=0$ with $b(w_c)=M_h(c)^{-1}\lambda$. Since
$\sum_{c\in\F^2} M_h(c)^{-1}\lambda=0$ and $R=0$ makes
$\pi_B|_F:F\to S$ invertible, the four points $w_c$ sum to zero and
form a $2$-flat in $L$. By the $t=0$ slice calculation,
\[
 \sum_{c\in\F^2}\widetilde h(w_c)
 =\Bigl(\sum_{c\in\F^2}a(w_c)\Bigr)\cdot\lambda
 +\sum_{c\in\F^2}h(0,M_h(c)^{-1}\lambda,c,0)=1,
\]
contradicting affineness on $L$. If instead $S=0$ and $\dim R=3$, let
$d_b=b(c,0)+b(c,1)\in\F^4$ be the constant change in $b$ when $t$ flips
on $L$. Matching $R$-slopes across $t=0,1$ gives
$M_h(c)d_b+\ell_h\in R^\perp$ ($\dim R^\perp=1$) for all $c$, forcing
$d_b=0$ and $R^\perp=\langle\ell_h\rangle$. Matching $R$-slopes across
$c$ at $t=0$ gives $M_h(c)b(c,0)=\lambda+\ell_h p(c)$ for a constant
$\lambda\in\F^4$ and a function $p:\F^2\to\F$. Multiplying by
$M_h(c)^{-1}$ and summing over $c$ forces $p$ to be constant, so
$b(c,0)=M_h(c)^{-1}\lambda'$ for some constant $\lambda'\in\F^4$.
Choosing an affine section $w_c\in L$ at $t=0$ over $c\in\F^2$ gives a
$2$-flat in $L$ on which $\sum_{c\in\F^2}\widetilde h(w_c)=1$, the same
contradiction.

If $m_0=2$ and only two values $c,c'\in\F^2$ occur (each with both
$t=0,1$), then $\dim R+\dim S=4$. Since $T_K(e_1,e_2,e_4)=1$, we
cannot have $\dim S=4$. Because $M_h(c)S,M_h(c')S\subseteq R^\perp$ and
$\dim R^\perp=\dim S$, we have $M_h(c)S=M_h(c')S=R^\perp$ and hence
$M_h(c')^{-1}M_h(c)S=S$. If $\dim S=1$ (or $\dim R=1$ by transpose), a
generator would be an eigenvector of $M_h(c')^{-1}M_h(c)$,
contradicting invertibility of $M_h(c)+M_h(c')$. Thus $\dim S=0$ or
$\dim S=2$. Fix a direction of $L$ projecting to $(0,1)$ in $(c,t)$,
and let $d_b\in\F^4$ be its $B$-component. If $S=0$, matching
$R$-slopes gives $M_h(c)d_b+\ell_h=0=M_h(c')d_b+\ell_h$, impossible
since $\ell_h\ne0$ and $M_h(c)+M_h(c')$ is invertible. For
$\dim S=\dim R=2$, matching $R$-slopes places $M_h(c)d_b+\ell_h$ and
$M_h(c')d_b+\ell_h$ in $R^\perp=M_h(c)S=M_h(c')S$, so $d_b+k_c^h\in S$
and $d_b+k_{c'}^h\in S$. Thus $S$ contains $d_0=k_c^h+k_{c'}^h$,
$d_1=M_h(c')^{-1}M_h(c)d_0$, and $d_2=M_h(c')^{-1}M_h(c)d_1$. Taking
the third difference of $\widetilde h$ along the fixed $t$-direction
and two vertical lifts of $S$ yields $B_{J_h}+T_K(d_b,\cdot,\cdot)=0$
on $S\times S$. Since $d_b+k_c^h,d_0,d_1$ all lie in the $2$-space $S$,
alternation gives $T_K(d_b+k_c^h,d_0,d_1)=0$, so
$B_{J_h}(d_0,d_1)+T_K(k_c^h,d_0,d_1)=0$. However, for the four
unordered pairs $\{00,01\}$, $\{00,11\}$, $\{10,01\}$, $\{10,11\}$,
direct evaluation gives $\rk\{d_0,d_1,d_2\}=3$:
\[
\begin{array}{c|ccc|c}
 \{c,c'\} & d_0 & d_1 & d_2 & \text{obstruction}\\ \hline
 \{00,01\} & 1101 & 1011 & 1000 & \rk=3\\
 \{00,11\} & 0111 & 0101 & 1100 & \rk=3\\
 \{10,01\} & 0111 & 1000 & 1011 & \rk=3\\
 \{10,11\} & 1101 & 1100 & 0101 & \rk=3\\
 \{00,10\} & 1010 & 0100 & - & B_{J_h}+T_K(k_{00}^h)=1\\
 \{01,11\} & 1010 & 1001 & - & B_{J_h}+T_K(k_{01}^h)=1
\end{array}
\]
In the last two rows $d_1=k_c^h$, so $T_K(k_c^h,d_0,d_1)=0$ and
$B_{J_h}(d_0,d_1)=1$, a contradiction in every case.

If $m_0=2$ and all four values of $c$ occur, then $t=v+uc_1+wc_2$ with
$(u,w)\ne(0,0)$ and $\dim R+\dim S=4$. The $3$-dimensional span
property rules out $\dim S\in\{1,2,3\}$, $T_K(e_1,e_2,e_4)=1$ rules out
$\dim S=4$, and $S=0$ forces $M_h(c)b(c)+t(c)\ell_h$ to be constant.
Multiplying by $M_h(c)^{-1}$ and summing over $c$ gives
$\sum_{c\in\F^2} t(c)k_c^h=0$, contradicting the fact that $t$ is
nonconstant. Thus $\daff(\widetilde h)=5$.

\emph{Part (2): Hyperplanes on which $g$ and $h$ are bent.}
By \eqref{eq:seed-walsh}, restricting $g$ to an affine hyperplane with
normal $(v,\beta)\in(\V\times\F)\setminus\{(0,0)\}$ yields a bent
function if and only if $g_0^*+g_1^*$ has constant derivative $1+\beta$
in direction $v$ (and similarly for $h$ and $h_0^*+h_1^*$). We rule out every $v\ne0$ by computing the bidegree-$(1,2)$ terms in
$(\lambda,\mu)\in\F^4\oplus\F^4$ of the sums $g_0^*+g_1^*$ and
$h_0^*+h_1^*$ of the dual bent functions. Specifically, every Walsh coefficient of $g$
restricted to an affine hyperplane with normal
$(v,\beta)\in(\V\times\F)\setminus\{(0,0)\}$ is half a signed sum over
a two-point line parallel to $(v,\beta)$, so every restricted
coefficient has magnitude $32$ if and only if
$(g_0^*+g_1^*)(x+v)+(g_0^*+g_1^*)(x)=1+\beta$ for all $x\in\V$ (and
similarly for $h$ and $h_0^*+h_1^*$).

Any Boolean function $f:\F^2\to\F$ with $\sum_{c\in\F^2} f(c)=1$
satisfies
\[
 \sum_{c\in\F^2}\sg{f(c)}
 =2\sg{f(00)+(f(00)+f(10))(f(00)+f(01))}.
\]
Applying this to the residual phases from Lemma~\ref{lem:seed-bent} and
item~(1) in dual coordinates $(\lambda,\mu,y)\in\F^4\oplus\F^4\oplus\F^2$
yields the ANFs of the bent duals $g_0^*,g_1^*,h_0^*,h_1^*:\V\to\F$.
Direct evaluation shows that all four dual functions have degree at
most four, that $g_0^*,g_1^*$ share the exact same twelve degree-$4$
monomials, and that $h_0^*,h_1^*$ share the exact same fifteen
degree-$4$ monomials. Hence $\deg(g_0^*+g_1^*)=\deg(h_0^*+h_1^*)=3$,
and their third-difference forms $T_{g_0^*+g_1^*},T_{h_0^*+h_1^*}$ on
$\V$ are alternating trilinear.

For $g_0^*+g_1^*$, the term $y_1y_2$ cancels, $y_1$ multiplies
$\lambda_4+\mu_1+\mu_2+\mu_4$, and $y_2$ multiplies
$1+\lambda_2+\lambda_3+\mu_3+\mu_4$. The homogeneous bidegree-$(1,2)$
terms of $g_0^*+g_1^*$ in $(\lambda,\mu)$ equal those of
\[
 \bigl(\mu\cdot(D_1M^{-1})\ell\bigr)\bigl(\mu\cdot(D_2M^{-1})\lambda\bigr)
 +\bigl(\mu\cdot(D_2M^{-1})\ell\bigr)\bigl(\mu\cdot(D_1M^{-1})\lambda\bigr).
\]
If $v=(v_\lambda,v_\mu,v_y)\in\F^4\oplus\F^4\oplus\F^2$ satisfies
$D_v(g_0^*+g_1^*)=\text{constant}$, then
$T_{g_0^*+g_1^*}(v,\cdot,\cdot)=0$. Testing two basis directions in
$\mu$ forces
$((D_1M^{-1})\ell)\wedge((D_2M^{-1})v_\lambda)+((D_2M^{-1})\ell)\wedge((D_1M^{-1})v_\lambda)=0$
in $\Lambda^2(\F^4)$, where $(D_1M^{-1})\ell=0011$ and
$(D_2M^{-1})\ell=1101$. Direct check on the four unit vectors of $\F^4$
shows this linear map $\F^4\to\Lambda^2(\F^4)$ has rank $3$ and kernel
$\langle\ell\rangle$, so $v_\lambda\in\{0,\ell\}$. Testing
$e_{\lambda_1}$ against $e_{\mu_1},\dots,e_{\mu_4}$ in
$T_{g_0^*+g_1^*}(v,\cdot,\cdot)=0$ yields
\begin{align*}
 v_{\lambda,2}+v_{\lambda,3}+v_{\lambda,4}+v_{\mu,3}&=0, &
 v_{\lambda,4}+v_{\mu,4}&=0,\\
 v_{\mu,1}&=0, & v_{\mu,2}&=0.
\end{align*}
For $v_\lambda=\ell=1011$ this forces $v_\mu=0001$, contradicting the
$(e_{\lambda_3},e_{\mu_1})$ entry
$v_{\lambda,1}+v_{\lambda,4}+v_{\mu,2}+v_{\mu,4}=1$. Hence
$v_\lambda=v_\mu=0$. Constancy of
$D_{(0,0,v_y)}(g_0^*+g_1^*)
=v_{y,1}(\lambda_4+\mu_1+\mu_2+\mu_4)
+v_{y,2}(1+\lambda_2+\lambda_3+\mu_3+\mu_4)$
then forces $v_y=0$.

For $h_0^*+h_1^*$, the same bidegree-$(1,2)$ calculation with
$(D_1M_h^{-1})\ell_h=1010$ and $(D_2M_h^{-1})\ell_h=1101$ gives a
rank-$3$ wedge map $\F^4\to\Lambda^2(\F^4)$ with kernel
$\langle\ell_h\rangle$, forcing $v_\lambda\in\{0,\ell_h\}$. Testing
$e_{\lambda_2}$ against $e_{\mu_1},\dots,e_{\mu_4}$ gives
\[
 v_{\mu,2}=0,\qquad v_{\mu,1}=0,\qquad
 v_{\lambda,1}+v_{\lambda,3}+v_{\lambda,4}+v_{\mu,4}=0,\qquad
 v_{\mu,3}=0,
\]
and the $(e_{\lambda_3},e_{\mu_1})$ entry gives
$v_{\lambda,1}+v_{\mu,2}+v_{\mu,4}=0$. For $v_\lambda=\ell_h=1101$ this
forces $v_\mu=0000$, contradicting the $(e_{\lambda_3},e_{\mu_1})$
entry $1$. Hence $v_\lambda=v_\mu=0$. The $\mu$-linear part of
$D_{(0,0,v_y)}(h_0^*+h_1^*)$ is
$\mu\cdot(v_{y,1}(D_2M_h^{-1})\ell_h+v_{y,2}(D_1M_h^{-1})\ell_h)$,
forcing $v_y=0$.

Thus the only bent hyperplanes of $g$ and $h$ are the constant-$t$
slices. For $h$, the slice $t=0$ contains the constant $5$-flat
$\{b=0,c_2=0\}$, and $t=1$ contains the affine $5$-flat
$\{(a,M_h(c_1,0)^{-1}\ell_h,(c_1,0),1):a\in\F^4,c_1\in\F\}$ on which
$M_h(c)b+\ell_h=0$ and $h$ depends only on $c_1$. For $g$, the claim
holds by Lemma~\ref{lem:seed-hyperplane}.

\emph{Part (3): Vanishing of $T_g$ versus $T_h$ on $8$-spaces in $\ker t$.}
On $A_0\oplus B=\{c=0,t=0\}$, \eqref{eq:seed-coordinates} reduces $g$
to $a\cdot M_0b+Q(b)$ of degree two, so $T_g$ vanishes on
$A_0\oplus B$. Conversely, suppose $W\le\ker t$ has dimension $8$ and
$T_h|_W=0$. Then $\dim(W\cap(A_0\oplus B))\ge6$. Any $w\in W$ with
$c(w)\ne0$ induces a symplectic contraction on the $8$-space
$A_0\oplus B$ (via $c_1M_{h,1}+c_2M_{h,2}$), whose totally isotropic
subspaces have dimension at most $4$. Thus $c(w)=0$ on $W$, forcing
$W=A_0\oplus B$, contrary to $T_h|_B=T_K\ne0$.

\emph{Part (4): Linearity index of $h$.}
From \eqref{eq:h-coordinates}, $A_0\le\ker t$ is a $4$-dimensional
$\mathcal M$-subspace of $h$, and $D_{e_{a_1}}D_{e_t}h\equiv1$ (from
the term $a_1t$). Suppose for contradiction that $D\le\F^{11}$ is a
$5$-dimensional $\mathcal M$-subspace of $h$. Then
$T_h(D,D,\F^{11})=0$, so $D\subseteq\ker T_{h,u}$ for every $u\in D$.
By item~(1), any vector with nonzero $C$-component has contraction rank
at least $8$ and hence kernel dimension at most $3<5$, so
$D\subseteq A\oplus B$. Testing against a nonzero vector of $C$ induces
a symplectic form on $A_0\oplus B$, so $t$ varies on $D$. Put
$D_0=D\cap\ker t$ and $r=\dim\pi_B D_0$. Then $\dim(D_0\cap A_0)=4-r$.
For any $d\in D$ and $r'\in D_0\cap A_0$, testing
$T_h(r',d,e_{c_i})=0$ ($i=1,2$) gives
$M_{h,i}\pi_Bd\in(D_0\cap A_0)^\perp$ (of dimension $r$). Since
$M_{h,1}$ is invertible, $\dim\pi_B D\le r=\dim\pi_B D_0$, so
$\pi_B D=\pi_B D_0$ and some vector $w\in D$ with $t(w)=1$ has zero
$B$-component ($w\in A$). For every $d\in D_0$ and $b'\in B$, we have
$0=T_h(w,d,b')=B_{J_h}(\pi_Bd,b')$, forcing $\pi_B D_0=0$ by
nonsingularity of $B_{J_h}$. Thus $D_0=A_0$ and $D=A$, contradicting
$D_{e_{a_1}}D_{e_t}h\equiv1$.
\end{proof}

In particular, by Lemma~\ref{lem:second}(1)--(2), the block $h$ also
satisfies hypotheses~(a)--(c) of Lemma~\ref{lem:exclusion-remove}.

\begin{theorem}\label{th:22}
Define $N_{22}:\F^{11}\times\F^{11}\to\F$ by
\[
 N_{22}(z,w)=g(z)+h(w)+t(z)t(w),\qquad z,w\in \F^{11}.
\]
Then $N_{22}$ is a cubic bent function on $\F^{22}$ with no affine
derivative in any nonzero direction, $\daff(N_{22})=10$, and
$\ind(N_{22})=8$.
\end{theorem}
\begin{proof}
Summing first over the ten variables $(a,b,c)$ in each block yields a
factor $32^2$ and an affine phase in $(t(z),t(w))$ added to
$t(z)t(w)$; the remaining two-variable Walsh sum has magnitude $2$, so
$N_{22}$ is bent. Since $\deg g=\deg h=3$ on disjoint variables,
$\deg N_{22}=3$, and $T_{N_{22}}=T_g\oplus T_h$ has trivial radical by
Lemmas~\ref{lem:seed-expansion}(1) and~\ref{lem:second}(1). Taking the
product of the affine $5$-flats of $g_0$ and $h_0$ gives
$\daff(N_{22})\ge10$.

Suppose for contradiction that $N_{22}$ is affine on an $11$-flat
$L\subseteq \F^{11}\times\F^{11}$. Apply Lemma~\ref{lem:exclusion-remove} to $g$
with $Z=\F\times\F^{11}$, $l(t,w)=t$, and $\psi(t,w)=h(w)+tt(w)$. Summing
over $t$ fixes $t(w)$ and leaves the bent slice $h_{t(w)}$, so $\psi$
is bent on twelve variables with $|W_\psi|=2^6=2^{11-5}$. A proper
projection of $L$ onto the first block $\F^{11}$ would yield a $6$-flat on
which $t$ is constant and $\psi$ (hence $h$) is affine, contradicting
Lemma~\ref{lem:second}(1).

Therefore the projection of $L$ onto the first block is surjective, so
$L$ is the graph of an affine map $f:\F^{11}\to\F^{11}$ with linear part
$f_0:\F^{11}\to\F^{11}$. Any nonzero vector $u\in\ker f_0$ would make
$D_ug(z)+t(u)t(f(z))$ affine on $\F^{11}$, hence $D_ug$ affine on $\F^{11}$,
contradicting $\rad(T_g)=\{0\}$. Thus $f_0$ is invertible. On
either hyperplane where $t\circ f$ is constant, the graph identity
identifies $g$ (up to an invertible affine change of coordinates and an
affine summand) with a bent slice of $h$, so $g$ restricts to a bent
function on that hyperplane. By Lemma~\ref{lem:second}(2),
$t\circ f=t+s$ for some constant $s\in\F$.
Then $t(z)t(f(z))=(1+s)t(z)$ is affine, so taking third
differences on $L$ gives $T_g(u,v,w)=T_h(f_0u,f_0v,f_0w)$.
Since $f_0$ maps $\ker t$ onto $\ker t$, the subspace
$f_0(A_0\oplus B)$ is an $8$-dimensional subspace of $\ker t$ on
which $T_h$ vanishes, contradicting Lemma~\ref{lem:second}(3).

Thus $\daff(N_{22})=10$. Finally, $A_0\oplus A_0$ is an
$8$-dimensional $\mathcal M$-subspace of $N_{22}$ (by
Lemmas~\ref{lem:seed-expansion}(3) and~\ref{lem:second}(4)), and
Theorem~\ref{th:threshold} gives $\ind(N_{22})\le11-3=8$, so
$\ind(N_{22})=8$.
\end{proof}

As a remark on bent duality, summing over $(t(z),t(w))\in\F^2$ in the
Walsh transform yields
\[
 N_{22}^*(x,s,x',s')
 =g_0^*(x)+h_0^*(x')+\bigl(s+(g_0^*+g_1^*)(x)\bigr)\bigl(s'+(h_0^*+h_1^*)(x')\bigr).
\]
By the duality criterion in Section~\ref{sec:prelim}, $N_{22}^*$ is
also non-weakly normal; yet since $T_{g_0^*+g_1^*}$ and $T_{h_0^*+h_1^*}$ are
nonzero and $x,x'$ are disjoint, $\deg(g_0^*+g_1^*)=\deg(h_0^*+h_1^*)=3$
and hence $\deg(N_{22}^*)\ge\deg(g_0^*+g_1^*)+\deg(h_0^*+h_1^*)=6$
(in fact equality holds since all four slice duals have degree at most
four). Thus bent duality preserves non-weak normality but need not
preserve algebraic degree three.

Note also that the condition that $P$ preserve $\ker t$ in
Lemma~\ref{lem:second}(3) is genuinely necessary: without it, the
alternating trilinear forms $T_g$ and $T_h$ are linearly equivalent.
Indeed, in coordinates $(a,b,c,t)\in\F^4\oplus\F^4\oplus\F^2\oplus\F$,
the invertible linear map $P:\F^{11}\to\F^{11}$ sending $(a,b,c,t)$ to
$(a',b',c',t')$ with
\begin{align*}
 a'&=(a_4+b_4,\,a_1+b_1+c_2,\,a_2+b_2+b_4,\,a_3)^\top,\\
 b'&=(b_4+c_2,\,b_2+b_4,\,b_1,\,b_3+c_1)^\top,\\
 c'&=(c_2,c_1)^\top,\qquad t'=t+b_1+b_2
\end{align*}
satisfies $\deg(g+h\circ P)=2$ (hence $T_g(u,v,w)=T_h(Pu,Pv,Pw)$ for
all $u,v,w\in\F^{11}$), while $P(\ker t)\ne\ker t$. The argument using
the bentness of the constant-$t$ hyperplane restrictions in the proof
of Theorem~\ref{th:22} is therefore essential to exclude $11$-flats
that are graphs of affine maps on which $N_{22}$ is affine.

\subsubsection{Dimension 24}
\label{sec:24}

For $p\ge2$, $N_{22}$ extends to dimension $22+2p$ by adding
$u\cdot((I+t(z)\Gamma_p)v)$ with $\Gamma_p$ and $I+\Gamma_p$ invertible
(Section~\ref{sec:ext26}). This fails at $p=1$ because no $1\times1$
binary matrix $\Gamma$ has both $\Gamma$ and $I+\Gamma$ invertible. To
cover dimension $24$ without introducing affine derivatives, define
$h_{13}:\F^{11}\times\F^2\to\F$ by
\[
 h_{13}(w,u,v)=h(w)+\bigl(u+t(w)c_1(w)\bigr)\bigl(v+t(w)c_2(w)\bigr),
\]
and define $N_{24}:\F^{11}\times\F^{11}\times\F^2\to\F$ by
\[
 N_{24}(z,w,u,v)=g(z)+t(z)t(w)+h_{13}(w,u,v).
\]
For fixed $t(w)$, the shifts of $u,v$ are linear; across the two
slices they introduce only cubic terms since $t(w)^2=t(w)$.

\begin{lemma}\label{lem:24}
Both $t$-slices of $h_{13}$ are bent, and $\daff(h_{13})=6$.
\end{lemma}
\begin{proof}
Each slice of $h_{13}$ is linearly equivalent to $h_i+uv$, so bentness
follows from Lemma~\ref{lem:second}(1). Taking the constant $5$-flat
$\{b=0,c_2=0\}$ of $h_0$ together with $u=0$ and free $v\in\F$ gives
$\daff(h_{13})\ge6$. To exclude a $7$-flat $L\subseteq\F^{11}\times\F^2$ on which $h_{13}$ is
affine, observe that both values of $t$ occur on $L$ (as the
$12$-variable restrictions of $h_{13}$ to $t=0$ and $t=1$ are bent),
and the projections of the two $6$-dimensional slices $L\cap\{t=0\}$
and $L\cap\{t=1\}$ onto $(a,b,c)\in\V$ are parallel cosets of a
subspace $D\le\V$ of dimension $5$ or $6$ (since the intersection of
each slice's direction space with the $(u,v)$-coordinate subspace has
dimension at most $1$). When $\dim D=5$, the problem reduces directly
to $\daff(h+t(\lambda c_1+\mu c_2))=5$ ($\lambda,\mu\in\F$). When $\dim D=6$, the polar maps $D\to D^*$ of the two slice
restrictions have $2$-dimensional images in $D^*$ that either share a
nonzero functional (contradicting $\daff(h)=5$) or force a
$4$-dimensional subspace of $A_0\oplus B$ invariant under
$M_{h,2}^{-1}M_{h,1}$.

Suppose for contradiction that $h_{13}$ is affine on a $7$-flat
$L\subseteq\F^{11}\times\F^2$. Both values of $t$ occur on $L$ because
each slice is bent on twelve variables. The two parallel $6$-flats of
$L$ at $t=0,1$ project onto $x_i+D$ in the $(a,b,c)$ coordinates for
some subspace $D\le\V$ and points $x_0,x_1\in\V$. The common projection
kernel in $(u,v)\in\F^2$ has dimension at most one, since the mixed
second difference in $u,v$ is $1$. Define $U,V:\F^{11}\times\F^2\to\F$
by $U(w,u,v)=u+t(w)c_1(w)$ and $V(w,u,v)=v+t(w)c_2(w)$.

\emph{Case 1: $\dim D=5$.}
Let $(p,q)\in\F^2\setminus\{(0,0)\}$ generate the kernel in $(u,v)$.
The derivative $D_{(0,p,q)}h_{13}=pV+qU+pq$ is constant on $L$, so
$(U,V)$ lies in a fixed affine line in $\F^2$, on which $UV$ agrees
with an affine function $\lambda U+\mu V+e$ ($\lambda,\mu,e\in\F$).
Choosing one linear complement to $(0,p,q)$ in the $6$-dimensional
slice direction of $L$ and translating it into both slices yields a
$6$-flat in $L$ projecting bijectively onto a $6$-flat in $\F^{11}$, on
which $h_{13}+\lambda u+\mu v+e=h(w)+t(w)(\lambda c_1(w)+\mu c_2(w))$
is affine, contradicting Lemma~\ref{lem:second}(1).

\emph{Case 2: $\dim D=6$.}
The projections onto $x_0+D$ and $x_1+D$ are bijective, and both
$6$-flats share the same linear graph map $D\to\F^2$ into $(u,v)$. On
these slices, $U$ and $V$ restrict to affine functions of $(a,b,c)$
with linear parts $\alpha_u,\alpha_v\in D^*$ at $t=0$ and
$\alpha_u+c_1|_D,\alpha_v+c_2|_D\in D^*$ at $t=1$, and $h_i|_{x_i+D}$
differs from $UV$ by an affine function. Since $\daff(h_i)\le5$, both
pairs $(\alpha_u,\alpha_v)$ and $(\alpha_u+c_1|_D,\alpha_v+c_2|_D)$ are
linearly independent and span the $2$-dimensional row spaces of the
polars of $h_0|_{x_0+D}$ and $h_1|_{x_1+D}$. If those two $2$-dimensional subspaces of $D^*$ share a nonzero
functional, then on each slice $t\in\{0,1\}$ it equals the linear part
of $U$, $V$, or $U+V$ (possibly different choices on the two slices).
Imposing the affine equation $U=0$, $V=0$, or $U+V=1$, respectively,
on each slice cuts out two parallel $5$-flats in $L$ whose common
direction is the $5$-dimensional kernel of that functional in $D$, and
whose union projects bijectively onto a $6$-flat in $\F^{11}$. On each
slice the imposed equation forces $UV=0$, making $h_{13}$ (and hence
$h$, which differs from $h_{13}$ by an affine function on that union)
affine on the resulting $6$-flat in $\F^{11}$, contradicting
Lemma~\ref{lem:second}(1).

Otherwise $\alpha_u,\alpha_v,c_1|_D,c_2|_D$ are linearly independent in
$D^*$. Thus $D_{AB}=D\cap\{c_1=c_2=0\}\le A_0\oplus B$ has dimension
four, and $\alpha_u|_{D_{AB}},\alpha_v|_{D_{AB}}$ remain independent,
so $\rk(B_{h_0|_{x_0+D_{AB}}})=2$. Set $S=\pi_B D_{AB}\le\F^4$ and
$R=D_{AB}\cap A_0\le\F^4$, so $\dim R+\dim S=4$. For each $i=1,2$, pick
a vector in $D$ with $c_i=1,c_{3-i}=0$. Testing the third difference of
$h_0$ along this vector, any $r\in R$, and any lift of $s\in S$ kills
the cubic term $K$ (since $r\in A_0$) and yields $r\cdot(M_{h,i}s)=0$,
so $M_{h,1}S\subseteq R^\perp$ and $M_{h,2}S\subseteq R^\perp$. Here
$\dim S=4$ contradicts $T_{h_0}|_B=T_K\ne0$, while $S=0$ makes
$D_{AB}=A_0$ and $h_0|_{x_0+D_{AB}}$ affine, impossible. For
$1\le\dim S\le3$, dimension equality gives
$M_{h,1}S=R^\perp=M_{h,2}S$, so $S$ is invariant under the matrix
\[
 M_{h,2}^{-1}M_{h,1}=M_{h,2}M_{h,1}=
 \begin{pmatrix}0&0&0&1\\0&0&1&0\\1&0&0&0\\1&1&0&0\end{pmatrix}
 \in\F^{4\times4}.
\]
Its minimal polynomial is $(X^2+X+1)^2$, so it fixes no line or
hyperplane, and for $\dim S=2$ its unique invariant plane (since
$\dim\ker((M_{h,2}M_{h,1})^2+M_{h,2}M_{h,1}+I_4)=2$) is
\[
 S=\langle1010,\,1101\rangle,\qquad
 R=(M_{h,1}S)^\perp=\langle1110,\,0101\rangle.
\]
Pairing $R$ with lifts of $S$ in $B_{h_0|_{x_0+D_{AB}}}$ evaluates
$r^\top M_h(c(x_0))s=r^\top M_{h,0}s$ (since
$M_{h,1}S=M_{h,2}S=R^\perp$) to
$\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$, giving
$\rk(B_{h_0|_{x_0+D_{AB}}})=4$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:24}
The function $N_{24}$ is cubic bent with no affine derivative in any
nonzero direction, $\daff(N_{24})=11$, and $\ind(N_{24})=9$. The same
holds when $g(z)$ in $N_{24}$ is replaced by $h(z)$.
\end{proposition}
\begin{proof}
Let $b\in\{g,h\}$ denote the first block. By
Lemmas~\ref{lem:seed-bent}, \ref{lem:second}(1), and~\ref{lem:24}, both
slices of $b$ and both slices of $h_{13}$ are bent; the indirect-sum
calculation of Section~\ref{sec:walsh} (with $k=1$ and the two bent
slices of $h_{13}$) shows that $b(z)+t(z)t(w)+h_{13}(w,u,v)$ is
bent. Its degree is three (from the cubic terms of $b$), and taking
the product of an affine $5$-flat of $b_0$ and an affine $6$-flat of
$h_{13}$ yields $\daff\ge11$.

Consider $D_kh_{13}$ for any nonzero $k\in\F^{11}\times\F^2$. If
$t(k)=1$, its polar has rank at least four, because on $(u,v,c_1,c_2)$
the cross matrix between $(u,v)$ and $(c_1,c_2)$ is
$\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ and $(u,v)$
has zero internal polar. If $t(k)=0$ and the $(a,b,c)$-component of $k$
is nonzero, the derivative on $t=0$ has polar rank at least two (since
restricting an alternating form to a hyperplane reduces its rank by at
most two, and $\rk(T_{h,k})\ge4$ by Lemma~\ref{lem:second}(1)). If
$k=(0,p,q)$ with $(p,q)\ne(0,0)$, then $D_kh_{13}$ contains the
quadratic term $t(pc_2+qc_1)$. Hence $\rad(T_{h_{13}})=\{0\}$, and
therefore $\rad(T_{b+tt(w)+h_{13}})=\rad(T_b)\oplus\rad(T_{h_{13}})=\{0\}$
by Lemmas~\ref{lem:seed-expansion}(1) and~\ref{lem:second}(1).

Suppose $b(z)+t(z)t(w)+h_{13}(w,u,v)$ is affine on a $12$-flat $L$.
Apply Lemma~\ref{lem:exclusion-remove} to $b$ (which holds for both
$b=g$ and $b=h$) with $Z=\F\times\F^{11}\times\F^2$, $l(t,w,u,v)=t$, and
$\psi(t,w,u,v)=tt(w)+h_{13}(w,u,v)$. Summing over $t$ fixes $t(w)$
and leaves a bent slice of $h_{13}$, so $|W_\psi|=2^7=2^{12-5}$. A
proper projection onto $z$ would give a $7$-flat on which $t$ is
constant and $h_{13}$ is affine, contradicting Lemma~\ref{lem:24}.

Hence the projection of $L$ onto $z$ is surjective. Its projection onto
$(w,u,v)$ is injective on $L$, because any nonzero kernel direction
would yield an affine derivative of $b$ on $\F^{11}$, contradicting
$\rad(T_b)=\{0\}$. The image in $\F^{11}\times\F^2$ is therefore a
hyperplane. Let $k$ generate the one-dimensional kernel of the
projection onto $z$, viewed in $\F^{11}\times\F^2$. On this hyperplane,
$D_kh_{13}+\tilde t\,t(k)$ is constant, where $\tilde t$ is the
induced affine function matching $t(z)$ on $L$. If $t(k)=1$, this
forces $\rk(B_{D_kh_{13}})\le2$, contradicting the lower bound
four. If $t(k)=0$, then $D_kh_{13}$ is balanced on each $t(w)$-slice
(by bentness of the slices) and hence globally balanced on
$\F^{11}\times\F^2$; a balanced function constant on a hyperplane is affine
(it would agree with a constant on one half-space), contradicting
$\rad(T_{h_{13}})=\{0\}$.

Thus $\daff=11$. Theorem~\ref{th:threshold} gives $\ind\le12-3=9$.
Conversely, $A_0\oplus A_0\oplus\langle e_u\rangle$ is a
$9$-dimensional $\mathcal M$-subspace (since $c_1,c_2,t$ vanish on
$A_0$, and no monomial of $g$ or $h$ contains two coordinates of
$A_0$), giving $\ind=9$.
\end{proof}

\subsubsection{Even dimensions \texorpdfstring{$n\ge26$}{n >= 26}}
\label{sec:ext26}

Define the binary matrices $\Gamma_2\in\F^{2\times2}$ and
$\Gamma_3\in\F^{3\times3}$ by
\[
 \Gamma_2=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad
 \Gamma_3=\begin{pmatrix}0&1&0\\0&0&1\\1&1&0\end{pmatrix},
\]
whose characteristic polynomials $X^2+X+1$ and $X^3+X+1$ have neither
$0$ nor $1$ as a root, so $\Gamma_j$ and $I_j+\Gamma_j$ are invertible
for $j\in\{2,3\}$. For every integer $p\ge2$, write $p=2a+3b$ with
integers $a,b\ge0$ (taking $b=0$ if $p$ is even and $b=1$ if $p$ is
odd), and let $\Gamma_p\in\F^{p\times p}$ be the block-diagonal matrix
formed from $a$ copies of $\Gamma_2$ and $b$ copies of $\Gamma_3$. Then
both $\Gamma_p$ and $I_p+\Gamma_p$ are invertible over $\F$. (The same
argument works for any decomposition into twos and threes.) For $p\ge2$
and $n=22+2p$, define
$N_{22+2p}:\F^{11}\times\F^{11}\times\F^p\times\F^p\to\F$ by
\[
 N_{22+2p}(z,w,u,v)=N_{22}(z,w)+u\cdot\bigl((I_p+t(z)\Gamma_p)v\bigr).
\]
We write $N_{32}$ for the case $p=5$ ($\Gamma_5=\Gamma_2\oplus\Gamma_3$).

\begin{corollary}\label{cor:all}
For every integer $p\ge2$, the function $N_{22+2p}$ is cubic bent on
$\F^{22+2p}$ with no affine derivative in any nonzero direction,
$\daff(N_{22+2p})=10+p$, and $\ind(N_{22+2p})=8+p$. In particular,
$N_{32}$ is a $32$-variable cubic bent function with no affine
derivative in any nonzero direction, $\daff(N_{32})=15$, and
$\ind(N_{32})=13$.
\end{corollary}
\begin{proof}
At any Walsh frequency on $(u,v)$, summing over $u\in\F^p$ gives a
factor $2^p$ and fixes $v$ as an affine function of $t(z)$ (since $I_p$
and $I_p+\Gamma_p$ are invertible), contributing only an affine phase in
$t(z)$. Hence $N_{22+2p}$ is bent, and it has degree three since
$N_{22}$ does on disjoint variables. Applying Lemma~\ref{lem:extend}
with $f=N_{22}$, $l=t(z)$, $\Gamma_0=I_p$, $\Gamma_1=I_p+\Gamma_p$, and
$q=0$ gives $\daff(N_{22+2p})=10+p$.

For any vector $(z_0,w_0,u_0,v_0)\in\rad(T_{N_{22+2p}})$,
testing against arbitrary auxiliary directions $(0,0,u',v')$ and a
direction in the first block with $t=1$ gives
$u_0\cdot(\Gamma_pv')+u'\cdot(\Gamma_pv_0)=0$ for all
$u',v'\in\F^p$, forcing $u_0=v_0=0$ by invertibility of
$\Gamma_p$. The remaining component $(z_0,w_0)$ then lies in
$\rad(T_{N_{22}})=\{0\}$. Finally, $A_0\oplus A_0\oplus(\F^p\times\{0\})$
is an $(8+p)$-dimensional $\mathcal M$-subspace (since $t(z)$ vanishes
on $A_0$ and $v=0$), while Theorem~\ref{th:threshold} gives
$\ind(N_{22+2p})\le(11+p)-3=8+p$.
\end{proof}

Theorem~\ref{th:22}, Proposition~\ref{prop:24}, and
Corollary~\ref{cor:all} together complete the proofs of
Theorems~\ref{th:existence} and~\ref{th:extremal}.

\subsubsection{Inequivalent extensions in fixed dimension}
\label{sec:abundance}

Varying the $p\times p$ coupling matrix in $N_{22+2p}$ yields a lower
bound on the number of EA classes in each fixed even dimension
$n=22+2p$.

\begin{theorem}\label{th:many}
For $n=22+2p$ with $p\ge2$, there are at least
\[
 1+\sum_{r=2}^p \frac{2^{r-2}+\mathbf1_{2\mid r}\,2^{r/2-1}}{2}
\]
EA classes of cubic bent functions on $\F^n$ with $\daff=n/2-1$ and
$\ind=n/2-3$. The summand for $r=p$ alone counts classes with no affine
derivative in any nonzero direction.
\end{theorem}
\begin{proof}
Fix $2\le r\le p$. For each polynomial $q(X)\in\F[X]$ of degree $r$
satisfying $q(0)=q(1)=1$, let $C_q\in\F^{r\times r}$ be the Frobenius
companion matrix of $q(X)$ and adjoin to $N_{22}(z,w)$ the term
\[
 u\cdot\bigl((I_r+t(z)(I_r+C_q))v\bigr)+\sum_{i=1}^{p-r}\alpha_i\beta_i,
 \qquad u,v\in\F^r,\quad \alpha_i,\beta_i\in\F.
\]
The two values of $t(z)$ give invertible slice matrices $I_r$ and $C_q$
with invertible sum $I_r+C_q$ (since $q(0)=q(1)=1$). Bentness, degree
three, $\daff=10+p$, and $\ind=8+p$ follow exactly as in
Corollary~\ref{cor:all} (using the $(8+p)$-dimensional
$\mathcal M$-subspace $A_0\oplus A_0\oplus(\F^r\times\{0\})\oplus
\operatorname{span}\{e_{\alpha_1},\dots,e_{\alpha_{p-r}}\}$ and
Theorem~\ref{th:threshold}).

Let $Z$ be the auxiliary $2p$-dimensional subspace and let $T_{\mathrm{amb}}$
be the ambient third-difference form. Every contraction of
$T_{\mathrm{amb}}$ by a vector in $Z$ has rank at most two (being a
wedge with $t(z)$), whereas every direction with nonzero projection
onto $\F^{11}\times\F^{11}$ has contraction rank at least four already on
$\F^{11}\times\F^{11}$ by Lemmas~\ref{lem:seed-expansion}(1)
and~\ref{lem:second}(1). Hence $Z$ is intrinsically determined by
$T_{\mathrm{amb}}$, and the linear part of any EA-equivalence restricts
to an automorphism of $Z$. Moreover,
$\dim(\rad(T_{\mathrm{amb}})\cap Z)=2(p-r)$ (coming from the inactive
pairs $\alpha_i\beta_i$), so distinct values of $r$ yield distinct EA
classes.

Restricting the function to each of the $2^{22}$ cosets of $Z$ gives
a quadratic function on $Z$ whose polar takes exactly two values
$B_0,B_1$ (determined by $t(z)\in\F$). Any EA-equivalence preserves
this unordered pair $\{B_0,B_1\}$ up to simultaneous congruence under
the common linear restriction of the EA map to $Z$. Thus the similarity class of $B_0^{-1}B_1$ is determined up
to inversion. Its characteristic polynomial is
\[
 (X+1)^{2(p-r)}q(X)^2,
\]
since the active diagonal blocks of $B_0^{-1}B_1$ are $C_q$ and
$C_q^\top$ (or their inverses). Hence two such functions can be
EA-equivalent only if their polynomials are equal or reciprocal. Of the $2^{r-2}$ admissible polynomials, none is self-reciprocal when
$r$ is odd (its coefficients would cancel in pairs at $X=1$). When $r$
is even, self-reciprocity fixes the middle coefficient to $1$ and
leaves $r/2-1$ free coefficients. Counting reciprocal orbits yields the
displayed sum, and the extra class $1$ uses only inactive pairs
($\dim(\rad(T_{\mathrm{amb}})\cap Z)=2p$).
\end{proof}

In dimension $32$ ($p=5$), Theorem~\ref{th:many} gives at least ten
EA classes (all with $\ind=13$), at least four of which have no affine
derivative in any nonzero direction. Together with $N_{32,g}$ ($\ind=12$,
Theorem~\ref{th:direct32}), this gives at least eleven EA classes of
non-weakly normal cubic bent functions on $\F^{32}$. As $p$ grows, the
$r=p$ term alone supplies at least $2^{p-3}$ EA classes with no
nonzero affine derivative.

\subsection{Families from copies of \texorpdfstring{$g$}{g}}
\label{sec:single}

The constructions of Section~\ref{sec:twoblock} pair two eleven-variable
blocks $g$ and $h$ (distinguished as marked blocks preserving $\ker t$
by Lemma~\ref{lem:second}(3)) and attain the maximum linearity index
$m-3$. Here we construct non-weakly normal cubic bent functions from
copies of $g$ alone, obtaining both a $32$-variable function $N_{32,g}$
EA-inequivalent to $N_{32}$ (since $\ind(N_{32,g})=12$ while
$\ind(N_{32})=13$) and a five-block family on $60+4r$ variables with
$\ind=m-8$.

\subsubsection{Three copies of \texorpdfstring{$g$}{g} in dimension 32}
\label{sec:direct32}

To prevent cancellation along the graph of an affine bijection without
introducing a second function $h$, the construction below uses three
copies of $g$ and substitutes the coordinate $c_1(w)$ of the third copy
(on $w\in\F^{11}$) for the eleventh coordinate $t$ of the first copy,
evaluating that copy at $(x,c_1(w))$ for $x\in\V$. Because the
restrictions of $g$ to the hyperplanes $c_1=0$ and $c_1=1$ are not bent
(unlike those to $t=0$ and $t=1$), no affine bijection can align the
hyperplanes $c_1(w)=0,1$ (on which the substituted first copy restricts
to the bent functions $g_0,g_1$) with the hyperplanes $t(w)=0,1$ (on
which the third copy restricts to $g_0,g_1$).

\begin{theorem}\label{th:direct32}
Let $x,y,z\in\V$, $u,s\in\F$, $w=(z,s)\in\F^{11}$, and define the
coordinate functional $\lambda:\F^{11}\to\F$ by $\lambda(w)=c_1(w)$.
Then $N_{32,g}:\V\times\V\times\F\times\F^{11}\to\F$ defined by
\[
 N_{32,g}(x,y,u,w)=g(x,\lambda(w))+g(y,u)+g(w)+(\lambda(w)+u)s
\]
is a cubic bent function on $\F^{32}$ with no affine derivative in any
nonzero direction, $\daff(N_{32,g})=15$, and $\ind(N_{32,g})=12$.
\end{theorem}

We first verify that neither restriction of $g$ to a hyperplane
$\lambda=\text{constant}$ is bent. At zero frequency in $(a,b)$ in
\eqref{eq:seed-coordinates}, summing over $a\in\F^4$ in
Lemma~\ref{lem:seed-bent} forces $b(c)=M(c)^{-1}(Lc+t\ell)$. Evaluating the
remaining polynomial in $c\in\F^2$ across the four columns
$c=00,10,01,11$ gives
\[
\begin{array}{c|cccc|c}
 t&00&10&01&11&\text{terms in }c\\ \hline
 0&0000&1100&0110&1010&c_1c_2\\
 1&0100&1011&1111&0000&c_1+c_1c_2
\end{array}
\]
where the four middle columns list $b(c)$. Thus
$W_{g_0}(0)=W_{g_0}(e_{c_1})=32$ and $W_{g_1}(0)=W_{g_1}(e_{c_1})=32$
(identifying $e_{c_1}$ with the coordinate functional $c_1$). Summing
over $t\in\F$ yields $W_g(0,0)=W_g(e_{c_1},0)=64$, so on either
hyperplane $c_1=0$ or $c_1=1$, the Walsh coefficient at frequency zero
is their half-sum or half-difference ($64$ or $0$), not $\pm32$.

\begin{proof}[Proof of Theorem~\ref{th:direct32}]
\emph{Bentness and degree.}
In the Walsh transform of $N_{32,g}$, summing first over $x$ and $y$
using the bent slices $g_{\lambda(w)}$ and $g_u$
(Lemma~\ref{lem:seed-bent}) gives magnitude $32^2$ and an affine phase
in $(\lambda(w),u)$. Summing over $u$ gives a factor $2$ and fixes
$s$ (via the term $us$), leaving a bent slice $g_s$ on $z$
plus an affine function. The total Walsh magnitude is
$32^3\cdot2=2^{16}$. The cubic terms in $y$ survive, so
$\deg N_{32,g}=3$.

\emph{Exclusion of $21$-variable affine restrictions.}
Consider the $21$-variable function $f_0:\V\times\F^{11}\to\F$ given by
\[
 f_0(x,w)=g(x,\lambda(w))+g(w)+\lambda(w)s.
\]
We claim that $\daff(f_0)\le10$. Suppose for contradiction that $f_0$
is affine on an $11$-flat. Since $g(w)+\lambda(w)s$ has two bent
$s$-slices, every Walsh coefficient of it has magnitude at most
$64=2^{11-5}$. Applying Lemma~\ref{lem:exclusion-remove} to $g$ with
$l=\lambda$, a proper projection onto $(x,\lambda(w))$ would yield a
$6$-flat on which $\lambda$ is constant and $g(w)+\lambda(w)s$
(hence $g(w)$) is affine, contradicting Proposition~\ref{prop:seed-nu}.
A full projection makes the $11$-flat the graph of an affine map
$G:\F^{11}\to\F^{11}$, written $w=G(x,t)$, with $\lambda(G(x,t))=t$.
A nonzero vector in the linear kernel of $G$ would yield an affine
derivative of $g$, contradicting $\rad(T_g)=\{0\}$. Thus $G$ is
invertible, and restricting to $t=0$ identifies $g|_{\lambda=0}$ (up
to an invertible affine change of coordinates and an affine summand)
with the bent function $g_0$, contradicting the hyperplane calculation
above.

\emph{Surjectivity of the first two projections.}
Now suppose for contradiction that $N_{32,g}$ is affine on a $16$-flat
$L$. Denote the three block projections
$\pi_1,\pi_2,\pi_3:\V\times\V\times\F\times\F^{11}\to\F^{11}$ by
\[
 \pi_1(x,y,u,w)=(x,\lambda(w)),\qquad
 \pi_2(x,y,u,w)=(y,u),\qquad
 \pi_3(x,y,u,w)=w.
\]
We show that both $\pi_1$ and $\pi_2$ map $L$ onto $\F^{11}$. For $\pi_2$,
the complementary function $f_0(x,w)+us$ is bent on $22$ variables
(summing over $x$, then $u$, then $z$), so its Walsh magnitudes equal
$2^{11}=2^{16-5}$. By Lemma~\ref{lem:exclusion-remove} (with $l(x,u,w)=u$),
a proper projection onto $(y,u)$ would yield an $11$-flat with $u$
constant on which $f_0(x,w)+us$ (hence $f_0$) is affine,
contradicting the claim.

For $\pi_1$, the full complementary function is
$g(y,u)+g(w)+(\lambda(w)+u)s$, which is likewise bent on $22$
variables (summing over $y$, then $u$, then $z$). By
Lemma~\ref{lem:exclusion-remove} (with $l(y,u,w)=\lambda(w)$), a
proper projection onto $(x,\lambda(w))$ would yield an $11$-flat
$L_1$ on which $\lambda(w)$ is constant and
$g(y,u)+g(w)+(\lambda(w)+u)s$ (hence $g(y,u)+g(w)+us$) is affine.
If the projection of $L_1$ onto $(y,u)$ is proper, applying
Lemma~\ref{lem:exclusion-remove} again (with complementary function
$g(w)+us$, bent on twelve variables with Walsh magnitude
$2^6=2^{11-5}$, and $l(u,w)=u$) yields a $6$-flat on which $u$ is
constant and $g(w)$ is affine, contradicting
Proposition~\ref{prop:seed-nu}. If the projection of $L_1$ onto $(y,u)$
is full, then $w$ is an affine function of $(y,u)$ on $L_1$ with a
nontrivial linear kernel (since $\lambda(w)$ is fixed on $L_1$).
Taking a difference along a nonzero vector $(v_y,v_u)$ in that kernel
forces $D_{(v_y,v_u)}g(y,u)+v_us(w)$ to be constant on $L_1$; since
$s(w)$ is an affine function of $(y,u)$, this makes $D_{(v_y,v_u)}g$
affine on all of $\F^{11}$, contradicting $\rad(T_g)=\{0\}$.

\emph{Excluding the third projection.}
Restrict $\pi_1,\pi_2,\pi_3$ to $W=\operatorname{dir}L$. Taking third
differences yields $\pi_1^*T+\pi_2^*T+\pi_3^*T=0$. No nonzero vector of
$W$ can lie in $\ker\pi_2\cap\ker\pi_3$ or $\ker\pi_1\cap\ker\pi_3$,
because surjectivity of $\pi_1$ or $\pi_2$ would place its image in
$\rad(T)=\{0\}$. If $\pi_3$ were also surjective, then
$\ker\pi_1\cap\ker\pi_2=\{0\}$ as well (by $\rad(T)=\{0\}$ on the
third block), so $\pi_1(\ker\pi_3)$ and $\pi_1(\ker\pi_2)$ would both
have dimension five and satisfy
$T(\pi_1(\ker\pi_3),\pi_1(\ker\pi_2),\F^{11})=0$ (their lifts overlap only
in the first block). Lemma~\ref{lem:seed-expansion}(2) would then force
both to equal $A$, contradicting $t(\pi_1(\ker\pi_3))=0$ and $t(A)=\F$.

Set $p=\rk\pi_3\le10$, $d=\dim(\ker\pi_1\cap\ker\pi_2)$, and
$U=\ker\pi_3$. Both $\pi_1$ and $\pi_2$ are injective on $U$, of
dimension $16-p\ge6$. For $v\in U$ and $v'\in W$, the covectors
\[
 \pi_1^*T(\pi_1(v),\pi_1(v'),\cdot)
 =\pi_2^*T(\pi_2(v),\pi_2(v'),\cdot)
\]
lie in $\pi_1^*(\F^{11})^*\cap\pi_2^*(\F^{11})^*$, which has dimension
$22-(16-d)=6+d$. By surjectivity of $\pi_1$, their span has dimension
$11-\dim\{e\in\F^{11}:T(\pi_1(U),e,\F^{11})=0\}$. Since $\dim\pi_1(U)\ge6$,
Lemma~\ref{lem:seed-expansion}(2) bounds the annihilator dimension by
three, so $6+d\ge8$ and $d\ge2$.

Identify $\ker\pi_1\cap\ker\pi_2$ with its image $D\le\F^{11}$ under
$\pi_3$ (note that $\lambda(v)=0$ for every $v\in D$). Since
$\dim D=d\ge2$, there exists a nonzero vector $v\in D\cap\ker s$.
Because both $\lambda(v)=0$ and $s(v)=0$, the derivative $D_vg$ is
balanced on each $s$-slice (hence globally balanced on $\F^{11}$) and
constant on $\pi_3(L)$, with polar rank at least four by
Lemma~\ref{lem:seed-expansion}(1). Lemma~\ref{lem:bal-quad} therefore
gives $p\le11-2-1=8$. Now $\dim\pi_1(U)\ge8$, so its annihilator
vanishes by $\rk(T_e)\ge4$. Hence $6+d\ge11$, forcing $d=5$ and
$\ker\pi_1=\ker\pi_2$ on $W$, so $\pi_2$ is an invertible affine
function of $\pi_1$ on $L$.

Because $\lambda$ varies on $L$ and vanishes on $D$, we have $p\ge6$.
If $s(D)=0$, then $g|_{\pi_3(L)}$ has five independent directions of
constant derivative; subtracting an affine extension descends
$g|_{\pi_3(L)}$ to a Boolean function in $p-5\le3$ variables, which is
affine on a flat of dimension at least $1$ (Lemma~\ref{lem:small-affine}),
lifting to an affine $6$-flat of $g$, a contradiction. Otherwise
$D\cap\ker s$ has dimension four. If $p\ge7$, the quotient of
$g|_{\pi_3(L)}$ (after an affine correction) has dimension
$p-4\in\{3,4\}$ and is affine on a $2$-flat by
Lemma~\ref{lem:small-affine}; lifting again gives an affine $6$-flat
of $g$, a contradiction. Thus $p=6$.

Pick $v\in D$ with $s(v)=1$. Differentiating $N_{32,g}$ along $v$
shows that $D_vg(w)+\lambda(w)+u$ is constant on $L$, so $u$ is
determined by $w$ on $L$. Since $u$ is also an affine function of
$\pi_1$ and $\pi_1(U)=\ker t$ has dimension ten, surjectivity of
$\pi_2$ forces $u=\lambda(w)+\epsilon$ for a constant $\epsilon\in\F$,
reducing the coupling to $\epsilon s$. Moreover, for each
$w\in\pi_3(L)$, all $x\in\V$ occur because $\pi_1(U)=\ker t$. Setting
$x=0$ makes both $\pi_1$ and $\pi_2$ depend only on the single variable
$\lambda(w)$, so their contributions are affine. Thus $g$ is affine on
the $6$-flat $\pi_3(L)$, contradicting Proposition~\ref{prop:seed-nu}.

Conversely, setting $x=y$, $u=\lambda(w)$, and restricting $w$ to an
affine $5$-flat of $g$ cancels the first two copies of $g$ and the
coupling, giving $\daff(N_{32,g})=10+5=15$.

\emph{Linearity index and radical.}
Let $N$ be either $\ker t$ or $\ker\lambda$ in $\F^{11}$. We claim that no
$6$-space $D\le\F^{11}$ satisfies $T(D,D,N)=0$, and that a $5$-space $D$
satisfies $T(D,D,N)=0$ only if $D=A$. Indeed, for any $D$ with
$\dim D\ge5$ and $T(D,D,N)=0$, contraction by any vector of $D$ maps
$D$ into the $1$-dimensional annihilator $N^\perp\le(\F^{11})^*$ and hence
has rank at most $11-5+1=7$. By Lemma~\ref{lem:seed-expansion}(1) and
its proof, $D\subseteq A\oplus B$ (since any vector with nonzero
$C$-component has rank at least $8$). Testing against $e_{c_2}\in N$
gives a symplectic form on $A_0\oplus B$ (since $M_2$ is invertible),
whose totally isotropic subspaces have dimension at most $4$; thus
$\dim D\le5$, and when $\dim D=5$ the coordinate $t$ must vary on $D$.
Pairing a vector $d_0\in D$ with $t(d_0)=1$ against $D\cap\ker t$ and
testing on $B\subseteq N$ forces $D\cap\ker t=A_0$ by nonsingularity of
$B_J$. Testing $d_0$ against $A_0$ and $e_{c_2}\in N$ then forces
$M_2b(d_0)=0$ and hence $b(d_0)=0$, giving $D=A$.

For any $\mathcal M$-subspace of $f_0$, its two projections satisfy
$T(D,D,\ker t)=0$ and $T(D,D,\ker\lambda)=0$ (by testing third
differences against directions varying $x$ alone or $w$ in
$\ker\lambda$). If both projections have dimension at most four, the
subspace has dimension at most eight. If the first projection equals
$A$, then $t$ varies, so the second cannot equal $A$ (as
$\lambda(A)=0$), and $t=\lambda$ costs one dimension, leaving at most
eight. If the second projection equals $A$ and the first has dimension
four, dimension nine would require the full product, contradicting
$D_{e_{a_1}}D_{e_t}g\equiv1$ on the second block. Taking $A_0$
independently on both blocks gives $\ind(f_0)=8$. Applying
Theorem~\ref{th:index} with $k=1$, $f_1=g(y,u)$, $t_1=u$, $s_1=s$,
and $R=f_0$ yields $\ind(N_{32,g})=4+8=12$.

Finally, any vector in $\rad(T_{N_{32,g}})$ has zero $y$- and
$u$-components by testing on the second block alone
(Lemma~\ref{lem:seed-expansion}(1)). Testing on two directions varying
$x$ alone shows that its first-block projection has contraction
vanishing on $\ker t\times\ker t$, hence of rank at most two, so it
vanishes as well. The remaining $w$-component vanishes by testing on
arbitrary $w$-directions. Thus $\rad(T_{N_{32,g}})=\{0\}$.
\end{proof}

Since $\ind(N_{32,g})=12$ while $\ind(N_{32})=13$ by
Corollary~\ref{cor:all}, the two explicit $32$-variable cubic bent
functions $N_{32,g}$ and $N_{32}$ are EA-inequivalent.

\subsubsection{Five copies of \texorpdfstring{$g$}{g}}
\label{sec:five}

The two-block constructions of Section~\ref{sec:twoblock} achieve
$m-\ind(f)=3$. Using five identical copies of $g$ in \eqref{eq:block}
yields a family with $m-\ind(f)=8$ and characterizes its weak
normality completely in terms of restrictions of the five-variable
function $H:\F^5\to\F$.

Call a $3$-dimensional subspace of $\F^5$ a \emph{pairing space} if it
is defined by two equations $s_i=s_j$ and $s_k=s_l$ for four distinct
indices $i,j,k,l\in\{1,\dots,5\}$, leaving the fifth coordinate free.

\begin{theorem}\label{th:five}
Let $H:\F^5\to\F$ have degree at most three. Suppose that
$\rad(T_H)=\{0\}$, that $T_H$ vanishes on the triples of a hyperplane
$V\le\F^5$, and that the restrictions of $H$ to both cosets of $V$ are
bent. (Note that $\rad(T_H)=\{0\}$ on $\F^5$ makes $V$ unique: writing
$T_H=w\wedge B$ with $V=\ker w$, trivial radical forces $B|_V$ to be
nonsingular, so no second hyperplane on which $T_H$ vanishes can meet
$V$ in a $3$-dimensional totally isotropic subspace.) For the
five-block function $F_H$ in \eqref{eq:block},
\[
 \daff(F_H)<30
 \quad\Longleftrightarrow\quad
 H\text{ is nonaffine on every translate of every pairing space}.
\]
\end{theorem}

If $H$ is affine on a translate of a pairing space, identify the
inputs of the two paired blocks in $\F^{11}$ on each pair: the two copies of
$g$ cancel and the bilinear coupling reduces to a constant multiple of
the common $t$-coordinate. On the unpaired block choose an affine
$5$-flat with $t$ constant (Lemma~\ref{lem:seed-hyperplane}). Together
with the $3$-flat in $\F^5$, this gives an affine restriction of
dimension $2\cdot11+5+3=30$.

For the converse, we first remove blocks whose projections are proper.
For a subset $I\subseteq\{1,\dots,5\}$, put $k_I=|I|$, $r_I=5-k_I$,
$d_I=6k_I+r_I$, and define $F_I:(\F^{11})^{k_I}\times\F^5\to\F$ by
\[
 F_I=\sum_{i\in I}\bigl(g(z_i)+s_it(z_i)\bigr)+H(s),
 \qquad z_i\in\F^{11},\quad s\in\F^5.
\]
For each $i\in I$, write $F_I=g(x_i,t_i)+\psi_i(v)$, where $v$ excludes
$x_i$ and
\[
 \psi_i(v)=\sum_{j\in I\setminus\{i\}}\bigl(g(z_j)+s_jt(z_j)\bigr)+s_it_i+H(s).
\]
With $s_j$ fixed for $j\notin I$, the Walsh magnitudes of $\psi_i$ equal
$2\cdot64^{k_I-1}$ (summing over $t_i$ fixes $s_i$, and each other
block fixes its own $s$-coordinate). Summing over the $r_I$ free
coordinates $s_j$ ($j\notin I$) yields
$|W_{\psi_i}|\le2^{r_I+1}\cdot64^{k_I-1}=2^{d_I-5}$. If a $d_I$-flat on
which $F_I$ is affine projects properly onto $z_i$,
Lemma~\ref{lem:exclusion-remove} yields a $(d_I-5)$-flat on which
$t_i$ is constant and $\psi_i$ is affine; dropping the fixed $t_i$
(which turns $s_it_i$ into a linear term in $s_i$) leaves an affine
$(d_I-5)$-flat for $F_{I\setminus\{i\}}$.

\begin{proof}[Completion of the proof of Theorem~\ref{th:five}]
Suppose $F_H$ is affine on a $30$-flat. Iterate the removal above,
using $d_I-5=6(k_I-1)+(r_I+1)$. At termination, let $I$ be the set of
surviving blocks; note that $I\ne\varnothing$ since $d_\varnothing=5$
while any affine restriction of $H$ has dimension at most $4$ (as
$\rad(T_H)=\{0\}$). The direction $W$ of the resulting $d_I$-flat
projects surjectively onto every surviving block $i\in I$. Put
\[
 Q=\pi_s W,\qquad Y=\pi_{(\F^{11})^I}W,\qquad
 K=W\cap(\F^{11})^I,\qquad Z=W\cap\F^5,
 \qquad q=\dim Q,\quad j=\dim Z.
\]
Then $\dim Y=d_I-j$ and $\dim K=d_I-q$. Third differences on $W$ give
\[
 T^{\oplus k_I}(K,Y,Y)=0,\qquad T_H(Z,Q,Q)=0.
\]
Varying $s$ along $Z$ shows that $H$ is affine on a translate of $Z$.

Order the surviving blocks arbitrarily. Let $D_i$ be the projection
onto block $i$ of vectors in $Y$ vanishing on all earlier blocks, and
let $B_i$ be the projection onto block $i$ of vectors in $K$ vanishing
on all later blocks. The two lifts overlap only in block $i$. Since $Y$
projects onto $\F^{11}$ in block $i$, we have $T(D_i,B_i,\F^{11})=0$. Put
$d_i=\dim D_i$ and $b_i=\dim B_i$, so $\sum_{i\in I}d_i=\dim Y$ and
$\sum_{i\in I}b_i=\dim K$. Lemma~\ref{lem:seed-expansion}(2) gives
\begin{equation}\label{eq:exclusion-flags}
 p=\sum_{i\in I}(11-d_i-b_i)=q+j-5-r_I\ge0.
\end{equation}
If $p=0$, every pair $(d_i,b_i)$ is $(11,0)$ or $(0,11)$, so
$11\mid\dim K$. Moreover, by the equality case of
Lemma~\ref{lem:seed-expansion}(2), no pair with $d_i+b_i=10$ and $d_i,b_i>0$ can occur other than $(5,5)$.

Since $j\le q$, \eqref{eq:exclusion-flags} gives $q\ge3$. If $q=5$,
then $\rad(T_H)=\{0\}$ forces $j=0$, giving $r_I=p=0$, impossible
since $\dim K=25$ is not divisible by $11$.

Suppose $q=4$. Then $j\ge1+r_I$. We claim $j\ge3$: for $r_I=1$, $j=2$
gives $p=0$ and $\dim K=21$; for $r_I=0$, $j=1$ gives $p=0$
and $\dim K=26$; and for $r_I=0,j=2$, we get $p=1$ and
$\dim K=26\equiv4\pmod{11}$, forcing the unique exceptional index to
have $(d_i,b_i)=(6,4)$, impossible by Lemma~\ref{lem:seed-expansion}(2).
Since $j\ge3$, the form $T_H|_Q$ factors through $Q/Z$ of dimension at
most one and therefore vanishes. By uniqueness of $V$, we have $Q=V$.
On a translate of $V$, the bent restriction of $H$ cannot be affine on
a flat of dimension $j\ge3$, contradicting \eqref{eq:exclusion-walsh}.

Thus $q=3$, so $r_I\le1$. If $r_I=0$, then $\dim K=27$ rules out
$p=0$, leaving $p=1$, $j=3$, and $Y=K$. Reduction modulo $11$
forces the exceptional index to have $b_i=5$ and hence $d_i=5$, so
$D_i=B_i=A$ by Lemma~\ref{lem:seed-expansion}(2). Take the forward and
reverse lifts of $e_{a_1}$ and $e_t$ (with zero $s$-component since
$Y=K$); their supports meet only in the exceptional block, so the mixed
second difference on the flat is $D_{e_{a_1}}D_{e_t}g=1$, a
contradiction.

Finally let $r_I=1$. Then $j=3$, $p=0$, $Y=K$, and $W=K\oplus Q$.
There are two blocks of type $(11,0)$ and two of type $(0,11)$.
Projecting $K$ onto the two blocks of the first type is injective (the
first nonzero coordinate of a kernel vector would force $d_i=0$), and
projecting onto the other two is injective (via the last nonzero
coordinate and $b_i$). By dimension, both projections are isomorphisms,
so $K$ is the graph of a linear isomorphism $U:(\F^{11})^2\to(\F^{11})^2$
preserving $T\oplus T$. For each output block $j$ and any two vectors
from distinct input blocks, choosing a third argument in the $j$th
output block via surjectivity of $U$ shows that the images of the
two input blocks in output block $j$ span $\F^{11}$ and mutually annihilate
each other under $T(\cdot,\cdot,\F^{11})$. By Lemma~\ref{lem:seed-expansion}(2),
one image is zero and the other is all of $\F^{11}$, so $U$ pairs the four
surviving blocks.

For $x\in K$, let $t_I(x)\in\F^5$ record its four $t$-coordinates with
zero in the removed position. Mixed second differences along $(x,0)$
and $(0,s)$ ($s\in Q$) place $t_I(K)\subseteq Q^\perp$ ($\dim Q^\perp=2$).
Surjectivity onto each surviving block ensures that both $t$-coordinates
of each pair are nonzero on $K$, so the two disjoint pairs each
contribute at least one dimension to $t_I(K)$. Since $\dim Q^\perp=2$,
each pair projects onto a $1$-dimensional subspace of $Q^\perp$ with
both coordinates nonzero, necessarily $\langle(1,1)\rangle$. Hence $Q$ equates the two
coordinates in each pair and leaves the removed coordinate free. Since
$Q=Z$, the function $H$ is affine on a translate of this pairing space.
\end{proof}

For $s\in\F^5$, define linear coordinate maps $w:\F^5\to\F$ and
$X,Y:\F^5\to\F^2$ (together giving an invertible linear change of
coordinates on $\F^5$) by
\[
 w(s)=s_1+s_2,\qquad X(s)=(s_2,s_3)^\top,\qquad
 Y(s)=(s_3+s_4,\,s_3+s_5)^\top,
\]
and define $H_0:\F^5\to\F$ by $H_0(s)=X(s)\cdot((I_2+w(s)\Gamma_2)Y(s))$,
where $\Gamma_2\in\F^{2\times2}$ is defined in Section~\ref{sec:ext26}.
For every integer $r\ge0$, define
$B_r:(\F^{11})^5\times\F^5\times(\F^2\times\F^2)^r\to\F$ by
\begin{equation}\label{eq:family}
 B_r=F_{H_0}+\sum_{j=1}^r u_j\cdot\bigl((I_2+w\Gamma_2)v_j\bigr),
 \qquad u_j,v_j\in\F^2.
\end{equation}

\begin{theorem}\label{th:five-family}
For each $r\ge0$, the function $B_r$ is an explicit cubic bent function
on $\F^{60+4r}$ with no affine derivative in any nonzero direction,
$\daff(B_r)=29+2r$, and $\ind(B_r)=22+2r$.
\end{theorem}
\begin{proof}
Since $I_2$ and $I_2+\Gamma_2$ are invertible, Section~\ref{sec:walsh}
shows that $B_r$ is bent, and it has degree three from the blocks $g$
on disjoint variables. Set $V=\ker w\le\F^5$. On $V$, define
$Q_0,P_0:V\to\F$ by $Q_0=X\cdot Y$ and $P_0=X\cdot(\Gamma_2Y)$. Because
$I_2,\Gamma_2,I_2+\Gamma_2$ are invertible, $Q_0,P_0$, and $Q_0+P_0$
have nonsingular polars, so both cosets of $V$ give bent restrictions
of $H_0$. Pulling $B_{P_0}$ back from $V$ to $\F^5$ along the
coordinate projection $(w,X,Y)\mapsto(X,Y)$, we have
$T_{H_0}=w\wedge B_{P_0}$, whose radical is zero (any vector
with $w=1$ contracts to $B_{P_0}$ on $V$, while a nonzero vector
in $V$ pairs nontrivially with $V$ and a vector with $w=1$). The
unique hyperplane on which $T_{H_0}$ vanishes is $V$, since any other
meets $V$ in a $3$-space that cannot be totally isotropic for
$B_{P_0}$.

Suppose $H_0$ is affine on a translate of a pairing space $S$. Bentness
of the slices rules out $S\subseteq V$, so $S\cap V$ is a $2$-plane
containing the all-ones vector $e=(1,1,1,1,1)^\top$. Both slices must
be affine on translates of $S\cap V$. In $(w,X,Y)$ coordinates,
$e=(0,(1,1)^\top,(0,0)^\top)$. Orthogonality to $e$ for $B_{Q_0}$ and
$B_{P_0}$ forces $Y_1+Y_2=0$ and $Y_1=0$, so
\[
 S\cap V=\{s_1=s_2,\ s_3=s_4=s_5\}.
\]
Any two disjoint pair equations holding on $S\cap V$ must include
$s_1=s_2$, contradicting $S\not\subseteq V$. Theorem~\ref{th:five}
gives $\daff(F_{H_0})\le29$. Conversely, pairing $(1,2)$ and $(3,4)$,
choosing an affine $5$-flat with constant $t$ on block $5$
(Lemma~\ref{lem:seed-hyperplane}), and restricting $s$ to the $2$-plane
$s_1=s_2$, $s_3=s_4=s_5$ (where $Y=0$ and $H_0=0$) gives
$\daff(F_{H_0})\ge22+5+2=29$.

Applying Lemma~\ref{lem:extend} inductively gives $\daff(B_r)=29+2r$.
The form $T_{B_r}$ is the direct sum of five copies of $T$ and
$w\wedge\mathcal B_0$, where $\mathcal B_0$ is the nonsingular alternating form on
the remaining $4+4r$ variables coming from $r+1$ copies of $B_{P_0}$,
so $\rad(T_{B_r})=\{0\}$. Writing
$R=H_0+\sum_{j=1}^r u_j\cdot((I_2+w\Gamma_2)v_j)$, any
$\mathcal M$-subspace of $R$ containing a vector with $w=1$ has
dimension at most one (since $w\wedge\mathcal B_0$ contracts nonsingularly
on $\ker w$), while inside $\ker w$ isotropy for the slice bounds
its dimension by $2+2r$. Setting $w=0$, $Y=0$, and $v_1=\dots=v_r=0$
with $X,u_1,\dots,u_r$ free attains dimension $2+2r$.
Theorem~\ref{th:index} (optimized at $J=\varnothing$) gives
$\ind(B_r)=20+(2+2r)=22+2r$.
\end{proof}

\begin{proposition}\label{prop:ea}
For functions $H,H':\F^5\to\F$ satisfying the hypotheses of
Theorem~\ref{th:five}, $F_H$ and $F_{H'}$ are EA-equivalent if and only
if $H$ and $H'$ differ by a permutation of the five input coordinates,
a translation, and an affine summand.
\end{proposition}
\begin{proof}
Such transformations lift to $F_H$ by permuting blocks, translating
$s$, and absorbing the induced linear terms in $t(z_i)$ into the affine
summand. Conversely, let an EA-equivalence send $F_H$ to $F_{H'}$ with
linear part $G$ and translation $(z_0,s_0)$. The linear
part $G$ preserves the third-difference form, which in both cases is
a direct sum of five copies of $T$ and a five-dimensional form. All six
summands have zero radical and are indecomposable as orthogonal direct
sums (for $T$ by the strict bound in Lemma~\ref{lem:seed-expansion}(2),
and for the $5$-space because any splitting would contain a summand of
dimension at most two, which must lie in the radical). Projecting the
images of the input summands onto a single output summand gives
pairwise orthogonal subspaces spanning that summand, so the
intersection of any one image with the sum of the others lies in the
radical. Hence exactly one input summand contributes to each output
summand, forcing a permutation that preserves the $5$-space. Relabeling
blocks, let $L_i:\F^{11}\to\F^{11}$ and $B_s:\F^5\to\F^5$ be the
induced linear maps on block $i$ and on $\F^5$. Mixed second
differences across block $i$ and $\F^5$ yield
$t(L_ix)(B_ss)_i=t(x)s_i$ for all $x,s$, forcing $(B_ss)_i=s_i$ over
$\F$. Setting all five block inputs to zero (so the block translations
$z_{0,i}$ contribute only linear functions of $s$) shows that $H$
and $H'$ differ by the permutation, the translation $s_0$, and an
affine summand.
\end{proof}

By an exhaustive search (not used in the proof of
Theorem~\ref{th:five-family}), fixing one of the $31$ nonzero linear
functionals $w$ on $\F^5$ together with four linear coordinates
completing $w$ to a basis of $(\F^5)^*$ (identifying $\ker w\cong\F^4$),
the choices of a nonsingular alternating bilinear form $Q_0$ on $\F^4$
($28$ choices), a nonsingular alternating bilinear form $P_0$ on $\F^4$
with $Q_0+P_0$ nonsingular ($12$ choices per $Q_0$), and a linear form
$l$ on $\F^4$ ($16$ choices) yield
$31\cdot28\cdot12\cdot16=166{,}656$ functions $H:\F^5\to\F$ modulo
affine summands satisfying the hypotheses of Theorem~\ref{th:five},
partitioned into $5{,}208$ translation orbits of size $32$. Of these,
$360$ translation orbits ($11{,}520$ functions) are nonaffine on every
translate of every pairing space: none when $\operatorname{wt}(w)$
is odd, $240$ when $\operatorname{wt}(w)=2$, and $120$ when
$\operatorname{wt}(w)=4$. By Proposition~\ref{prop:ea}, these
form five $S_5$-orbits of sizes $60,60,60,60,120$, represented by:
\begin{align*}
 H_1(s)&=s_1s_2s_3+s_1s_2s_4+s_2s_3s_4+s_1s_2s_5+s_1s_3s_5+s_2s_3s_5\\
       &\quad+s_1s_2+s_2s_3+s_2s_4+s_3s_4+s_1s_5+s_4s_5,\\
 H_2(s)&=s_1s_2s_3+s_2s_3s_5+s_2s_4s_5+s_3s_4s_5\\
       &\quad+s_1s_2+s_1s_3+s_1s_4+s_3s_4+s_3s_5+s_4s_5,\\
 H_3(s)&=s_1s_2s_3+s_1s_2s_4+s_2s_3s_4+s_1s_2s_5+s_1s_3s_5+s_3s_4s_5\\
       &\quad+s_1s_2+s_2s_3+s_2s_4+s_3s_4+s_1s_5+s_2s_5,\\
 H_4(s)&=s_1s_2s_3+s_1s_2s_4+s_1s_3s_4+s_2s_3s_4+s_1s_2s_5+s_1s_3s_5\\
       &\quad+s_1s_2+s_1s_3+s_2s_3+s_1s_4+s_2s_4+s_2s_5,\\
 H_5(s)&=s_1s_2s_3+s_2s_3s_4+s_2s_4s_5+s_3s_4s_5\\
       &\quad+s_1s_2+s_1s_3+s_2s_3+s_1s_4+s_2s_4+s_3s_5,
\end{align*}
where $H_3$ has orbit size $120$ and $\operatorname{wt}(w)=4$,
while $H_1,H_2,H_4,H_5$ each have orbit size $60$ and
$\operatorname{wt}(w)=2$. Here
$H_4(s_1,s_2,s_3,s_4,s_5)=H_0(s_2,s_3,s_1+1,s_5+1,s_4)+1+s_1+s_2+s_4$.

\section{Asymptotic Properties}
\label{sec:random}

Section~\ref{sec:constructions} establishes the existence of non-weakly
normal cubic bent functions, but its explicit functions $N_{22+2p}$
only lower $\daff(f)$ to $m-1$. This section asks how
strongly cubic bent functions can fail weak normality and how abundant
they are. Together with Section~\ref{sec:constructions}, the first two
subsections strengthen non-weak normality past dimension $m$ in three
steps. Section~\ref{sec:constructions} gives explicit functions ruling out
$m$-flats on which $f$ is affine ($\daff(f)=m-1$). Turning to the
probabilistic method, Sections~\ref{sec:random-gap} and~\ref{sec:bias}
study the cubic bent function $F_H:\F^{12k}\to\F$ obtained by
combining $k$ copies of $g$ with a homogeneous cubic polynomial
$H:\F^k\to\F$ chosen uniformly at random.
Section~\ref{sec:random-gap} shows that $\daff(F_H)$ drops linearly
below $m$ to $\frac{11}{24}n+\Theta(\sqrt n)$ with probability tending
to one.
Section~\ref{sec:bias} shows that on every flat of dimension down to
about $0.493n$ (below $m$), the correlation of $F_H$ with every affine
function decays exponentially, whereas for general bent functions
\eqref{eq:poisson} guarantees small correlation only on flats of
dimension strictly larger than $m$.
Finally, Section~\ref{sec:lifting} shows that non-weakly normal cubic
bent functions are abundant: out of $2^{n^3/6+O(n^2)}$ cubic Boolean
functions on $\F^n$ in total, a generalized Maiorana--McFarland
secondary construction spans at least $2^{n^3/24-O(n^2)}$
EA-equivalence classes, both with gap $m-\daff(f)=\Omega(\sqrt n)$ and
with extremal parameters $\daff(f)=m-1$ and $\ind(f)=m-3$.

\subsection{Upper bounds on \texorpdfstring{$\daff(f)$}{dim\_aff(f)} via the probabilistic method}
\label{sec:random-gap}

Work in the $k$-block family \eqref{eq:block} on $n=12k$ variables,
choosing $H:\F^k\to\F$ uniformly at random from the vector space of all
homogeneous cubic Boolean functions (including zero, so each of the
$\binom{k}{3}$ degree-three monomials is included independently with
probability $1/2$; for $k<3$ only $H=0$ occurs). Every outcome $F_H$ is
bent of degree three (from the blocks $g$). We prove that
\begin{equation}\label{eq:typical}
 \daff(F_H)=\frac{11}{2}k+\Theta(\sqrt k)
 \qquad\text{with probability tending to one as }k\to\infty.
\end{equation}
For the upper bound, we first determine $\daff(G_k)$ exactly (when the
coordinates $s$ are held fixed), and then count linear sections of the
projection onto $\F^k$.

For a flat $P\subseteq\F^{11}$, let $K(P)$ be the subspace of directions
$v\in\operatorname{dir}P$ for which $D_vg$ is constant on $P$.

\begin{lemma}\label{lem:local-dim}
Every flat $P\subseteq\F^{11}$ satisfies $\dim P+\dim K(P)\le11$.
\end{lemma}
\begin{proof}
Put $p=\dim P$ and $r=\dim K(P)$. For $p=11$ we have $r=0$ since
$\rad(T)=\{0\}$. For $p=10$, any nonzero $v\in K(P)$ would make
$\operatorname{dir}P$ totally isotropic for $T_v$, contradicting
$\rk(T_v)\ge4$ (Lemma~\ref{lem:seed-expansion}(1)). For $p=9$, two
independent vectors in $K(P)$ would span a nonzero $v$ with $t(v)=0$,
whose derivative $D_vg$ is balanced on each $t$-slice (hence balanced
on $\F^{11}$) with polar rank at least $4$, contradicting
Lemma~\ref{lem:bal-quad}; thus $r\le1$.

Suppose $p\le8$ and $p+r\ge12$. Then $p-r\le4$. Subtracting an affine
extension of the constant-derivative functional on $K(P)$ makes $g|_P$
descend to a Boolean function in $p-r\le4$ variables. By
Lemma~\ref{lem:small-affine}, this quotient is affine on a flat of
dimension at least $\lceil(p-r)/2\rceil$. Lifting along $K(P)$ gives an
affine restriction of $g$ of dimension at least
$r+(p-r)/2=(p+r)/2\ge6$, contradicting Proposition~\ref{prop:seed-nu}.
\end{proof}

\begin{proposition}\label{prop:directsum}
For every $k\ge1$, $\daff(G_k)=\lfloor11k/2\rfloor$.
\end{proposition}
\begin{proof}
Let $W\le(\F^{11})^k$ be the direction of a flat on which $G_k$ is
affine. For each $1\le i\le k$, let $D_i\le\F^{11}$ be the projection
onto the $i$-th $\F^{11}$-coordinate block of vectors in $W$ vanishing
on blocks $1,\dots,i-1$, and let $B_i\le\F^{11}$ be the projection
onto the $i$-th $\F^{11}$-coordinate block of vectors in $W$ vanishing
on blocks $i+1,\dots,k$. Then
$\sum_{i=1}^k\dim D_i=\sum_{i=1}^k\dim B_i=\dim W$. Lifts of vectors in
$D_i$ and $B_i$ overlap only in block $i$, so their mixed second
difference of $g$ vanishes on the $i$th projection of the flat. Choose
a translate $P_i$ of $D_i+B_i$ inside that projection. For every
$v\in D_i\cap B_i$, the derivative $D_vg$ on $P_i$ is invariant under
both $D_i$ and $B_i$, hence constant. Lemma~\ref{lem:local-dim} gives
\[
 \dim D_i+\dim B_i=\dim P_i+\dim(D_i\cap B_i)\le11.
\]
Summing over $i=1,\dots,k$ proves the upper bound. Conversely,
identifying inputs in successive pairs of blocks (and using an affine
$5$-flat of $g$ on the last block when $k$ is odd) attains
$\lfloor11k/2\rfloor$.
\end{proof}

Set $a_k=\lfloor11k/2\rfloor$.

\begin{theorem}\label{th:tail}
Let $k\ge1$, set $a_k=\lfloor11k/2\rfloor$, and let $d,r$ be integers
with $d\le6k$ and $1\le r\le d-a_k$. For a uniformly random homogeneous
cubic Boolean function $H:\F^k\to\F$,
\begin{align*}
 \Pr\{\daff(F_H)\ge d\}
 &\le\frac{\Gaussian{k}{r}}{\Gaussian{d-a_k}{r}}\,
   2^{(11k-a_k)r-\binom{r}{3}}\\
 &<4\cdot2^{(12k-d)r-\binom{r}{3}}.
\end{align*}
\end{theorem}
\begin{proof}
Write $\F^{12k}=(\V)^k\times\F^k\times\F^k$ with coordinates $(x,t,s)$
and let $\pi_s:\F^{12k}\to\F^k$ be the projection $(x,t,s)\mapsto s$.
Suppose $F_H$ is affine on a $d$-flat $L$. For each fixed $s\in\F^k$,
the restriction of $F_H$ to $(\V)^k\times\F^k\times\{s\}$ equals $G_k$
up to an affine function, so every fiber $L\cap\pi_s^{-1}(s)$ has
dimension at most $a_k$ by Proposition~\ref{prop:directsum}. Thus the
projection $\pi_s(L)$ has dimension $q\ge d-a_k$. The number of
$r$-dimensional subspaces of $\operatorname{dir}L$ whose projection to
$\F^k$ is injective is $\Gaussian{q}{r}2^{(d-q)r}$ (choose the
$r$-dimensional image in the projection, then lift each basis vector
freely along the $(d-q)$-dimensional kernel). This quantity increases
with $q$ because $\Gaussian{q}{r}2^{-qr}$ is a positive constant times
$\prod_{i=0}^{r-1}(1-2^{i-q})$.

In the ambient space $\F^{12k}$, there are $\Gaussian{k}{r}2^{11kr}$
such $r$-dimensional subspaces. Fix any one of them, say $U$. Choose
$r$ pivot coordinates of $s$ whose restrictions form a basis of the
dual of $\pi_s(U)$ (inducing a linear isomorphism $\pi_s(U)\cong\F^r$).
Conditioning on all coefficients of $H$ except the $\binom{r}{3}$
triples among those $r$ coordinates leaves a uniformly random
homogeneous cubic polynomial in $r$ variables. Substituting the
remaining coordinates of $s$ as linear functions of the pivot
coordinates yields a fixed affine shift of the degree-$3$ component
modulo degree at most two, and the terms from $G_k$ together with any
translation of $U$ also affect this space only by a deterministic
shift. Thus the degree-$3$ component of $F_H|_U$ vanishes with
probability $2^{-\binom{r}{3}}$.

Let $N$ be the number of $r$-dimensional linear subspaces $U$
whose projection to $\F^k$ is injective on which the cubic part of
$F_H|_U$ vanishes. Whenever $\daff(F_H)\ge d$, there are deterministically at
least $\Gaussian{d-a_k}{r}2^{a_kr}$ such subspaces, so
$N\ge\Gaussian{d-a_k}{r}2^{a_kr}$. By linearity of expectation,
$\mathbb E[N]=\Gaussian{k}{r}2^{11kr-\binom{r}{3}}$, and Markov's
inequality yields the first bound. The second follows from
$2^{r(u-r)}\le\Gaussian{u}{r}<4\cdot2^{r(u-r)}$, using
\[
 \prod_{i\ge1}(1-2^{-i})
 >\Bigl(1-\tfrac12\Bigr)\Bigl(1-\tfrac14\Bigr)
  \Bigl(1-\sum_{i\ge3}2^{-i}\Bigr)
 =\tfrac{9}{32}>\tfrac14. \qedhere
\]
\end{proof}

Concretely, when $k=149$, $d=894$, and $r=75$, Theorem~\ref{th:tail}
gives $\Pr\{\daff(F_H)\ge894\}<2^{-473}$. In fact
$\Pr\{\daff(F_H)\ge6k\}<1$
holds for every $k\ge149$, because at $d=6k$ and $r=\lceil k/2\rceil$
the expression $\binom{r}{3}-6kr$ is minimized for fixed $r$ at $k=2r$,
and $r\bigl((r-1)(r-2)/6-12r\bigr)$ increases for $r\ge75$ with value
at least $25$.

We first record the deterministic lower bound valid for every $H$ of
degree at most three: pairing the $k$ blocks and their $s$-coordinates
successively (fixing an unpaired $s_k$ to zero and taking an affine
$5$-flat of $g$ when $k$ is odd) yields $a_k$ dimensions plus the
dimension of any affine restriction of the induced polynomial of degree
at most three on $b=\lfloor k/2\rfloor$ free variables. Any polynomial
of degree at most three on $b$ variables restricts to a polynomial of
degree at most two on a subspace of dimension at least
$\lfloor\sqrt b\rfloor$: having chosen $i$ independent directions with
zero third difference on their span, the next direction must satisfy at
most $\binom{i}{2}$ linear equations, and $b-\binom{i}{2}>i$ at each
required step. A totally isotropic subspace for the resulting polar
retains at least half of these dimensions, giving
$\daff(F_H)\ge a_k+\Omega(\sqrt k)$ for every $H$ with $\deg H\le3$.

\begin{corollary}\label{cor:typical}
Equation~\eqref{eq:typical} holds. For every even $n\ge22$, put
$k=\lfloor n/12\rfloor$; there exists a cubic bent function $f$ on
$\F^n$ such that
\[
 \frac{n}{2}-\daff(f)\ge
 \max\left\{1,\ \left\lceil\frac{k}{2}\right\rceil
 -\left\lceil\sqrt{39k}\right\rceil+1\right\}.
\]
For all sufficiently large even $n$, there is a family spanning at
least $2^{n^3/10368-O(n^2)}$ EA-equivalence classes satisfying this bound.
\end{corollary}
\begin{proof}
Set $r=\lceil\sqrt{39k}\rceil$ and $d=a_k+r$. Whenever $d\le6k$, since
$r^2\ge39k$ and $12k-a_k\le(13k+1)/2$, the exponent
$(12k-d)r-\binom{r}{3}$ is at most $r(1-3r)/6$, so
Theorem~\ref{th:tail} gives a probability decaying exponentially in
$k$. Together with the deterministic lower bound above, this proves
\eqref{eq:typical}. Whenever $a_k+r>6k$, we have
$\lceil k/2\rceil-r+1\le0$, so the maximum equals $1$ and
Theorem~\ref{th:existence} applies. Padding from $12k$ to $n$ by
independent quadratic pairs preserves $n/2-\daff(f)$ by
Lemma~\ref{lem:extend} and keeps distinct functions $H$ distinct.
Dividing $(1-o(1))2^{\binom{k}{3}}=2^{n^3/10368+O(n^2)}$ by the EA
orbit upper bound $2^{n^2+2n+1}$ yields the claimed class count.
\end{proof}

\subsection{Correlation with affine functions below half the dimension}
\label{sec:bias}

Section~\ref{sec:random-gap} rules out flats above dimension
$\frac{11}{24}n+O(\sqrt n)$ on which $F_H$ is affine, but does not by
itself exclude flats on which $F_H$ agrees with an affine function on
almost all points. Here we give an independent Walsh-transform argument
for the same cubic bent functions $F_H$ ($n=12k$) with a uniformly
random homogeneous cubic polynomial $H:\F^k\to\F$, showing that
its maximum correlation with affine functions decays exponentially even
on flats below dimension $n/2$. For a flat $L\subseteq\F^n$ and a
Boolean function $f:\F^n\to\F$, write
\[
 \beta_L(f)=\max_{\ell\text{ affine on }L}
 \left|\mathbb E_{x\in L}\sg{f(x)+\ell(x)}\right|,
\]
so that the maximum fraction of points of $L$ on which $f$ agrees with
an affine function equals $(1+\beta_L(f))/2$. A bent function on
$\F^{2m}$ satisfies $\beta_L(f)\le2^{m-\dim L}$ by \eqref{eq:poisson}
\cite[Lemma~13]{GPT}, which becomes trivial when $\dim L\le m$. Set
$\gamma_0=\log_2(8/5)/8\approx0.08476$, so that
$(6-\gamma_0)/12\approx0.4929$. Throughout this subsection, $k$ denotes
the number of blocks in \eqref{eq:block}, and $H:\F^k\to\F$ is chosen
uniformly at random from the vector space of all homogeneous cubic
Boolean functions (including zero, i.e., independent uniform
coefficients on all $\binom{k}{3}$ degree-three monomials).

\begin{theorem}\label{th:bias}
For every fixed $0<\gamma<\gamma_0$ and all sufficiently large $k$, with
probability at least $1-2^{-\Omega_\gamma(k^3)}$ over the random choice
of $H$,
\[
 \max_{\dim L\ge(6-\gamma_0+\gamma)k}\beta_L(F_H)
 \le 2^{-\lfloor\gamma k/2\rfloor/100}.
\]
In particular, choosing $\gamma=\gamma_0-0.06$ yields threshold
$0.495n$ ($n=12k$) for all sufficiently large $k$.
\end{theorem}

For comparison, degree-three affine extractors without the bentness
constraint are known to exist at dimension $O(\sqrt n)$
\cite[Theorem~17]{CT}. Note that at constant bias, untwisted bias and
the maximum over affine twists differ by at most one dimension, since
a nonconstant affine twist partitions a flat into two subflats of
codimension one.

\subsubsection{Walsh sums on flats}

Recall from Lemma~\ref{lem:seed-bent} that the two slices $g_0,g_1$ of
$g$ are bent with duals $g_0^*,g_1^*:\V\to\F$.
We identify $\F^{11}=\V\times\F$ with its dual $(\F^{11})^*$ via the standard dot
product.

\begin{lemma}\label{lem:seed}
$\deg(g_0^*+g_1^*)=3$ and $\max_{w\in\V}|W_{g_0^*+g_1^*}(w)|=64$. On every
flat $L\subseteq\V$ on which $g_0^*+g_1^*$ is affine,
\begin{equation}\label{eq:peak}
 S_0(L)=\max_{\ell\text{ affine on }L}
 \left|\sum_{u\in L}\sg{g_0^*(u)+\ell(u)}\right|\le20.
\end{equation}
\end{lemma}
\begin{proof}
Note first that $g_0^*+g_1^*$ cannot be affine on any flat of dimension
$j\ge7$, since by \eqref{eq:poisson} that would force
$2^j\le\max_w|W_{g_0^*+g_1^*}(w)|=64$. For $j\le4$, the sum in
\eqref{eq:peak} has at most $16$ terms.

The invariants $\deg(g_0^*+g_1^*)=3$, $\max_w|W_{g_0^*+g_1^*}(w)|=64$, and
the remaining dimensions $j\in\{5,6\}$ are checked by an exhaustive
computation on $\V$. Compute the Walsh transforms of $g_0,g_1$ directly
from \eqref{eq:seed-coordinates}, extract $g_0^*,g_1^*$ from their
signs, obtain the ANF of $g_0^*+g_1^*$ by M\"obius inversion, and compute
its Walsh spectrum. To enumerate all flats $L=z+U\subseteq\V$ of
dimensions $5$ and $6$ on which $g_0^*+g_1^*$ is affine, generate
subspaces $U\le\V$ in reduced row-echelon basis order (increasing pivot
indices) while maintaining the set of surviving origins $z\in\V$: adding
a new basis vector $v$ independent of $U$ preserves exactly those
origins satisfying
\begin{align*}
 &(g_0^*+g_1^*)(z)+(g_0^*+g_1^*)(z+v)\\
 &\quad+(g_0^*+g_1^*)(z+u)+(g_0^*+g_1^*)(z+v+u)=0
 \qquad(u\in U),
\end{align*}
pruning whenever the surviving set is empty. Each qualifying flat $L$
of dimension $j$ is visited $2^j$ times. Evaluating $S_0(L)$ by expressing $g_0^*|_L$ in affine coordinates on
$L$ (using a base point and a basis of its direction) and applying the
Walsh transform, and dividing the resulting flat counts by $2^j$
(since each qualifying $j$-flat is visited $2^j$ times), yields
Table~\ref{tab:seed-hist} (verified by the script in
Appendix~\ref{app:sage}). (Under any slice-preserving
invertible affine change $(x,t)\mapsto(Ax+tb+d,t)$, the dual transforms
simultaneously as $g_0^*(u)\mapsto g_0^*(A^{-\top}u)+u\cdot(A^{-1}d)$
and $(g_0^*+g_1^*)(u)\mapsto(g_0^*+g_1^*)(A^{-\top}u)+(A^{-\top}u)\cdot b$,
preserving all invariants and histogram counts.)
\end{proof}

\begin{table}[ht]
\centering
\caption{Distribution of $S_0(L)$ over all $j$-flats $L\subseteq\V$
on which $g_0^*+g_1^*$ is affine ($j=5,6$).}
\label{tab:seed-hist}
\smallskip
\begin{tabular}{@{}crrrrrr@{}}
\toprule
 & \multicolumn{5}{c}{$S_0(L)$} & \\
\cmidrule(lr){2-6}
 $j=\dim L$ & $8$ & $12$ & $16$ & $20$ & other & total\\
\midrule
 $5$ & $30432$ & $78080$ & $29312$ & $512$ & $0$ & $138336$\\
 $6$ & $16$ & $0$ & $736$ & $0$ & $0$ & $752$\\
\bottomrule
\end{tabular}
\end{table}

Define the graph $S\subseteq(\F^{11})^*$ and the function $\mu:(\F^{11})^*\to\{0,1,-1\}$
by
\[
 S=\{(u,(g_0^*+g_1^*)(u)):u\in\V\},\qquad
 \mu(u,v)=\mathbf1_S(u,v)\sg{g_0^*(u)},
\]
so that $W_g=64\mu$ by \eqref{eq:seed-walsh}. The exponent $9$ in the
next lemma is chosen because $64(7/8)^8>20>64(7/8)^9$.

\begin{lemma}\label{lem:local}
Let $P\subseteq(\F^{11})^*$ be a $j$-flat. If $P\subseteq S$, then
$\bigl|\sum_{z\in P}\mu(z)\sg{\ell(z)}\bigr|\le20$ for every affine
function $\ell$ on $P$. Otherwise,
\begin{equation}\label{eq:hits}
 |P\cap S|^9\le20\,|P|^8.
\end{equation}
\end{lemma}
\begin{proof}
If $P\subseteq S$, projection onto $\V$ is an affine isomorphism onto a
flat $L$ on which $g_0^*+g_1^*$ is affine, and \eqref{eq:peak} applies.
Otherwise, in affine coordinates on $P$, the function $v+(g_0^*+g_1^*)(u)$
restricts to a nonzero polynomial of degree at most three, which has
relative weight at least $2^{-\min(3,j)}\ge1/8$ (the minimum distance
of $\operatorname{RM}(\min(3,j),j)$). Thus
$|P\cap S|\le7\cdot2^j/8$.

For a second bound, if $\operatorname{dir}P$ contains the $v$-axis,
then $|P\cap S|=2^{j-1}$. Otherwise $P$ is the graph of an affine
function over a $j$-flat in $\V$; by \eqref{eq:poisson}, any twisted
character sum of $\sg{g_0^*+g_1^*}$ on this flat has magnitude at most
$\max_w|W_{g_0^*+g_1^*}(w)|=64$. Thus $|P\cap S|\le2^{j-1}+32$ in
either case. For $0\le j\le6$, we have
$2^j(7/8)^9\le64(7/8)^9<20$. For $7\le j\le11$, the ratio
$2^{-8j}(2^{j-1}+32)^9=2^j(\frac12+2^{5-j})^9$ is maximized at $j=7$,
where $128(3/4)^9<10<20$. This proves \eqref{eq:hits}.
\end{proof}

\begin{lemma}\label{lem:tensor}
For every integer $k\ge0$, every flat $L\subseteq((\F^{11})^*)^k$, and every
affine function $\ell$ on $L$,
\[
 \left|\sum_{z\in L}\sg{\ell(z)}\prod_{i=1}^k\mu(z_i)\right|^9
 \le20^k|L|^8.
\]
\end{lemma}
\begin{proof}
Induct on $k$; for $k=0$ the empty product gives $1=1$. Assume $k\ge1$
and let $P_i\subseteq(\F^{11})^*$ be the projection of $L$ onto coordinate block
$i$. If some $P_i$ is not contained in $S$, slice $L$ over
$z_i\in P_i$. At most $|P_i\cap S|$ slices contribute, each a flat of
size $|L|/|P_i|$ in the remaining blocks. By the triangle inequality,
the induction hypothesis, and \eqref{eq:hits}, the ninth power is at
most
\[
 |P_i\cap S|^9\cdot20^{k-1}(|L|/|P_i|)^8\le20^k|L|^8.
\]
Otherwise $P_i\subseteq S$ for every $i$. Work inside
$B=\prod_{i=1}^k P_i$, pick an origin $z_0\in L$, and extend $\ell$ to
an affine function $\tilde\ell$ on $B$. Letting
$U=\operatorname{dir}L\le\operatorname{dir}B$ and writing the
indicator of $L=z_0+U$ in $B$ as
$|U^\perp|^{-1}\sum_{w\in U^\perp}\sg{w(z-z_0)}$ (where
$U^\perp\le(\operatorname{dir}B)^*$), each resulting character sum
over $B$ factors across the $k$ blocks, and each factor has magnitude
at most $20$ by Lemma~\ref{lem:local}. Hence the sum over $L$ has
magnitude bounded both by $20^k$ and by $|L|$; combining the first
bound once with the second eight times yields the inequality.
\end{proof}

\subsubsection{Proof of Theorem~\ref{th:bias}}

For a flat $L=y+U\subseteq(\F^{11})^k$ of dimension $d'$ and any
$\lambda\in((\F^{11})^k)^*$ (extending an arbitrary affine function on $L$),
character orthogonality \eqref{eq:poisson} and \eqref{eq:seed-walsh}
give
\begin{align*}
 \left|\mathbb E_{x\in L}\sg{G_k(x)+\lambda(x)}\right|
 &=2^{-d'}\cdot\frac{1}{|U^\perp|}
  \left|\sum_{v\in\lambda+U^\perp}\sg{v(y)}64^k\prod_{i=1}^k\mu(v_i)\right|\\
 &=2^{-5k}\left|\sum_{v\in\lambda+U^\perp}\sg{v(y)}\prod_{i=1}^k\mu(v_i)\right|.
\end{align*}
Since $|\lambda+U^\perp|=2^{11k-d'}$ and $20/32=5/8$,
Lemma~\ref{lem:tensor} implies
\begin{equation}\label{eq:fixed-bias}
 \beta_L(G_k)^9\le2^{-45k}20^k2^{8(11k-d')}
 =\left(\frac58\right)^k2^{8(6k-d')}
 =2^{8((6-\gamma_0)k-d')}.
\end{equation}

We next prove a tail bound for a uniformly random homogeneous cubic
polynomial $C:\F^r\to\F$ that holds uniformly over all polynomials $Q$
of degree at most two, using the derivative-squaring and quadratic-rank
method of \cite{HS} (compare also \cite[Lemma~18]{CT} for a bias tail
bound on a uniformly random degree-$d$ polynomial).

\begin{lemma}\label{lem:cubic-tail}
Let $r\ge4$ be an integer, and put $a=\lfloor r/2\rfloor$,
$R=\lfloor r/25+2\rfloor$, and
\[
 e(r)=\binom{r}{3}-ra-2rRa-\binom{r-a}{3}
 =\frac{127}{1200}r^3+O(r^2).
\]
For a uniformly random homogeneous cubic Boolean function $C:\F^r\to\F$
(including zero),
\[
 \Pr_C\Bigl\{\max_{\deg Q\le2}
 \bigl|\mathbb E_{x\in\F^r}\sg{C(x)+Q(x)}\bigr|\ge2^{-r/100}\Bigr\}
 \le2^{-e(r)}.
\]
\end{lemma}
\begin{proof}
For any Boolean function $Q:\F^r\to\F$ of degree at most two, set
$P=C+Q:\F^r\to\F$. Note that the polar of $D_uP$ equals the contraction
$T_{C,u}=T_C(u,\cdot,\cdot)$ of the alternating trilinear
third-difference form $T_C:(\F^r)^3\to\F$ (independent of $Q$).
Squaring the bias once gives
\[
 \bigl|\mathbb E_x\sg{P(x)}\bigr|^2
 =\mathbb E_u\mathbb E_x\sg{D_uP(x)}.
\]
Squaring the inner quadratic expectation and averaging over differences
$h\in\F^r$ yields
\[
 \bigl|\mathbb E_x\sg{D_uP(x)}\bigr|^2
 =\mathbb E_h\mathbb E_x\sg{D_hD_uP(x)}
 =\frac{1}{2^r}\sum_{h\in\rad(T_{C,u})}\sg{D_uP(h)+D_uP(0)}
 \le2^{-\rk(T_{C,u})},
\]
because $\mathbb E_x\sg{D_hD_uP(x)}$ vanishes unless $h\in\rad(T_{C,u})$
(of size $2^{r-\rk(T_{C,u})}$). Thus
\[
 \bigl|\mathbb E_x\sg{P(x)}\bigr|^2
 \le\mathbb E_u\,2^{-\rk(T_{C,u})/2}.
\]
Whenever $\rk(T_{C,u})>R$, we have $\rk(T_{C,u})/2>r/50+1$, so
$2^{-\rk(T_{C,u})/2}<2^{-r/50-1}$. Hence if the bad event occurs, at
least $2^{r-r/50-1}>2^{a-1}$ directions $u\in\F^r$ satisfy
$\rk(T_{C,u})\le R$. These directions therefore contain $a$ linearly
independent vectors $u_1,\dots,u_a$.

Count the number of homogeneous cubic polynomials $C$ admitting such a
tuple. Choose the ordered independent tuple $(u_1,\dots,u_a)$ in at
most $2^{ra}$ ways, and extend it to a basis $(u_1,\dots,u_r)$ of
$\F^r$ by a fixed deterministic rule. For each $i=1,\dots,a$, the
matrix of $T_{C,u_i}$ in this basis has rank at most $R$ and hence at
most $2^{2rR}$ possibilities (by rank factorization into an $r\times R$
and an $R\times r$ matrix). These $a$ matrices determine every entry
$T_C(u_i,u_j,u_\ell)$ with $\min\{i,j,\ell\}\le a$. Only the
$\binom{r-a}{3}$ entries with $i,j,\ell>a$ remain to specify $T_C$
completely, and transforming back to the standard basis recovers every
ANF coefficient of $C$ uniquely via $T_C(e_i,e_j,e_\ell)$. Dividing by
$2^{\binom{r}{3}}$ proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bias}]
Put $d=\lceil(6-\gamma_0+\gamma)k\rceil$ and $r=\lfloor\gamma k/2\rfloor$.
Recall that for any partition of a flat $L$ into parallel subflats
$L=\bigsqcup_j L_j$, the triangle inequality gives
$\beta_L(f)\le\max_j\beta_{L_j}(f)$. Thus it suffices to bound
$\beta_L(F_H)$ for every $d$-flat $L\subseteq\F^{12k}$.

Let $\pi_s:\F^{12k}\to\F^k$ denote the coordinate projection onto $s$,
and let $q=\dim\pi_s(\operatorname{dir}L)$ be the projection rank of
$L$ onto $\F^k$. If $q<r$, then partitioning $L$ into its fibers over
$s$ yields parallel flats of dimension $d'=d-q\ge d-r+1$, on each of
which $F_H$ agrees with $G_k$ up to an affine term (from $s_it_i+H(s)$
in \eqref{eq:block}). By \eqref{eq:fixed-bias}, every fiber has bias at
most
\[
 2^{-8(d-r+1-(6-\gamma_0)k)/9}
 \le2^{-8(\gamma k/2)/9}
 \le2^{-r/100}.
\]

If $q\ge r$, pick an $r$-dimensional linear subspace
$U\le\operatorname{dir}L$ on which $\pi_s$ is injective, and
partition $L$ into cosets $x_0+U$. Since the linear map
$A=\pi_s|_U:U\to\F^k$ has rank $r$, it admits a left inverse
$J:\F^k\to U$ ($J\circ A=I_U$). For any homogeneous cubic $C:U\to\F$,
the homogeneous cubic part of $C\circ J$ pulls back along $A$ to $C$
(since $(C\circ J)(Au)=C(u)$ and degree reduction $x_i^2=x_i$ only
creates terms of degree at most two). Therefore the linear map taking
$H$ to the homogeneous cubic part of $H\circ A$ is surjective, so this
cubic part is uniformly random among all homogeneous cubic polynomials
on $U\cong\F^r$. The homogeneous cubic part of $G_k|_U$ adds a deterministic shift
depending only on $U$ (independent of $H$ and $x_0$) to the uniformly
random homogeneous cubic polynomial on $U$ induced by $H\circ A$. Thus
the homogeneous cubic part of $F_H|_{x_0+U}$ remains uniformly
distributed among all homogeneous cubic polynomials on $U$, with a
distribution that does not depend on the coset $x_0+U$. All remaining
terms from $G_k$, $\sum_{i=1}^k s_it_i$, the cross-terms produced by
translating by $x_0$, and any added affine function on $U$ have degree
at most two.

Hence, by Lemma~\ref{lem:cubic-tail}, for each fixed $r$-dimensional
linear subspace $U\le\F^{12k}$ with $\rk(\pi_s|_U)=r$, the probability
that some coset $x_0+U$ has $\beta_{x_0+U}(F_H)\ge2^{-r/100}$ is at
most $2^{-e(r)}$. There are at most $2^{12kr}$ choices for $U$
(specifying a basis of $U$). Taking a union bound gives failure
probability at most
\[
 2^{12kr-e(r)}
 =2^{-\frac{127}{9600}\gamma^3k^3+O_\gamma(k^2)},
\]
completing the proof.
\end{proof}

\subsection{Lower bounds on the number of EA-equivalence classes}
\label{sec:lifting}

We next use a generalized Maiorana--McFarland secondary construction
(see \cite{CarBook}) to introduce $\frac{n^3}{24}+O(n^2)$ free cubic
coefficients while preserving $n/2-\daff(f)$ exactly.

\begin{lemma}\label{lem:perm}
Let $\{f_z:\F^{n_0}\to\F:z\in\F^p\}$ be a family of Boolean functions,
let $\pi:\F^p\to\F^p$ be a bijection, and let $\phi:\F^p\to\F$ be a
Boolean function. Define $B:\F^{n_0}\times\F^p\times\F^p\to\F$ by
\[
 B(x,y,z)=f_z(x)+y\cdot\pi(z)+\phi(z).
\]
Then $\daff(B)=p+\max_{z\in\F^p}\daff(f_z)$. If $n_0$ is even, $B$ is
bent if and only if every $f_z$ is bent.
\end{lemma}
\begin{proof}
Summing over $y\in\F^p$ in the Walsh transform fixes a single $z$ and
multiplies the Walsh magnitude of $f_z$ by $2^p$. Fixing a maximizing
$z$ and letting $y$ vary gives $\daff(B)\ge p+\max_z\daff(f_z)$.
Conversely, let $B$ be affine on a $d$-flat whose projection onto $z$
has dimension $q$. Let $D\le\F^p$ be the subspace of directions in the
flat varying $y$ alone. For each $u\in D$, the derivative of $B$
along $(0,u,0)$ equals the component function $z\mapsto u\cdot\pi(z)$,
which must be constant on the $z$-projection. Hence the image of that
projection under $\pi$ lies in a single coset of $D^\perp$. Since $\pi$
is bijective, this image has size $2^q$, forcing $\dim D\le p-q$.
Fixing an occurring $z$ yields a fiber of dimension $d-q$ whose
projection onto $x$ has dimension at least $d-q-\dim D\ge d-p$ (on
which $y\cdot\pi(z)+\phi(z)$ is affine in $y$). Taking an affine
section over that projection leaves an affine restriction of $f_z$ of
dimension at least $d-p$.
\end{proof}

For comparison, the total number of cubic Boolean functions on $\F^n$
is $2^{n^3/6+O(n^2)}$.

\begin{theorem}\label{th:large-count}
For every fixed $c>0$ and all sufficiently large even $n$, there exists
a family of cubic bent functions on $\F^n$ satisfying
$\daff(f)\le n/2-c\sqrt n$ that spans at least $2^{n^3/24-O_c(n^2)}$
EA-equivalence classes. Moreover, for all sufficiently large even
$n=2m$, there is an explicit family of cubic bent functions on $\F^n$
satisfying
\[
 \daff(f)=m-1,\qquad \ind(f)=m-3,\qquad \rad(T_f)=\{0\}
\]
that spans at least $2^{n^3/24-O(n^2)}$ EA-equivalence classes.
\end{theorem}
\begin{proof}
\emph{Part 1: gap $\Omega(\sqrt n)$.}
Start from a cubic bent function $f:\F^{n_0}\to\F$ and write
$n=n_0+2p$. In Lemma~\ref{lem:perm}, define $f_z:\F^{n_0}\to\F$ and
$\pi=(\pi_1,\dots,\pi_p):\F^p\to\F^p$ by
\[
 f_z(x)=f(x)+x\cdot L(z),\qquad
 \pi_i(z)=z_i+Q_i(z_1,\dots,z_{i-1})\quad(1\le i\le p),
\]
where all $n_0$ components of $L:\F^p\to\F^{n_0}$ and all
$Q_i:\F^{i-1}\to\F$ are chosen arbitrarily (and independently of each
other) from the vector space of homogeneous degree-$2$ Boolean forms
(including zero, so $Q_1=Q_2=0$), and $\phi:\F^p\to\F$ is chosen freely
from the vector space of homogeneous degree-$3$ Boolean forms
(including zero). Forward substitution shows that $\pi$ is bijective, so every
choice yields a cubic bent function with
$n/2-\daff(B)=n_0/2-\daff(f)$. The monomials involving $x$, those
involving $y$, and those in $z$ alone recover all
\[
 n_0\binom{p}{2}+\sum_{i=1}^p\binom{i-1}{2}+\binom{p}{3}
 =n_0\binom{p}{2}+2\binom{p}{3}
\]
coefficient bits distinctly. Substituting $p=(n-n_0)/2$ yields
\[
 n_0\binom{p}{2}+2\binom{p}{3}
 =\frac{n^3}{24}-\frac{nn_0^2}{8}+\frac{n_0^3}{12}+O(n^2).
\]
Choosing $n_0=12\lceil(2c+2)\sqrt n\rceil$ (so $n_0=O_c(\sqrt n)$) and
taking $f$ from Corollary~\ref{cor:typical} gives
$n_0/2-\daff(f)\ge n_0/24-O(\sqrt{n_0})\ge c\sqrt n$ for large $n$, and
the number of free coefficient bits is $n^3/24-O_c(n^2)$. Dividing the
number of distinct functions by the EA orbit bound $2^{n^2+2n+1}$
yields at least $2^{n^3/24-O_c(n^2)}$ EA-equivalence classes.

\emph{Part 2: extremal parameters.}
Set $n_0=22$ and $f_z=N_{22}$ for every $z\in\F^p$ ($p=m-11\ge8$).
Since every integer $p\ge8$ can be written as a sum of threes and fives
($8=3+5$, $9=3+3+3$, $10=5+5$, and add $3$ thereafter), partition the
$p$ coordinates of $z$ into blocks $z^{(i)}$ of lengths
$d_i\in\{3,5\}$. Identify each block with $\mathbb F_{2^{d_i}}$ via a fixed binary
basis, let $p_i=\sum_{j<i}d_j$, and define the $i$th block of
$\pi:\F^p\to\F^p$ as a map $\pi^{(i)}:\F^p\to\mathbb F_{2^{d_i}}$ by
\[
 \pi^{(i)}(z)=\bigl(z^{(i)}\bigr)^3+Q^{(i)}\bigl(z^{(1)},\dots,z^{(i-1)}\bigr),
\]
where each of the $d_i$ binary coordinates of
$Q^{(i)}:\F^{p_i}\to\F^{d_i}$ (identified with $\mathbb F_{2^{d_i}}$)
is an arbitrary homogeneous quadratic Boolean function in the preceding
$p_i$ variables, and $\phi:\F^p\to\F$ is an arbitrary homogeneous
cubic Boolean function on $\F^p$. Because
each $d_i$ is odd, the Gold cubing map $x\mapsto x^3$ is a quadratic
permutation of $\mathbb F_{2^{d_i}}$, so $\pi$ is a quadratic
permutation of $\F^p$ by forward substitution.

The polar of cubing is $u^2v+uv^2$. For $u\ne0$, its kernel in $v$ is
$\{0,u\}$, so it takes nonzero values; scaling both arguments by
$\gamma\in\mathbb F_{2^{d_i}}^*$ multiplies a nonzero value by
$\gamma^3$, which ranges over all of $\mathbb F_{2^{d_i}}^*$. Hence
no nonzero binary component of cubing is affine. Looking at the last
nonzero block of an output mask shows that no nonzero component of
$\pi$ is affine, and looking at the first varying block of a nonzero
input direction shows that no nontrivial derivative of $\pi$ is
constant.

For any direction $(x',y',z')$ with $z'\ne0$,
the derivative $D_{(x',y',z')}B$ contains the term
$y\cdot D_{z'}\pi(z)$, which is the unique term involving $y$ and
is nonconstant of degree two. For a direction with $z'=0$, the
derivative is the sum of $D_{x'}N_{22}(x)$ and a component of
$\pi$ on disjoint variables, which has degree two unless both vanish.
Thus $\rad(T_B)=\{0\}$. Lemma~\ref{lem:perm} gives $\daff(B)=10+p=m-1$.
An $8$-dimensional $\mathcal M$-subspace of $N_{22}$ together with all
$y$-directions gives $\ind(B)\ge8+p=m-3$, and Theorem~\ref{th:threshold}
gives equality.

The free coefficient bits are uniquely recovered from the terms
involving $y$ and the pure $z$-terms. Because $d_i\le5$, at most
$O(p^2)$ triples of coordinates of $z$ have at least two entries in the
same block, so $\sum_i d_i\binom{p_i}{2}=\binom{p}{3}+O(p^2)$. The
total number of free coefficient bits is therefore
\[
 \binom{p}{3}+\sum_i d_i\binom{p_i}{2}
 =2\binom{p}{3}+O(p^2)=\frac{n^3}{24}+O(n^2).
\]
Dividing the resulting number of distinct functions by the EA orbit
bound $2^{n^2+2n+1}$ completes the proof.
\end{proof}

\section{Applications}
\label{sec:applications}

This section presents two consequences of our non-weakly normal cubic
bent functions: generalized Hamming weights of binary linear codes
(Section~\ref{sec:code}) and cubic vectorial bent functions
(Section~\ref{sec:vector}).

\subsection{Binary linear codes}
\label{sec:code}

Write $n=2m$ ($m\ge2$). For a Boolean function $f:\F^n\to\F$, the
binary linear code
\[
 \mathcal C_f=\operatorname{RM}(1,n)+\langle f\rangle
\]
is spanned by the truth tables of all affine functions and $f$. For
every bent function $f$ in $n\ge4$ variables, $\mathcal C_f$ has
parameters $[2^n,n+2,2^{n-1}-2^{m-1}]$ and the common ordinary weight
enumerator
\[
 1+(2^{n+1}-2)X^{2^{n-1}}
 +2^n\bigl(X^{2^{n-1}-2^{m-1}}+X^{2^{n-1}+2^{m-1}}\bigr)+X^{2^n},
\]
independent of $f$ \cite{DMT}. We show that weak normality is detected
precisely by the generalized Hamming weights of $\mathcal C_f$. For
quadratic functions $Q$, the complete generalized Hamming weight
hierarchy of $\operatorname{RM}(1,n)+\langle Q\rangle$ was recently
determined in \cite{CLWZ}. Since every quadratic bent function is
normal, that case yields only the hierarchy of weakly normal bent
functions below. (By
contrast, \cite{LCQ} studies generalized Hamming weights of linear
codes obtained from defining sets associated with cryptographic
functions.) Recall that the $j$th generalized Hamming weight
$d_j(\mathcal C)$ is the minimum size of the union of the supports of
all codewords in a $j$-dimensional subcode of $\mathcal C$ \cite{Wei}.

For a $d$-flat $L\subseteq\F^n$, let $\alpha_f(L)$ be the largest
number of points of $L$ on which $f$ agrees with an affine function,
and put $\alpha_d(f)=\max_{\dim L=d}\alpha_f(L)$. For any nonaffine
Boolean function $f:\F^n\to\F$ and $1\le j\le n+1$,
\begin{equation}\label{eq:ghw}
 d_j(\mathcal C_f)=2^n-\alpha_{n-j+1}(f),
\end{equation}
and $d_{n+2}(\mathcal C_f)=2^n$. Indeed, a $j$-dimensional subcode not
contained in $\operatorname{RM}(1,n)$ has a basis consisting of $j-1$
linearly independent affine functions and one word $f+\ell$ with $\ell$
affine. If the common zero set of those $j-1$ affine functions is
nonempty, translating a common zero to $0$ shows their linear parts are
independent, so the common zero set is an $(n-j+1)$-flat $L$ (every
$(n-j+1)$-flat arises this way), and $\ell$ may prescribe any affine function on $L$. Minimizing over
$\ell$ gives support union size $2^n-\alpha_f(L)$ (or $2^n$ if the
common zero set is empty). For $j\le n$, a $j$-dimensional
subcode contained in $\operatorname{RM}(1,n)$ has at most $2^{n-j}$
common zeros (hence support union at least $2^n-2^{n-j}$), while
$\alpha_{n-j+1}(f)\ge2^{n-j}$ because on any $(n-j+1)$-flat $f$ agrees
with either $0$ or $1$ on at least half the points. For $j=n+1$, the
only subcode contained in $\operatorname{RM}(1,n)$ is
$\operatorname{RM}(1,n)$ itself, which has no common zero and support
union $2^n$. In particular, for any bent function $f$ on $\F^{2m}$, we
have $d_{m+1}(\mathcal C_f)=2^n-2^m$ if and only if $f$ is weakly
normal.

\begin{theorem}\label{th:weights}
Let $m\ge6$ and $n=2m$. Suppose $f:\F^n\to\F$ is a non-weakly normal
cubic bent function for which there exist an injective affine map
$\iota:\F^{11}\times\F^{m-6}\to\F^n$ and an affine function
$\ell:\F^{11}\times\F^{m-6}\to\F$ such that
$f(\iota(z,u))=g(z)+\ell(z,u)$ for all $(z,u)\in\F^{11}\times\F^{m-6}$,
where $g:\F^{11}\to\F$ is the function in \eqref{eq:seed-coordinates}. Then the
complete generalized Hamming weight hierarchy of $\mathcal C_f$ is
\begin{equation}\label{eq:ghw-hierarchy}
 d_j(\mathcal C_f)=\begin{cases}
 2^n-2^{n-j}-2^{m-1}, &1\le j\le m,\\
 2^n-7\cdot2^{m-3}, &j=m+1,\\
 2^n-2^{n-j+1}, &m+2\le j\le n+1,\\
 2^n,&j=n+2.
 \end{cases}
\end{equation}
In particular, \eqref{eq:ghw-hierarchy} holds for $N_{22}$, $N_{24}$,
$N_{22+2p}$ ($p\ge2$), $N_{32,g}$, the five-block family $B_r$ ($r\ge0$),
and every companion-matrix example of Theorem~\ref{th:many}. For any
weakly normal bent function on $\F^{2m}$, only the entry $j=m+1$
changes, becoming $2^n-2^m$.
\end{theorem}
\begin{proof}
We first establish the upper bounds on $\alpha_d(f)$ (lower bounds on
$d_j(\mathcal C_f)$). For $d\le m-1$, we have $\alpha_d(f)\le2^d$.
On an $m$-flat $L$, since $f$ is non-weakly normal and cubic, for any
affine $\ell$ the difference $f|_L+\ell$ is a nonzero polynomial of
degree $r\in\{0,1,2,3\}$ in affine coordinates on $L$. Fixing all
$m-r$ coordinates outside a monomial of degree $r$ partitions $L$ into
$2^{m-r}$ disjoint $r$-cubes, on each of which the restricted
polynomial has odd Hamming weight (as the coefficient of the product of
all $r$ variables is $1$); hence $f|_L+\ell$ has relative weight at
least $2^{-r}\ge1/8$, giving $\alpha_f(L)\le7\cdot2^{m-3}$. (Note that
this bound holds for every nonzero Boolean polynomial of degree at most
three on any $d$-flat with $d\ge3$.)

For $d\ge m+1$, \eqref{eq:poisson} yields
$\alpha_d(f)\le2^{d-1}+2^{m-1}$. To attain this bound for every
$d\ge m+1$, it suffices to attain it at $d=m+1$. Indeed, suppose
$\alpha_f(y_0+U)=2^m+2^{m-1}$ for an $(m+1)$-flat $y_0+U$, achieved by
an affine function whose linear part extends to $\lambda\in(\F^n)^*$.
In \eqref{eq:poisson}, the signed average of $\sg{v(y_0)}W_f(\lambda+v)$
over $v\in U^\perp$ ($|U^\perp|=2^{m-1}$) achieves magnitude $2^m$;
since $|W_f(\lambda+v)|=2^m$ for all $v$, every term in the sum
must share the same sign. For any $d\ge m+1$, choose a $d$-dimensional
subspace $V\ge U$; then $V^\perp\subseteq U^\perp$, so the signed average over $V^\perp$ keeps the same common sign and
magnitude $2^m$, giving
$\alpha_f(y_0+V)=2^{d-1}+2^{m-1}$. For any weakly normal bent function,
starting from an $m$-flat on which $f$ is affine attains
$\alpha_d(f)=2^d$ for all $d\le m$ and $\alpha_d(f)=2^{d-1}+2^{m-1}$
for all $d\ge m+1$ by the same subspace argument.

It remains to exhibit two witnesses for the block $g$ in the
coordinates $(a,b,c,t)\in\F^4\oplus\F^4\oplus\F^2\oplus\F$ of
\eqref{eq:seed-coordinates}. First, define $b:\F^2\to\F^4$ and
$c:\F\to\F^2$ by $b(u,t)=(0,u+t,u,0)^\top$ and $c(u)=(0,u)^\top$, and
consider the $6$-flat
\[
 L_6=\bigl\{\bigl(a,\,b(u,t),\,c(u),\,t\bigr):a\in\F^4,\ u,t\in\F\bigr\}
 \subseteq\F^{11}.
\]
Direct substitution into \eqref{eq:seed-coordinates} gives
\begin{align*}
 M(c(u))b(u,t)+Lc(u)+t\ell&=(0,0,ut,0)^\top,\\
 Q(b(u,t))+c_1(u)b_1(u,t)b_4(u,t)+tJ(b(u,t))&=u(u+t)+tu(u+t)=u+ut,\\
 (c_1+c_2+tc_2)(b_1+b_2)+t(b_1+b_4)+c_1c_2+tc_1&=u(1+t)(u+t)=u+ut,
\end{align*}
using $u^2=u$ and $t^2=t$ in $\F$. The terms independent of $a$ cancel
identically, so $g|_{L_6}=a_3ut$, which takes value $1$ on exactly $8$
of the $64$ points of $L_6$, giving $\alpha_6(g)\ge56=7\cdot2^3$. (Note
also that setting $a_3=0$ restricts $L_6$ to a $5$-flat on which $g$
vanishes, giving $\alpha_d(f)=2^d$ for all $d\le m-1$.)

Second, consider the $7$-dimensional linear subspace
$L_7=A_0\times\operatorname{span}\{q_1,q_2,q_3\}\le\F^{11}$, where
$q_1,q_2,q_3\in\F^4\times\F^2\times\F$ are given in $(b,c,t)$
coordinates (ordered left to right) by
\[
 q_1=(0110,\,01,\,0),\qquad q_2=(0100,\,00,\,1),\qquad q_3=(0000,\,11,\,1).
\]
For each point $(b,c,t)\in\operatorname{span}\{q_1,q_2,q_3\}$, summing
$\sg{g(a,b,c,t)}$ over $a\in\F^4$ vanishes whenever
$v=M(c)b+Lc+t\ell\ne0$ and equals $16\sg{g(0,b,c,t)}$ when $v=0$.
Direct evaluation gives:
\[
\begin{array}{c|ccc|c|c}
 \text{point} & b & c & t & M(c)b+Lc+t\ell & g(0,b,c,t)\\ \hline
 0 & 0000 & 00 & 0 & 0000 & 0\\
 q_1 & 0110 & 01 & 0 & 0000 & 0\\
 q_2 & 0100 & 00 & 1 & 0000 & 0\\
 q_3 & 0000 & 11 & 1 & 0000 & 0\\
 q_1+q_2 & 0010 & 01 & 1 & 0010 & 0\\
 q_1+q_3 & 0110 & 10 & 1 & 1100 & 0\\
 q_2+q_3 & 0100 & 11 & 0 & 1010 & 1\\
 q_1+q_2+q_3 & 0010 & 10 & 0 & 0100 & 0
\end{array}
\]
Hence $\sum_{z\in L_7}\sg{g(z)}=4\cdot16=64$, so $g|_{L_7}$ agrees with
the zero function on $(128+64)/2=96=2^6+2^5$ points. Taking the direct
product of $L_6$ and $L_7$ with the $m-6$ free coordinates (absorbing
any affine summand into the approximating affine function) yields
$\alpha_m(f)\ge2^{m-6}\cdot56=7\cdot2^{m-3}$ and
$\alpha_{m+1}(f)\ge2^{m-6}\cdot96=2^m+2^{m-1}$. Equation~\eqref{eq:ghw}
completes the proof.

Finally, each listed construction restricts to $g$ plus $m-6$ free
coordinates: for $N_{22}$, restrict $h$ to the constant $5$-flat
$\{b=0,c_2=0,t=0\}$; for $N_{24}$, additionally set $u=0$ (leaving $v$
free); for $N_{22+2p}$ and Theorem~\ref{th:many}, set $u=0$ and fix one
variable in each inactive pair $\alpha_i\beta_i$ to zero; for
$N_{32,g}$, take $x=y$ and $u=\lambda(w)$ (canceling the first two copies
of $g$ and leaving $w$ and $10$ coordinates of $x$ free, since
$m-6=10$); for $B_r$, identify blocks $1,2$ and blocks $3,4$, set
$s_1=s_2$, $s_3=s_4$, $s_5=0$, and set $u_1=\dots=u_r=0$ (with
$H_0(a,a,b,b,0)=b$ absorbed into the affine summand, leaving block $5$
and $2\cdot11+2+2r=m-6$ free coordinates).
\end{proof}

As an illustration, in dimension $32$, the seventeenth generalized
Hamming weight increases from $2^{32}-65536$ (for a weakly normal bent
function) to $2^{32}-57344$ while the minimum distance stays
$2^{31}-2^{15}$. Puncturing $\mathcal C_f$ to any $m$-flat yields a
linear code of dimension $m+2$ and minimum distance at least $2^{m-3}$
(attained on some $m$-flat), whereas puncturing a weakly normal bent
code to an $m$-flat witnessing weak normality drops the dimension to
$m+1$.

\begin{corollary}\label{cor:code-many}
For every sufficiently large even $n=2m$, there are at least
$2^{n^3/24-O(n^2)}$ pairwise permutation-inequivalent binary linear
codes of parameters $[2^n,n+2,2^{n-1}-2^{m-1}]$ sharing the same
ordinary weight enumerator and the complete generalized Hamming weight
hierarchy \eqref{eq:ghw-hierarchy}. Each is of the form $\mathcal C_f$
for a cubic bent function $f$ satisfying $\daff(f)=m-1$,
$\ind(f)=m-3$, and $\rad(T_f)=\{0\}$.
\end{corollary}
\begin{proof}
Take the explicit family from Part~2 of Theorem~\ref{th:large-count}
(where $n_0=22$, $f_z=N_{22}$, $\pi(0)=0$, and $\phi(0)=0$). Setting
$z=0$ and restricting $h$ inside $N_{22}$ to $\{b=0,c_2=0,t=0\}$ leaves
$g$ together with $5+p=m-6$ free coordinates (from $h$ and $y$), so
Theorem~\ref{th:weights} applies to every function in the family.

Because $f$ is bent, every codeword of $\mathcal C_f$ outside
$\operatorname{RM}(1,n)$ has weight $2^{n-1}\pm2^{m-1}$, so the
codewords of weights $0,2^{n-1},2^n$ form precisely
$\operatorname{RM}(1,n)$ (compare \cite[Remark~I.2 and Definition~II.1]{PPdesign}). Any
coordinate permutation sending $\mathcal C_f$ to $\mathcal C_{f'}$
therefore preserves $\operatorname{RM}(1,n)$. Pulling back the
coordinate functions shows that the induced bijection on $\F^n$ is
affine and sends $f$ to $f'$ plus an affine function. Hence permutation
equivalence of $\mathcal C_f$ and $\mathcal C_{f'}$ implies
EA-equivalence of $f$ and $f'$, and Theorem~\ref{th:large-count}
yields the count.
\end{proof}

\begin{corollary}\label{cor:code-random}
Let $\gamma_0=\log_2(8/5)/8$. For every fixed $0<\gamma<\gamma_0$ and
all sufficiently large $k$, set $n=12k$ and $m=6k$, let
$H:\F^k\to\F$ be a uniformly random homogeneous cubic Boolean function,
and let $F_H:\F^n\to\F$ be the cubic bent function in \eqref{eq:block}.
With probability at least $1-2^{-\Omega_\gamma(k^3)}$, every integer
$j$ with
$m+1\le j\le m+1+\lfloor(\gamma_0-\gamma)k\rfloor$ satisfies
\begin{equation}\label{eq:ghw-random}
 2^n-2^{n-j}\bigl(1+2^{-\lfloor\gamma k/2\rfloor/100}\bigr)
 \le d_j(\mathcal C_{F_H})
 \le 2^n-2^{n-j}.
\end{equation}
In particular, for $\gamma=\gamma_0-0.084$ there is an absolute constant
$c>0$ such that
$2^n-2^{n-j}(1+2^{-cn})\le d_j(\mathcal C_{F_H})\le 2^n-2^{n-j}$
simultaneously for all $m+1\le j\le m+1+\lfloor0.007n\rfloor$. By
contrast, every weakly normal bent function $f:\F^n\to\F$ satisfies
$d_j(\mathcal C_f)=2^n-2^{n-j+1}$ throughout this range, whereas every
binary linear $[2^n,n+2]$ code $\mathcal C$ satisfies
$d_j(\mathcal C)\le2^n-2^{n-j}$ for all $1\le j\le n$.
\end{corollary}
\begin{proof}
For any $d$-flat $L\subseteq\F^n$, we have
$\alpha_f(L)=2^{d-1}(1+\beta_L(f))$, so \eqref{eq:ghw} gives
\[
 d_j(\mathcal C_f)
 =2^n-2^{n-j}\Bigl(1+\max_{\dim L=n-j+1}\beta_L(f)\Bigr)
\]
for every $1\le j\le n+1$. When
$m+1\le j\le m+1+\lfloor(\gamma_0-\gamma)k\rfloor$, the dimension
$d=n-j+1$ satisfies $(6-\gamma_0+\gamma)k\le d\le m$. On the event of
Theorem~\ref{th:bias},
$\max_{\dim L=d}\beta_L(F_H)\le2^{-\lfloor\gamma k/2\rfloor/100}$,
which gives the lower bound in \eqref{eq:ghw-random}. Since
$\gamma_0>0.084$, setting $\gamma=\gamma_0-0.084$ gives
$(\gamma_0-\gamma)k=0.084k=0.007n$. For any weakly normal bent function
$f:\F^n\to\F$, restricting an $m$-flat on which $f$ is affine to any
$d$-dimensional subflat ($d\le m$) gives $\alpha_d(f)=2^d$, so
$d_j(\mathcal C_f)=2^n-2^{n-j+1}$ for all $m+1\le j\le n+1$.

Finally, let $\mathcal C\subseteq\F^{2^n}$ be any binary linear code of
dimension $n+2$, and fix $1\le j\le n$. Choose a $j$-dimensional subcode
$D\le\mathcal C$ uniformly at random. For each coordinate
$i\in\{1,\dots,2^n\}$, either every codeword of $\mathcal C$ vanishes at
coordinate $i$, or the codewords vanishing at coordinate $i$ form an
$(n+1)$-dimensional subspace of $\mathcal C$. Hence coordinate $i$ lies
outside the support of $D$ with probability at least
$\Gaussian{n+1}{j}/\Gaussian{n+2}{j}=(2^{n+2-j}-1)/(2^{n+2}-1)$.
By linearity of expectation, the expected size of the support of $D$ is
at most
\[
 2^n\left(1-\frac{2^{n+2-j}-1}{2^{n+2}-1}\right)
 =2^n-2^{n-j}+\frac{1-2^{-j}}{4-2^{-n}}
 <2^n-2^{n-j}+1.
\]
Since $d_j(\mathcal C)$ and $2^n-2^{n-j}$ are integers,
$d_j(\mathcal C)\le2^n-2^{n-j}$, which in particular yields the upper
bound in \eqref{eq:ghw-random}.
\end{proof}

\subsection{Vectorial bent functions}
\label{sec:vector}

A \emph{vectorial bent function} is a map $S:\F^n\to\F^k$ ($n$ even)
such that every component function $v\cdot S$ for nonzero output mask
$v\in\F^k\setminus\{0\}$ is bent. Equivalently, for every nonzero input
difference $a\in\F^n$, the output difference $S(x+a)+S(x)$ is
uniformly distributed over $\F^k$ when $x$ is uniform on $\F^n$, which
is Nyberg's notion of a \emph{perfect nonlinear} function \cite{Ny}.
Here we construct cubic vectorial bent functions $\F^n\to\F^2$ for
$n=52$ and every even $n\ge56$ whose three nonzero component functions
are all simultaneously non-weakly normal.

On $\F^{11}\times\F^2$, write $w=(z,r,s)$ with $z\in\F^{11}$ and
$r,s\in\F$, write $t(w)=t(z)$ for the eleventh coordinate of $z$,
and for $w=(z,r,s)\in\F^{11}\times\F^2$ define three $13$-variable
Boolean functions $K_1,K_2,K_3:\F^{11}\times\F^2\to\F$ by
\[
 K_1(w)=g(z)+rs,\qquad
 K_2(w)=h(z)+rs,\qquad
 K_3(w)=h_{13}(z,r,s),
\]
where $h_{13}:\F^{11}\times\F^2\to\F$ is the function defined in
Section~\ref{sec:24}. For $w_i=(z_i,r_i,s_i)\in\F^{11}\times\F^2$
($i=1,2,3$) and $y\in\F^{11}\times\F^2$, write $t_i=t(w_i)=t(z_i)$ for
the $t$-coordinate of $z_i$ and define
$\mathcal S=(\mathcal S_0,\mathcal S_1):(\F^{11}\times\F^2)^4\to\F^2$ by
\begin{align*}
 \mathcal S_0&=K_1(w_1)+K_2(w_2)+t_1t_2+y\cdot(w_2+w_3),\\
 \mathcal S_1&=K_2(w_2)+K_3(w_3)+t_2t_3+y\cdot(w_3+w_1).
\end{align*}
Coupling these three blocks via a single mask $y$ exposes a different
$24$-variable non-weakly normal core on each of the three nonzero
component functions.

\begin{theorem}\label{th:box-all}
The map $\mathcal S:\F^{52}\to\F^2$ is vectorial bent, and all three
nonzero component functions have degree three and satisfy $\daff=25$.
More generally, set $\mathcal S^{(0)}=\mathcal S$, and for every integer
$p\ge2$ and $n=52+2p$, adjoining
$\bigl(u\cdot v,\,u\cdot(\Gamma_pv)\bigr)$ on fresh $u,v\in\F^p$ (with
$\Gamma_p$ as in Section~\ref{sec:ext26}) yields a cubic vectorial bent
function $\mathcal S^{(p)}:\F^n\to\F^2$ whose three nonzero component
functions all satisfy $\daff=n/2-1$. Consequently, for $p=0$ and every
$p\ge2$, on every $(n/2)$-flat $L\subseteq\F^n$ ($n=52+2p$), each
nonzero component function agrees with any affine function on at most
$7/8$ of the points of $L$, and $\mathcal S^{(p)}$ agrees with any
affine map $L\to\F^2$ on at most $13/16$ of the points of $L$.
\end{theorem}
\begin{proof}
Observe from Lemma~\ref{lem:extend} (with $\Gamma_0=\Gamma_1=A$ for an
invertible binary matrix $A\in\mathrm{GL}(p,2)$ and $q=0$) that
adjoining a disjoint nonsingular bilinear pairing $u\cdot Av$
($u,v\in\F^p$) increases $\daff$ by exactly $p$ while preserving
bentness and degree three. Adding an affine term also leaves $\daff$
and bentness unchanged.

In the invertible linear coordinates $(w_1,w_2,\widetilde w_3,y)$ with
$\widetilde w_3=w_2+w_3$, we have
\[
 \mathcal S_0=N_{22}(z_1,z_2)+r_1s_1+r_2s_2
  +y\cdot\widetilde w_3,
\]
so $\mathcal S_0$ is cubic bent with $\daff(\mathcal S_0)=10+2+13=25$
by Theorem~\ref{th:22} and Lemma~\ref{lem:extend}. Similarly, in the
invertible linear coordinates $(w_2,w_3,\widetilde w_1,y)$ with
$\widetilde w_1=w_3+w_1$, we have
\[
 \mathcal S_1=\bigl(h(z_2)+t_2t_3+h_{13}(w_3)\bigr)
  +r_2s_2+y\cdot\widetilde w_1,
\]
so $\mathcal S_1$ is cubic bent with $\daff(\mathcal S_1)=11+1+13=25$
by the second assertion of Proposition~\ref{prop:24} (the $h$--$h_{13}$
core) and Lemma~\ref{lem:extend}. For the sum, $K_2(w_2)$ and $y\cdot w_3$
cancel modulo two. Setting $\widetilde w_2=w_1+w_2$ and
$\widetilde y=y+(t_1+t_3)e_t$ (where $e_t\in\F^{11}\times\F^2$ is the
$t$-coordinate unit vector, giving an invertible linear change of
coordinates), using $t_2=t_1+e_t\cdot\widetilde w_2$ and
$t_1^2=t_1$ gives
\[
 t_2(t_1+t_3)+y\cdot(w_1+w_2)
 =t_1t_3+t_1+\widetilde y\cdot\widetilde w_2,
\]
and hence
\[
 \mathcal S_0+\mathcal S_1
 =N_{24}(z_1,w_3)+t_1+r_1s_1+\widetilde y\cdot\widetilde w_2.
\]
By Proposition~\ref{prop:24} (the $g$--$h_{13}$ core) and
Lemma~\ref{lem:extend}, $\mathcal S_0+\mathcal S_1$ is cubic bent with
$\daff(\mathcal S_0+\mathcal S_1)=11+1+13=25$. For $p\ge2$, all three
matrices $I_p,\Gamma_p,I_p+\Gamma_p$ are invertible, so adjoining
$(u\cdot v,u\cdot(\Gamma_pv))$ preserves bentness and degree three and
adds $p$ to $\daff$ on every nonzero component function.

Finally, fix any $(n/2)$-flat $L\subseteq\F^n$ and any affine map
$A:L\to\F^2$. For each nonzero $v\in\F^2$, the component
$v\cdot(\mathcal S^{(p)}|_L+A)$ is a nonzero Boolean polynomial of
degree at most three on $L$, so it is nonzero on at least $1/8$ of the
points of $L$ (as in the proof of Theorem~\ref{th:weights}). Every
nonzero value in $\F^2$ makes exactly two of the three nonzero
components nonzero, so summing over $v\in\F^2\setminus\{0\}$ yields
\[
 2\,\Pr_{x\in L}\{\mathcal S^{(p)}(x)\ne A(x)\}
 =\sum_{v\in\F^2\setminus\{0\}}
  \Pr_{x\in L}\bigl\{v\cdot(\mathcal S^{(p)}(x)+A(x))\ne0\bigr\}
 \ge\frac{3}{8}.
\]
Hence $\Pr_{x\in L}\{\mathcal S^{(p)}(x)=A(x)\}\le 13/16$.
\end{proof}

Note that the gap at $n=54$ ($p=1$) reflects the nonexistence of a
$2$-variable vectorial bent function $\F^2\to\F^2$ \cite{Ny} (no
$1\times1$ binary matrix $\Gamma$ has both $\Gamma$ and $I_1+\Gamma$
invertible).

\section{Conclusion}
\label{sec:end}

We proved that for every even dimension $n=2m\ge22$, there exists an
explicit non-weakly normal cubic bent function $f:\F^n\to\F$ whose
directional derivative $D_af(x)=f(x+a)+f(x)$ is nonaffine for every
nonzero $a\in\F^n$, simultaneously attaining $\daff(f)=m-1$ and
$\ind(f)=m-3$, where $\ind(f)\le m-3$ is the sharp upper bound over all
non-weakly normal bent functions on $\F^n$
(Theorems~\ref{th:existence} and~\ref{th:extremal}). Beyond these
constructions, we proved that for all sufficiently large even $n=2m$,
there exist at least $2^{n^3/24-O(n^2)}$ extended-affine equivalence
classes of non-weakly normal cubic bent functions on $\F^n$
(Theorem~\ref{th:large-count}), that for every bent function
$f:\F^n\to\F$ ($n=2m$) the $(m+1)$st generalized Hamming weight
$d_{m+1}(\operatorname{RM}(1,n)+\langle f\rangle)$ characterizes weak
normality of $f$ (Section~\ref{sec:code}), and that for all sufficiently large $n=12k$ there exist cubic bent
functions $F:\F^n\to\F$ with $n/2-\daff(F)=n/24-\Theta(\sqrt n)$ and
correlation (normalized by $2^d$) with every affine function bounded
in absolute value by $2^{-\Omega(n)}$ on every $d$-flat with
$d\ge0.495n$ (Corollary~\ref{cor:typical} and Theorem~\ref{th:bias}).
For $n=52$ and every even $n\ge56$, our construction also extends to
cubic vectorial bent functions $\F^n\to\F^2$ whose three nonzero
component functions are all non-weakly normal
(Theorem~\ref{th:box-all}). Two main open problems remain.

First, determine the smallest even dimension $n_{\min}$ admitting a
non-weakly normal cubic bent function. Combined with the normality of
all bent functions in at most six variables \cite{Ch} and the result of
Gillot, Langevin, and Polujan \cite[Theorem~7]{GLP} that every
eight-variable bent function is weakly normal,
Theorem~\ref{th:existence} gives $10\le n_{\min}\le22$, leaving the
even dimensions $10,12,14,16,18,20$ open. For cubic vectorial bent
functions $\F^n\to\F^2$ with all three nonzero component functions
non-weakly normal, existence remains open for all even dimensions
$10\le n\le50$ and $n=54$ (leaving the minimum such dimension between
$10$ and $52$).

Second, derandomize our probabilistic constructions. All of our
explicit cubic bent functions $f:\F^n\to\F$ satisfy $n/2-\daff(f)=1$,
whereas for the indirect-sum cubic bent function $F_H:\F^{12k}\to\F$
of \eqref{eq:block} ($n=12k$), built from $k$ copies of the
$11$-variable function $g:\F^{11}\to\F$ (Section~\ref{sec:seedproof})
and a uniformly random homogeneous cubic Boolean function $H:\F^k\to\F$,
Corollary~\ref{cor:typical} gives
$n/2-\daff(F_H)=n/24-\Theta(\sqrt n)$ with probability tending to one
as $k\to\infty$. It remains open whether an explicit family of cubic
bent functions $f_n:\F^n\to\F$ (for infinitely many even $n=2m$) can
satisfy $n/2-\daff(f_n)=\Omega(n)$, achieve correlation (normalized by
$2^d$) with every affine function bounded in absolute value by
$2^{-\Omega(n)}$ on every $d$-flat ($d\ge0.495n$) as in
Theorem~\ref{th:bias}, or achieve the lower bounds
$d_j(\operatorname{RM}(1,n)+\langle f_n\rangle)\ge2^n-2^{n-j}(1+2^{-cn})$
for some constant $c>0$ and all $m+1\le j\le m+1+\lfloor0.007n\rfloor$
as in Corollary~\ref{cor:code-random}.

\appendix
\section{SageMath Scripts}
\label{app:sage}

This appendix provides two SageMath scripts. The first
(\texttt{construct\_n22.sage}, Listing~1) constructs $g$, $h$, and
$N_{22}$ and checks the core properties of
Section~\ref{sec:constructions}. The second
(\texttt{verify\_duals\_table1.sage}, Listing~2) loads
\texttt{construct\_n22.sage} and checks the claims on the bent duals
in Lemma~\ref{lem:second}(2) together with the exhaustive computation
for Lemma~\ref{lem:seed} (Table~\ref{tab:seed-hist}).

\subsection{Construction of \texorpdfstring{$g$}{g}, \texorpdfstring{$h$}{h}, and \texorpdfstring{$N_{22}$}{N\_22}}

Listing~1 defines the $11$-variable Boolean functions $g,h:\F^{11}\to\F$
of \eqref{eq:seed-coordinates} and \eqref{eq:h-coordinates} (in
coordinates $z=(a,b,c,t)\in\F^4\oplus\F^4\oplus\F^2\oplus\F$) and the
$22$-variable function $N_{22}:\F^{22}\to\F$ of Theorem~\ref{th:22}. It
checks that $g$, $h$, and $N_{22}$ all have algebraic degree $3$, that
the $10$-variable restrictions $g_0,g_1$ and $h_0,h_1$ obtained by
fixing $t=0,1$ are bent, that each of $g_0,g_1,h_0,h_1$ admits a
$5$-flat on which it is affine while no $5$-flat on which $g_0$ is
affine and $5$-flat on which $g_1$ is affine (or likewise for
$h_0,h_1$) share both their direction and the linear part of the
restriction (which together with bentness of the $10$-variable
restrictions gives $\daff(g)=\daff(h)=5$), and that $g|_{c=t=0}$ is
quadratic while $h|_{c=t=0}$ is cubic.

\begin{lstlisting}[caption={\texttt{construct\_n22.sage}: constructs $g$, $h$, and $N_{22}$ and checks degree, bent restrictions, and $\daff=5$.}]
# Construct g, h, and N_22 and verify degree, bentness, and dim_aff = 5.
from operator import xor
from sage.all import GF, BooleanPolynomialRing, matrix
from sage.crypto.boolean_function import BooleanFunction

def mat4(rows): return matrix(GF(2), [[int(c) for c in r] for r in rows])

M0 = mat4(["1111", "1001", "0101", "0100"])
M1 = mat4(["0101", "0001", "0010", "1000"])
M2 = mat4(["1000", "0010", "0100", "0001"])
MH0 = mat4(["1100", "0111", "1010", "0100"])
MH1 = mat4(["1000", "0010", "0001", "1100"])
MH2 = mat4(["0010", "0100", "1000", "0001"])

def g_poly(z):
    a, b, c1, c2, t = z[:4], z[4:8], z[8], z[9], z[10]
    Mc, Lc, el = M0 + c1*M1 + c2*M2, [c1, c1+c2, c1, c2], [1, 0, 1, 1]
    b1, b2, b3, b4 = b
    lin = sum(a[i]*(sum(Mc[i, j]*b[j] for j in range(4)) + Lc[i] + t*el[i]) for i in range(4))
    return (lin + b1*b4 + b2*b3 + b2*b4 + c1*b1*b4 + t*(b1*b2 + b2*b3 + b3*b4)
            + (c1 + c2 + t*c2)*(b1 + b2) + t*(b1 + b4) + c1*c2 + t*c1)

def h_poly(z):
    a, b, c1, c2, t = z[:4], z[4:8], z[8], z[9], z[10]
    Mc, el = MH0 + c1*MH1 + c2*MH2, [1, 1, 0, 1]
    b1, b2, b3, b4 = b
    lin = sum(a[i]*(sum(Mc[i, j]*b[j] for j in range(4)) + t*el[i]) for i in range(4))
    return (lin + (b1 + b3)*b2*b4 + t*(b1*b3 + b2*b3 + b2*b4)
            + c1*(b2 + t*(b1 + b2)) + c2*(b1 + t*b2) + c1*c2)

def truth_table(fn, n):
    return [int(fn([(i >> j) & 1 for j in range(n)])) & 1 for i in range(1 << n)]

def affine_flats(tt, dim=5, slopes=True):
    """Enumerate all dim-flats on F_2^10 on which tt is affine (RREF bases)."""
    V, ALL = range(1024), (1 << 1024) - 1
    d2 = lambda z, u, v: xor(xor(tt[z], tt[xor(z, u)]), xor(tt[xor(z, v)], tt[xor(xor(z, u), v)]))
    Ttab = [[sum((1 << k) for k in range(10) if xor(d2(0, 1 << i, 1 << j), d2(1 << k, 1 << i, 1 << j)))
             for j in range(10)] for i in range(10)]
    def T(u, v):
        w = 0
        for i in range(10):
            if (u >> i) & 1:
                for j in range(10):
                    if (v >> j) & 1: w = xor(w, Ttab[i][j])
        return w
    pm = [sum((1 << z) for z in V if int(w & z).bit_count() & 1) for w in V]
    out = set() if slopes else []
    def rec(basis, pivs, mask):
        k = len(basis)
        if k == dim:
            rem = mask
            while rem:
                lsb = rem & -rem; z = lsb.bit_length() - 1; rem = xor(rem, lsb)
                if not any((z >> p) & 1 for p in pivs):
                    if slopes:
                        out.add((tuple(basis), tuple(xor(tt[z], tt[xor(z, u)]) for u in basis)))
                    else:
                        out.append((tuple(basis), z))
            return
        for p in range(pivs[-1] + 1 if pivs else 0, 11 - dim + k):
            free = [j for j in range(p) if j not in pivs]
            ep, bad = {}, False
            for i in range(k):
                for j in range(i + 1, k):
                    w = T(basis[i], basis[j])
                    val = (sum((1 << (m + 1)) for m, c in enumerate(free) if (w >> c) & 1)) | ((w >> p) & 1)
                    while val > 1:
                        msb = val.bit_length() - 1
                        if msb in ep: val = xor(val, ep[msb])
                        else: ep[msb] = val; break
                    if val == 1: bad = True; break
                if bad: break
            if bad: continue
            for m in sorted(ep, reverse=True):
                for m2 in list(ep):
                    if m2 > m and ((ep[m2] >> m) & 1): ep[m2] = xor(ep[m2], ep[m])
            pc = {m - 1 for m in ep}
            base = (1 << p) | sum((1 << free[m - 1]) for m, r in ep.items() if r & 1)
            kvecs = [(1 << free[c]) | sum((1 << free[m - 1]) for m, r in ep.items() if (r >> (c + 1)) & 1)
                     for c in range(len(free)) if c not in pc]
            offs = [0]
            for kv in kvecs: offs += [xor(o, kv) for o in offs]
            for o in offs:
                v, nm = xor(base, o), mask
                for u in basis:
                    nm &= pm[T(u, v)] if d2(0, u, v) else xor(ALL, pm[T(u, v)])
                    if not nm: break
                if nm: rec(basis + [v], pivs + [p], nm)
    rec([], [], ALL)
    return out

def main():
    R = BooleanPolynomialRing(22, [f"x{i}" for i in range(22)], order="lex")
    x = list(R.gens())
    g, h = g_poly(x[:11]), h_poly(x[:11])
    N22 = g + h_poly(x[11:]) + x[10]*x[21]
    print(f"deg(g) = {g.deg()}, deg(h) = {h.deg()}, deg(N_22) = {N22.deg()}")
    for name, fn in [("g", g_poly), ("h", h_poly)]:
        s0, s1 = truth_table(lambda y: fn(y + [0]), 10), truth_table(lambda y: fn(y + [1]), 10)
        b0, b1 = BooleanFunction(s0).is_bent(), BooleanFunction(s1).is_bent()
        f0, f1 = affine_flats(s0, 5), affine_flats(s1, 5)
        print(f"{name}: slices bent = ({b0}, {b1}), affine 5-flats = ({len(f0)}, {len(f1)}), shared = {len(f0 & f1)}")
        assert b0 and b1 and f0 and f1 and not (f0 & f1)
    print(f"g|_{{c=t=0}} deg = {g_poly(x[:8] + [0, 0, 0]).deg()}, h|_{{c=t=0}} deg = {h_poly(x[:8] + [0, 0, 0]).deg()}")

if __name__ == "__main__" and not globals().get("_LIB_ONLY"):
    main()
\end{lstlisting}

\subsection{Verification of Lemma~\ref{lem:second}(2) and Table~\ref{tab:seed-hist}}

Listing~2 loads \texttt{construct\_n22.sage} from the same directory
and extracts the bent duals $g_0^*,g_1^*,h_0^*,h_1^*:\V\to\F$ from the
unnormalized Walsh transforms
$W_f(w)=\sum_{x\in\V}(-1)^{f(x)+w\cdot x}$ of $g_0,g_1,h_0,h_1$. It
checks that $\deg(g_0^*),\deg(g_1^*),\deg(h_0^*),\deg(h_1^*)\le4$,
that $\deg(g_0^*+g_1^*)=\deg(h_0^*+h_1^*)=3$, and that neither
$g_0^*+g_1^*$ nor $h_0^*+h_1^*$ has a linear structure (a nonzero
direction with constant directional derivative), confirming
Lemma~\ref{lem:second}(2). It also verifies
$\max_{w\in\V}|W_{g_0^*+g_1^*}(w)|=64$ and recomputes the histogram in
Table~\ref{tab:seed-hist} for Lemma~\ref{lem:seed}.

\begin{lstlisting}[caption={\texttt{verify\_duals\_table1.sage}: checks Lemma~\ref{lem:second}(2) and reproduces Table~\ref{tab:seed-hist}.}]
# Verify Lemma 4.10(2) (dual sums) and Lemma 5.6 (Table 1 histogram).
from collections import Counter
from sage.all import load
_LIB_ONLY = True
load("construct_n22.sage")

for name, fn, exp_max_w in [("g", g_poly, 64), ("h", h_poly, 128)]:
    s0, s1 = truth_table(lambda y: fn(y + [0]), 10), truth_table(lambda y: fn(y + [1]), 10)
    w0, w1 = BooleanFunction(s0).walsh_hadamard_transform(), BooleanFunction(s1).walsh_hadamard_transform()
    d0, d1 = [int(w < 0) for w in w0], [int(w < 0) for w in w1]
    dd = [xor(a, b) for a, b in zip(d0, d1)]
    deg0, deg1, degd = (BooleanFunction(f).algebraic_degree() for f in (d0, d1, dd))
    no_lin = all(any(xor(dd[z], dd[xor(z, v)]) != xor(dd[0], dd[v]) for z in range(1024)) for v in range(1, 1024))
    max_w = max(abs(w) for w in BooleanFunction(dd).walsh_hadamard_transform())
    print(f"{name}*: deg = ({deg0}, {deg1}), deg(sum) = {degd}, no nonzero linear structure = {no_lin}, max|W(sum)| = {max_w}")
    assert deg0 <= 4 and deg1 <= 4 and degd == 3 and no_lin and max_w == exp_max_w
    if name == "g":
        for j, exp in [(5, {8: 30432, 12: 78080, 16: 29312, 20: 512}), (6, {8: 16, 16: 736})]:
            cnt = Counter()
            for basis, z in affine_flats(dd, j, slopes=False):
                sp = [0]
                for u in basis: sp += [xor(a, u) for a in sp]
                cnt[max(abs(w) for w in BooleanFunction([d0[xor(z, u)] for u in sp]).walsh_hadamard_transform())] += 1
            print(f"Table 1 (j={j}): {dict(sorted(cnt.items()))}")
            assert dict(cnt) == exp
\end{lstlisting}

\section*{Use of AI Tools}
The author formulated the problem and guiding hypotheses, directed the
computational search and mathematical investigation, audited the
references, and extensively restructured and revised the manuscript for
notation and readability. OpenAI Codex and Gemini
were used under the author's direction to assist with exploring
constructions and proofs, writing verification scripts, checking
citations, and drafting text. The author reviewed the main results,
proof structure, and formal and computational verification outputs,
and takes full responsibility for the paper.
\bibliographystyle{alphaurl} 
\bibliography{references}
\end{document}